\documentclass[11pt,a4paper,onecolumn]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools,microtype,booktabs,array}
\usepackage[margin=1.02in,includeheadfoot]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0}}

\makeatletter
\@ifundefined{c@chapter}
  {\newtheorem{theorem}{Theorem}[section]}
  {\newtheorem{theorem}{Theorem}[chapter]}
\makeatother
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{computation}[theorem]{Exact computation}
\theoremstyle{remark}

\newtheorem{scopefirewall}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\FA}{{\mathbb F}_{A}}

\newcommand{\Sk}{\mathcal S}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\End}{\operatorname{End}}

\hypersetup{
	colorlinks = true,
	linkcolor  = blue,
	citecolor  = blue,
	urlcolor   = blue
}

\hypersetup{
  pdftitle={Marked Heegaard Boundary Modules: Filling, Joint Completion, and Integral Lattices},
  pdfauthor={Hao-Yu Sun},
  pdfsubject={Marked Heegaard boundary modules, joint completion, and integral lattices},
  pdfkeywords={Heegaard splitting, skein module, joint completion, integral lattice, cap}
}

\title[Marked Heegaard boundary modules]{Marked Heegaard Boundary Modules: Filling, Joint Completion, and Integral Lattices}
\author{Hao-Yu Sun}
\address{Weinberg Institute, The University of Texas at Austin, 2515 Speedway, C1600, Austin, Texas 78712, USA}
\address{SpaceXAI, USA}
\email{hkdavidsun@utexas.edu}
\date{5 September 2026}
\hypersetup{pdfkeywords={Heegaard splitting, skein module, joint completion, integral lattice, Hopf pairing}}

\begin{document}
\begin{abstract}
A marked handlebody state must retain its filling relations and coefficient
control before complementary capping or root specialization.  We construct
boundary modules and regulated integral lattices that keep the disk and
cyclotomic residues of one finite-stage representative together.  Standard
handle-attachment and recoupling results supply the geometric inputs; the
comparison constructs endpoint lattices, separating transport, raw and
saturated quotient towers, and exact cap domains.  These objects supply the
companion rootwise theory while the two completed topologies remain distinct and
root specialization remains restricted to its declared domain.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}
\label{p4:theorem-graph}

Start with a marked handlebody state and retain the relations imposed by its
chosen filling.  Before complementary capping, we want finite representatives
that can be read both in the disk topology and cyclotomically.  The obstacle
is already present in the coefficients: polynomial inclusion has no
continuous additive extension from the cyclotomic completion to the disk
power-series ring.  A common representative therefore cannot identify the
two completed targets.

This distinction also matters in the homological-block program.  Gukov,
Putrov, and Vafa introduced homological blocks through fivebrane
constructions \cite[Section~6.2]{GPPV1602}; Gukov, Pei, Putrov, and Vafa
formulated their reconstruction of WRT invariants and gave disk-series
formulas for negative-definite plumbings
\cite[Conjecture~2.1 and Appendix~A]{GPPV1701}.
Gukov--Manolescu then developed two-variable series for torus-boundary
manifolds \cite[Sections~5--7]{GukovManolescu}.
Here the object is an integral skein module before complementary capping.
Its common finite representatives organize disk and cyclotomic readings;
they do not identify that module with a homological block or turn a closed
cyclotomic invariant into a disk series.

The construction keeps the polynomial lattice in view.  At a finite stage,
the module Chinese remainder theorem separates the disk and cyclotomic
residues; compatible representatives then control the two inverse limits.
Regulated endpoint lattices make the pairings and transport meaningful, and
raw and saturated slide quotients retain the distinction between integral
relations and their generic saturation.  The one-holed-torus example follows
this construction toward the rootwise pairing and caps of the companion
paper on integral root fibers and closed factorizations
\cite{IntegralRootFibresClosedFactorizations2026}.

The simultaneous disk-adic and cyclotomic product-ideal filtration is
\(A^{2N}(q;q)_N\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=9mm and 12mm,
  box/.style={draw,rounded corners,align=center,inner sep=5pt,text width=30mm},
  wide/.style={draw,rounded corners,align=center,inner sep=5pt,text width=66mm},
  arr/.style={-{Latex[length=2mm]},thick}
]
\node[wide] (boundary) {one-holed-torus boundary lattice \(M\)\\before the complementary cap};
\node[wide,below=of boundary] (crt)
  {finite-stage joint quotient\\
   \(\begin{gathered}M/\mathfrak j_NM\cong\\
   M/A^{2N}M\times M/P_NM\end{gathered}\)};
\node[box,below=of crt,xshift=-24mm] (disk) {disk reading\\modulo \(A^{2N}\)};
\node[box,below=of crt,xshift=24mm] (root) {reduced root-of-unity fiber\\\(\mathcal S^+_{p}\)};
\node[box,below=of root] (pairing)
  {pairing-induced map\\\(\mathcal S_p=D_p^{-1}H_p\)};
\node[wide,below=of pairing] (caps)
  {identity and complementary caps\\
   \(y_p=e_0^{\mathsf T}\), \(h_p=y_pH_p\)};
\draw[arr] (boundary) -- node[right,align=left]{retain one finite\\representative} (crt);
\draw[arr] (crt) -- (disk);
\draw[arr] (crt) -- (root);
\draw[arr] (root) -- (pairing);
\draw[arr] (pairing) -- (caps);
\draw[arr] (root.south west) -- ++(-25mm,-2mm) |-
  node[pos=.25,left,align=left]{complementary\\capping} (caps.west);
\end{tikzpicture}
\caption{The one-holed-torus running example.  This paper constructs the
upper finite-stage and lattice data; the companion rootwise construction
gives the pairing and cap outputs.  The reduced root fiber is obtained by its
separate quotient-first construction, not by evaluating the whole completion.
The scalar caps do not reconstruct an uncapped state.}
\label{p4:fig:one-holed-torus-running}
\end{figure}

\subsection{Main results}

The all-genus filling quotient and generic spine use the attributed input in
Theorems~\ref{p4:retained:thm:c08-all-genus-quotient}
and~\ref{p4:retained:thm:c11-global-orthogonality}.  The module CRT and split completion,
Theorems~\ref{p4:retained:thm:c10-module-crt}
and~\ref{p4:retained:thm:c10-split-completion}, keep disk and cyclotomic
coordinates of one finite representative together without identifying the
completed targets.

The first lollipop norm and regulated lattice are fixed in
Theorems~\ref{p4:retained:thm:c11-norm}
and~\ref{p4:retained:thm:c11-regulated}.  Recoupling and separating transport
use the local-system and common-bridge statements
\ref{p4:retained:thm:c14-local-system}
and~\ref{p4:retained:thm:c15-bridge-common}--\ref{p4:retained:thm:c15-bridge-chamber}, with their marking, valuation,
and coefficient hypotheses.

Theorem~\ref{p4:retained:thm:c17-common-criterion} fixes the common-approximant
criterion; Theorem~\ref{p4:retained:thm:c17-no-map} proves the obstruction
above.  Theorem~\ref{p4:retained:thm:c17-hopf-cap} specifies the cap domain,
not a map on the whole completion.

\subsection{Local terminology introduced in this paper}

A \emph{proper height} is a height function with finite sublevel sets.  The
adjective \emph{disk--cyclotomic} abbreviates the simultaneous filtration
described above.  A \emph{lollipop lattice} is the regulated polynomial
lattice constructed here from the established lollipop basis.  Its Newton
interpolation products and regulator are specified in
Section~\ref{p4:retained:ch:lollipop-lattices}; they belong to this
construction, not to the name of the basis.  We use \emph{cotest} as a short name for a transported test functional.

\subsection{Inputs to the rootwise theory}

\begin{theorem}[Boundary constructions for the rootwise theory]
\label{p4a:thm:boundary-contract}
With the genus, marking, coefficient, endpoint, valuation, and cap-domain
hypotheses of the cited results, the following data are available to the
rootwise construction:
\begin{enumerate}
\item the marked filling quotient of
Theorem~\ref{p4:retained:thm:c08-all-genus-quotient};
\item the finite-stage joint quotient and split completion of
Theorems~\ref{p4:retained:thm:c10-module-crt}
and~\ref{p4:retained:thm:c10-split-completion};
\item the regulated endpoint lattices and recoupling transport of
Theorems~\ref{p4:retained:thm:c11-regulated}
and~\ref{p4:retained:thm:c14-local-system};
\item the separating bridge on its common domain from
Theorems~\ref{p4:retained:thm:c15-bridge-common}
and~\ref{p4:retained:thm:c15-bridge-chamber};
\item the raw and saturated towers and common-approximant criterion of
Theorems~\ref{p4:retained:thm:c16-towers}
and~\ref{p4:retained:thm:c17-common-criterion}; and
\item the no-map boundary and exact cap domain of
Theorems~\ref{p4:retained:thm:c17-no-map}
and~\ref{p4:retained:thm:c17-hopf-cap}.
\end{enumerate}
No clause identifies the disk and cyclotomic completions, evaluates the whole
completion at a root, or reconstructs an uncapped state from a cap scalar.
\end{theorem}

\begin{proof}
The six clauses collect the cited theorems without changing their
hypotheses or conclusions.  The final sentence is exactly their common
domain restriction.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=12mm and 5mm,
  box/.style={draw,rounded corners,align=center,inner sep=5pt,text width=32mm},
  note/.style={font=\small,fill=white,inner sep=2pt},
  arr/.style={-{Latex[length=2mm]},thick}
]
\node[box] (source) {marked Heegaard and skein source};
\node[box,right=of source] (finite) {filling quotient and finite-stage joint data};
\node[box,right=of finite] (lattice) {endpoint lattices, transport, and towers};
\node[box,below=of lattice] (p4b) {rootwise pairing, Rees, and cap comparisons};
\node[box,left=of p4b] (closed) {branch-specific closed scalars};
\draw[arr] (source) -- (finite);
\draw[arr] (finite) -- (lattice);
\draw[arr] (lattice) -- node[left,note]{stated domains and hypotheses} (p4b);
\draw[arr] (p4b.south) -- ++(0,-.7) -|
  node[pos=.25,below=3pt,note]{declared cap only} (closed.south);
\end{tikzpicture}
\caption{From marked boundary modules to rootwise comparisons.  This paper
constructs the finite-stage data and lattices; the companion rootwise
construction gives the pairing and capped comparisons.  The connecting
arrow retains the exact hypotheses and domains of the cited results; it
does not define a universal boundary state space.}
\label{p4:fig:global-architecture}
\end{figure}

\Needspace{4\baselineskip}
\begin{scopefirewall}[Global non-identifications]
\label{p4:fw:global}
This paper does not construct an untyped prime-independent all-root boundary
state, a root-specialization map on the whole Rees completion, or a global
root evaluation on the generic localized Habiro target.  It does not identify
Taylor, operational, stated-skein, Rees, or GNS boundary targets.  A
closed-cap-induced quotient is not promoted to a universal boundary
equivalence.  The general non-IHS block vector, complete $2$-primary sector,
positive-$b_1$ topological assignment, and refined arbitrary-genus theory
remain outside the proved boundary program.
\end{scopefirewall}

\section{Attributed boundary inputs and the completion interface}
\label{p4:retained:ch:problem-conventions}

This paper starts from a marked Heegaard splitting
\(M_{\mathcal D}=H_\alpha\cup_\Sigma H_\beta\), a fixed trivalent spine in
\(H_\alpha\), and the Kauffman-bracket skein module over the coefficient ring
specified in each theorem.  Handle attachment, graph bases, and normalized
recoupling are used in the forms proved in
\cite{Przytycki,BHMV,MasbaumVogel,Costantino}; they are inputs rather than
new skein or TQFT constructions.

\subsection{The marked filling quotient}
\label{p4:retained:ch:arbitrary-genus-slide-quotient}

Attach the \(\beta\)-two-handles successively.  At each stage take every
slide difference through the new handle, pull the resulting kernel back to
\(\Sk_A(H_\alpha;R)\), and denote the sum of these pulled-back kernels by
\(\mathcal J_{\mathcal D}^{R}\).  Later relations are therefore imposed in
the already-filled manifold; a hand-picked list of slides in the initial
handlebody is not substituted for this successive kernel.

The one-handle quotient used at each stage is
\cite[Proposition~2.2(5)]{Przytycki}.

\begin{theorem}[Marked filling quotient]
\label{p4:retained:thm:c08-all-genus-quotient}
For every \(g\geq0\), inclusion induces a pointed isomorphism
\[
 \bigl(\Sk_A(H_\alpha;R)/\mathcal J_{\mathcal D}^{R},[\varnothing]\bigr)
 \cong
 \bigl(\Sk_A(M_{\mathcal D};R),[\varnothing]\bigr).
\]
The result is independent of the order of the disjoint
\(\beta\)-attachments.
\end{theorem}

\begin{proof}
Przytycki's Proposition~2.2(5) identifies the skein module after one
two-handle attachment with the quotient by all slide differences through
that handle.  Apply this result successively to the ordered disjoint
\(\beta\)-curves.  The kernel of the composite map is the sum of the stage
kernels pulled back to the initial handlebody module, which is exactly
\(\mathcal J_{\mathcal D}^{R}\).  After all two-handles are attached, the
remaining boundary spheres are capped by three-handles; these attachments
induce skein-module isomorphisms by
\cite[Proposition~2.2(2)(i)]{Przytycki}.  The composite therefore gives the
displayed pointed isomorphism.

Changing the attachment order gives the same filled manifold.  For every
order, the composite is the inclusion-induced map to its skein module, so
the resulting quotient isomorphism is independent of that order.
\end{proof}

\subsection{Cyclotomic and disk completions}

Put
\[
 (q;q)_N=\prod_{k=1}^{N}(1-q^k),\qquad
 \widehat{\Z[q]}_{\mathrm{cyc}}
 =\varprojlim_N\Z[q]/((q;q)_N),\qquad
 \widehat{\Z[q]}_{\mathrm{disk}}=\Z[[q]].
\]
The first ring is Habiro's cyclotomic completion \cite{Habiro}; the second
uses the \(q\)-adic topology.  They are retained as distinct coordinates.

\begin{theorem}[No continuous polynomial-identity extension]
\label{p4:retained:thm:c07-no-continuous-map}
There is no continuous additive map
\[
 \Psi:\widehat{\Z[q]}_{\mathrm{cyc}}\longrightarrow\Z[[q]]
\]
whose restriction to \(\Z[q]\) is the ordinary polynomial inclusion.  In
particular, no continuous ring homomorphism with this property exists.
\end{theorem}

\begin{proof}
The sequence \(P_N=(q;q)_N\) tends to zero cyclotomically.  If \(\Psi\)
were continuous and fixed polynomials, then \(\Psi(P_N)=P_N\) would tend to
zero \(q\)-adically, but every \(P_N\) has constant coefficient one.
\end{proof}

For a module \(M\), the finite ideals used below are
\(\mathfrak j_N=(A^{2N}P_N)\).  Their Chinese-remainder splitting records two
residues of one finite representative; it does not select either completed
coordinate from the other.

\subsection{Conditional closed descent}

The later cap discussion uses the following formal implication.  An
\emph{enhanced Heegaard datum} consists, in every genus, of chambered right
and left modules and vacua \(\Omega_g^\pm\), a continuous pairing, an exact
representation of the declared central extension, coherent lifts of both
handlebody subgroups, an anomaly function \(\omega_g\), and stabilization
data \(u_g,s_g,\nu_g\) satisfying
\[
 A_{g+1}(\widetilde{\operatorname{st}}_g\widetilde\phi)
 =u_g\kappa^{s_g}A_g(\widetilde\phi),\qquad
 \omega_{g+1}=\omega_g+s_g,\qquad \nu_{g+1}u_g=\nu_g,
\]
where
\(A_g(\widetilde\phi)=
\langle\Omega_g^-,\rho_g(\widetilde\phi)\Omega_g^+\rangle\).
All products and pairings must exist in the stated chambers.

\begin{theorem}[Conditional enhanced Heegaard descent]
\label{p4:retained:thm:c07-conditional-descent}
If an enhanced Heegaard datum exists for a class of closed decorated
three-manifolds, then
\[
 \mathfrak Z(M_\phi)=
 \nu_g\kappa^{-\omega_g(\widetilde\phi)}
 \langle\Omega_g^-,\rho_g(\widetilde\phi)\Omega_g^+\rangle
\]
is independent of the central lift, left and right handlebody mapping
classes, and Heegaard stabilization.  It therefore depends only on the
oriented decorated three-manifold, and every declared cyclotomic or chamber
projection is separately topological.
\end{theorem}

\begin{proof}
Replacing \(\widetilde\phi\) by \(z^n\widetilde\phi\) multiplies the
matrix element by \(\kappa^n\) and increases \(\omega_g\) by \(n\), so
the two factors cancel.  Left and right handlebody changes disappear by the
two covariance identities, while \(\omega_g\) is constant on the same
double coset.  Under stabilization the scalar factor is
\[
 \nu_{g+1}\kappa^{-\omega_g-s_g}u_g\kappa^{s_g}
   =\nu_g\kappa^{-\omega_g}.
\]
Stable equivalence of Heegaard splittings then proves topological
invariance.  Continuity makes every declared projection commute with the
matrix element.
\end{proof}

This theorem is an implication, not an existence result.

\subsection{Recoupling transport}
\label{p4:retained:ch:recoupling-groupoid}

Fix a base marking \(G_0\), a base chamber \(\alpha\), and its primal and
dual lattices.  For a verified recoupling degree \(\gamma\), put
\[
 L_{\gamma,\alpha}=\rho(\gamma)L_{0,\alpha},\qquad
 L^\vee_{\gamma,\alpha}=(\rho(\gamma)^{-1})^*L^\vee_{0,\alpha}.
\]

\begin{theorem}[Chamber local system]
\label{p4:retained:thm:c14-local-system}
For every finite genus, each verified arrow \(a\) gives exact
\(\Lambda\)-linear identifications
\[
 \rho(a):L_{\gamma,\alpha}\xrightarrow{\sim}L_{a\gamma,\alpha},
 \qquad
 (\rho(a)^{-1})^*:L^\vee_{\gamma,\alpha}
 \xrightarrow{\sim}L^\vee_{a\gamma,\alpha}.
\]
They preserve every scalar submodule \(J_N\), extend bicontinuously to the
completions, and pure recoupling paths with the same endpoints give identical
transported lattices and test functionals.
\end{theorem}

\begin{proof}
Transport the order, meet, and join from the base chamber.  The module
identity is
\(\rho(a)\rho(\gamma)L_0=\rho(a\gamma)L_0\), and the dual identity is its
contragredient.  Scalar ideals commute with every linear transport, giving
the finite-stage preservation and bicontinuous extensions.  Finally,
normalized recoupling coherence \cite{MasbaumVogel,Costantino} identifies
pure recoupling paths with the same endpoints, so the transported lattices
and test functionals are path independent.
\end{proof}

No native lattice at a new marking is identified without the separately
proved bridge below.

\subsection{Homological data of a Heegaard splitting}
\label{p4:retained:ch:heegaard-homology}
\label{p4:retained:chap:heegaard-homology}

Choose a symplectic basis
\begin{equation}
  (a_1,\ldots,a_g,b_1,\ldots,b_g)
\end{equation}
in which the \(a_i\) bound disks in the first handlebody, and write
\begin{equation}
  \phi_*=\begin{pmatrix}A&B\\ C&D\end{pmatrix}
  \in\operatorname{Sp}(2g,\mathbb Z).
  \label{p4:retained:eq:symplectic-blocks}
\end{equation}
Let \(L_A\subset H_1(\Sigma_g;\mathbb Z)\) be the meridian Lagrangian of
the first handlebody.  Mayer--Vietoris gives
\begin{equation}
  H_1(M_\phi;\mathbb Z)
  \cong H_1(\Sigma_g;\mathbb Z)/(L_A+\phi_*L_A).
  \label{p4:retained:eq:MV-lagrangians}
\end{equation}
Modulo \(L_A\), the relations contributed by \(\phi_*L_A\) are the columns
of \(C\).  Thus the direct quotient is the column model
\(G_{\rm col}=\mathbb Z^g/C\mathbb Z^g\); the row model below is its
canonical coordinate counterpart.

\begin{theorem}[Homological data of the Heegaard splitting]
\label{p4:retained:thm:heegaard-homological-shadow}
For the block convention of \eqref{p4:retained:eq:symplectic-blocks},
\begin{equation}
  H_1(M_\phi;\mathbb Z)
  \cong G_{\rm col}:=\operatorname{coker}(C)
  \cong G_{\rm row}:=\operatorname{coker}(C^T).
  \label{p4:retained:eq:H1-coker-C}
\end{equation}
The canonical isomorphism \(G_{\rm row}\to G_{\rm col}\) is
\([u]\mapsto[Du]\), with inverse \([x]\mapsto[A^Tx]\).
If \(\det C\ne0\), then \(M_\phi\) is a rational homology sphere,
\begin{equation}
  |H_1(M_\phi;\mathbb Z)|=|\det C|,
\end{equation}
and the torsion linking form is represented in the row model by
\begin{equation}
  Q_\phi=C^{-1}D\pmod{\mathbb Z}.
  \label{p4:retained:eq:heegaard-linking-form}
\end{equation}
In particular, \(Q_\phi\) is symmetric.
\end{theorem}

\begin{proof}
The first isomorphism is the quotient computation following
\eqref{p4:retained:eq:MV-lagrangians}.  The map \([u]\mapsto[Du]\) from
the row model is well defined because \(DC^T=CD^T\); \([x]\mapsto[A^Tx]\)
is well defined because \(A^TC=C^TA\).  The identities
\(A^TD-C^TB=I\) and \(DA^T-CB^T=I\) show that the two induced maps are
inverse.  Nonsingularity of \(C\) is equivalent to finiteness, and the group
order is \(|\det C|\).

In the direct \(b\)-column coordinates, the Heegaard linking calculation
gives
\[
 \operatorname{lk}_{\rm col}([x],[y])
 =x^TAC^{-1}y\pmod{\mathbb Z}.
\]
Indeed, if \(Cu=nx\), the corresponding combination of meridian disks has
boundary \(nx\) after its \(Au\) part is capped in the first handlebody;
dividing its intersection with \(y\) by \(n\) gives the displayed matrix in
the fixed orientation.  It descends because \(AC^{-1}\) is symmetric and
\((AC^{-1})C=A\) is integral.  Pulling the form back by \(\overline D\)
gives
\[
 u^TD^TAC^{-1}Dv.
\]
Since \(D^TA-B^TC=I\),
\[
 D^TAC^{-1}D=C^{-1}D+B^TD
 \equiv C^{-1}D\pmod{\operatorname{Mat}_g(\mathbb Z)}.
\]
Thus \eqref{p4:retained:eq:heegaard-linking-form} is the row-coordinate
matrix.  It descends directly because \(C(C^{-1}D)=D\), and symmetry follows
from \(CD^T=DC^T\).
\end{proof}

This theorem records homological data only; it does not identify the
trivalent-spine operator or any TQFT amplitude.

\section[Trace and Chamber Obstructions]
{Trace Functionals, Infinite Colors, and Chamber Obstructions}
\label{p4:retained:ch:trace-and-chamber-obstructions}

At a root of unity, finite-dimensionality turns a surface skein into an
endomorphism and turns the Yang--Mills functional into a matrix trace.  It
is tempting to carry that formula unchanged to generic parameter.  This
section shows exactly where the temptation fails.  The generic
identity-double functional does not annihilate an arbitrary filling ideal,
the formal infinite color is not a projector in the naive disk topology,
and opposite twists cannot preserve one color-split disk lattice.  These are
obstructions to a particular scalarization architecture, not obstructions to
the full-slide quotient of Section~\ref{p4:retained:ch:arbitrary-genus-slide-quotient}.
Mapping-torus trace constructions provide useful comparison data
\cite{MappingTori}; a Heegaard filling amplitude is nevertheless a mixed
vacuum coefficient rather than that trace.

\subsection{Finite-root trace architecture}

Let $V$ be a finite-dimensional reduced handlebody state space, let
$v\in V$ be the normalized empty vector, and let $\lambda\in V^*$ satisfy
$\lambda(v)=1$.  Put
\[
 P=v\lambda,
\]
so $P^2=P$ and $P$ has rank one.  Suppose the reduced surface skein algebra
$\mathcal A$ acts through an isomorphism
\[
 \Phi:\mathcal A\xrightarrow{\sim}\End(V),
\]
and let $e_H=\Phi^{-1}(P)$.  In a fixed reduced convention, the Yang--Mills
functional has the form
\[
 \operatorname{YM}_r(x)=c_r\tr(\Phi(x)),\qquad c_r\ne0.
\]
This is the finite-root trace formula for the skein-theoretic Yang--Mills
measure \cite{YangMills}.

\begin{theorem}[Doubled rank-one overlap]
\label{p4:retained:thm:c09-doubled-overlap}
For every $U\in\operatorname{GL}(V)$,
\begin{align*}
 \operatorname{YM}_r\bigl(e_H\Phi^{-1}(UPU^{-1})\bigr)
   &=c_r\tr(PUPU^{-1}),\\
 \tr(PUPU^{-1})
   &=(\lambda Uv)(\lambda U^{-1}v).
\end{align*}
Consequently
\[
 \frac{\operatorname{YM}_r(e_H\Phi^{-1}(UPU^{-1}))}
      {\operatorname{YM}_r(e_H)}
 = (\lambda Uv)(\lambda U^{-1}v).
\]
This ratio is unchanged by $U\mapsto zU$ and by $U\mapsto U^{-1}$.
In a unitary convention it is $|\langle v,Uv\rangle|^2$.
\end{theorem}

\begin{proof}
 At a finite root, the handlebody vacuum and cotest turn the filling data into
the rank-one operator $P$.  Multiplying by the transported rank-one projector
and taking the trace produces the two vacuum coefficients; the paired factors
explain projective invariance, while a linear lift is needed to retain the
chiral phase.  The later no-go results identify which parts of this finite
calculation fail when the color set or filling ideal becomes generic.

The first equality is the definition of $e_H$ and the trace functional.
For $w\in V$,
\[
 PUPU^{-1}w
  =v\,\lambda(Uv)\,\lambda(U^{-1}w).
\]
The trace of the rank-one map $w\mapsto a\,\mu(w)$ is $\mu(a)$, giving the
second equality.  Since $\tr(P)=1$, one has
$\operatorname{YM}_r(e_H)=c_r$.  Scalar rescaling cancels between $U$ and
$U^{-1}$, and the two factors are exchanged by inversion.  In the unitary
case they are complex conjugates.
\end{proof}

The doubled expression is projectively safe but loses the oriented phase.  A
linear lift of the mapping-class action gives the normalized one-sided vacuum
matrix coefficient.

\begin{theorem}[Normalized one-sided vacuum matrix coefficient at a root]
\label{p4:retained:thm:c09-chiral-overlap}
Fix a Maslov or framing central extension and a linear representation
$\widetilde\rho$ on $V$.  For
$U_{\widetilde\phi}=\widetilde\rho(\widetilde\phi)$ and
$u_{\widetilde\phi}=\Phi^{-1}(U_{\widetilde\phi})$,
\[
 \boxed{
 \frac{\operatorname{YM}_r(e_Hu_{\widetilde\phi})}
      {\operatorname{YM}_r(e_H)}
 =\lambda(U_{\widetilde\phi}v).}
\]
If the central generator acts by $\kappa$, changing the lift by its $m$-th
power multiplies the coefficient by $\kappa^m$.
\end{theorem}

\begin{proof}
Since $\Phi(e_Hu_{\widetilde\phi})=PU_{\widetilde\phi}$,
\[
 \tr(PU_{\widetilde\phi})
 =\tr\bigl(v(\lambda U_{\widetilde\phi})\bigr)
 =\lambda(U_{\widetilde\phi}v).
\]
Divide by $\operatorname{YM}_r(e_H)=c_r$.  The central statement follows
from linearity of the chosen lift.
\end{proof}

For a Heegaard double-coset invariant, conjugation invariance of $P$ is not
enough.  If $h_+$ and $h_-$ extend over the right and left handlebodies, one
needs the one-sided identities
\[
 U_{h_+}v=v,
 \qquad
 \lambda U_{h_-}=\lambda,
\]
together with the declared anomaly characters.  This distinction between a
simultaneously transported trace and a mixed chiral coefficient will remain
important at generic parameter.

\subsection{The generic Yang--Mills row does not descend}

Let $H=S^1\times D^2$, let $s_0=\varnothing$, and let $z=s_1$ be the
zero-framed core.  The generic coefficient functional arising from the
identity double $S^1\times S^2$ is
\[
 \lambda_H(s_n)=\delta_{n0}.
\]
It is the generic handlebody coefficient functional on its declared test
domain \cite{YangMills}.

\begin{theorem}[Genus-one no-descent]
\label{p4:retained:thm:c09-yang-mills-no-descent}
Attach a two-handle to $H$ along a longitude with the standard product
framing and cap the resulting sphere.  The filled manifold is $S^3$, and
its full slide kernel contains
\[
 z+(A^2+A^{-2})\varnothing.
\]
Nevertheless
\[
 \lambda_H\bigl(z+(A^2+A^{-2})\varnothing\bigr)=A^2+A^{-2}\ne0
\]
at generic $A$.  Hence $\lambda_H$ does not descend through this filling
quotient.  The same local obstruction occurs after any number of standard
stabilizations.
\end{theorem}

\begin{proof}
After filling, the core $z$ becomes a trivial zero-framed unknot in $S^3$.
The trivial-circle relation therefore identifies it with
$-(A^2+A^{-2})\varnothing$, proving that the displayed element belongs to
the complete kernel.  Its value under $\lambda_H$ is immediate from
$\lambda_H(z)=0$ and $\lambda_H(\varnothing)=1$.  Stabilization can be
performed away from the solid-torus summand and does not change the local
relation.
\end{proof}

There is no contradiction with the ordinary bracket on $S^3$.  The bracket
is the correct covector for the longitude filling; $\lambda_H$ is the
covector for the identity double.  Different fillings generally require
different annihilator lines.

\subsection{The infinite color is not a naive projector}

Write the formal Kirby or Yang--Mills color as
\[
 \Omega_\infty=\sum_{n\geq0}\Delta_ns_n,
 \qquad
 \Delta_n=(-1)^n[n+1],
\]
and let $\Omega_N$ be its cutoff at $n=N$.  Fusion contains the vacuum
$s_0$ in $s_is_j$ precisely when $i=j$, with coefficient one.

\begin{proposition}[Vacuum-square obstruction]
\label{p4:retained:prop:c09-vacuum-square}
The vacuum coefficient of the cutoff square is
\[
 [s_0](\Omega_N^2)=\sum_{i=0}^{N}\Delta_i^2.
\]
With
\[
 [n+1]=A^{-2n}R_n(A),
 \qquad R_n(A)=1+A^4+\cdots+A^{4n},
\]
the next increment is
\[
 \Delta_{N+1}^2=A^{-4(N+1)}R_{N+1}(A)^2.
\]
Its $A$-adic valuation tends to $-\infty$, and its magnitude diverges for
$|A|<1$.  Thus $\Omega_\infty^2$ is not defined in the naive disk
completion.  At $A=1$, the increments are $(N+2)^2$, so the same cutoffs
also fail first-stage cyclotomic Cauchy convergence.
\end{proposition}

\begin{proof}
 The infinite-color obstruction is read from the vacuum coefficient of a
finite cutoff square. Fusion selects equal colors, the balanced
quantum-integer factorization gives the exact negative disk valuation of the
next increment, and specializing at the cyclotomic point turns the same
increment into quadratic growth. The two convergence failures therefore
come from the same cutoff viewed in the two topologies.

The fusion rule gives the vacuum coefficient.  The displayed factorization
of the balanced quantum integer gives the exact valuation
$-4(N+1)$ because $R_{N+1}(0)=1$.  Substitution $A=1$ gives
$\Delta_n=(-1)^n(n+1)$.
\end{proof}

The infinite color is rigorously useful as a weak capping distribution on
a declared test domain.  The proposition only rules out treating a fixed
unnormalized color cutoff as an idempotent in the naive coefficient
topology.

\subsection{Scalar extension erases the simultaneous disk-adic/cyclotomic filtration}

Let
\[
 I_N=q^N(q;q)_N\Lambda
\]
in a non-Laurent polynomial ring $\Lambda$.  The two factors encode
different smallness conditions.

\begin{proposition}[Scalar-extension collapse]
\label{p4:retained:prop:c09-scalar-collapse}
For every $N$:
\begin{enumerate}
\item $q^N(q;q)_N$ is a unit in an algebraic Laurent-series field
      $\C((q))^{\mathrm{alg}}$;
\item in $\C[[q]]$, $(q;q)_N$ is a unit and
      $I_N\C[[q]]=q^N\C[[q]]$;
\item if $q$ is a Laurent monomial in $A$, then localization at $A$ makes
      $q^N$ a unit and retains only the cyclotomic factor.
\end{enumerate}
\end{proposition}

\begin{proof}
 Scalar extension is tested factor by factor. The cyclotomic factors are units
in the disk power-series ring, while the disk factor becomes a unit after
passing to a Laurent field; localizing in the surgery variable removes the
disk filtration as well. Each allowed extension therefore forgets one of the
two smallness conditions.

Every factor $1-q^k$ has constant coefficient one and is invertible in
$\C[[q]]$.  The Laurent-series field also contains $q^{-N}$.  If $q$ is a
Laurent monomial in $A$, it is invertible after localizing $A$.  The three
claims follow.
\end{proof}

A vector space over a Laurent field can host generic recoupling operators,
but it cannot remember simultaneous disk-adic and cyclotomic divisibility.  The
non-Laurent lattice must be chosen before scalar extension.

\subsection{Opposite twists force different disk chambers}

The local twist obstruction is already visible on one color line.

\begin{theorem}[Two-sided color-line obstruction]
\label{p4:retained:thm:c09-two-sided-twist}
Let $\Lambda_y$ be a discrete valuation ring with uniformizer $y$ and
fraction field $F$.  On $Fe_n$, let
\[
 Te_n=(-1)^ny^{n(n+2)}e_n.
\]
For $n>0$, no rank-one fractional $\Lambda_y$-lattice spanning $Fe_n$ is
preserved by both $T$ and $T^{-1}$.
\end{theorem}

\begin{proof}
 The two-sided twist obstruction reduces every rank-one fractional lattice to
a single valuation shift. That shift cancels from preservation by the twist
and its inverse, whose valuations have opposite signs for every nonzero
color. Hence one fixed diagonal lattice cannot serve both directions; the
positive repair is to let arrows move between declared disk chambers.

Every fractional ideal in a discrete valuation ring is principal, so such a
lattice is $y^w\Lambda_ye_n$ up to a unit.  The basis weight $w$ cancels
from the preservation condition.  The valuations of $T$ and $T^{-1}$ are
$n(n+2)$ and $-n(n+2)$, and both are nonnegative only for $n=0$.
\end{proof}

The theorem rules out one color-split lattice and every diagonal monomial
renormalization.  It does not rule out a non-diagonal enlargement.  Its
positive conclusion is architectural: use a chamber family with arrows
\[
 U_{\gamma,c}:L_c\longrightarrow L_{\gamma c}
\]
rather than demand that every generator preserve one disk lattice.

\subsection{Exact disk damping and its sign wall}

Set $Q=A^4$ for this calculation.  For genus $g>1$, the empty-channel term
of the generic Yang--Mills distribution is
\[
 Y_{g,n}=[n+1]^{2-2g}
 =A^{4n(g-1)}R_n(A)^{2-2g}
 =Q^{n(g-1)}
   \left(\frac{1-Q}{1-Q^{n+1}}\right)^{2g-2}.
\]
It has exact $A$-valuation $4n(g-1)$, so the untwisted tail is
coefficientwise disk-coercive.  For
\[
 \theta_n=(-1)^nA^{n(n+2)},
\]
one instead obtains
\begin{align*}
 \ord_A(Y_{g,n}\theta_n)&=n^2+(4g-2)n,\\
 \ord_A(Y_{g,n}\theta_n^{-1})&=-n^2+(4g-6)n.
\end{align*}
The first is proper and the second is unbounded below.  Replacing $A$ by
$A^{-1}$ exchanges the two sectors.

A related local genus-two channel makes the wall especially transparent.
Let $c=m+n-1$ and let $\kappa\in\{0,1,2\}$ encode the raw-row,
metric-symmetric, and raw-column gauges.  For
\[
 \mathsf K_{m,n,\kappa}(t)=[t+1]_y^\kappa y^{c\,t(t+2)},
\]
the inside and outside degrees are
\[
 v_{\mathrm{in}}\mathsf K=c\,t(t+2)-2\kappa t,
 \qquad
 v_{\mathrm{out}}\mathsf K=-c\,t(t+2)-2\kappa t.
\]
Hence the inside chamber is coercive when $m+n>1$, the outside chamber when
$m+n<1$, and the wall $m+n=1$ is noncoercive in every displayed gauge.
Gauge changes alter the linear term, not the quadratic wall.

\begin{computation}[Escaping ray in the literal Poincar\'e kernel]
\label{p4:retained:comp:c09-poincare-ray}
For every even $t\geq0$, one fully resolved path in the marked genus-two
Poincar\'e word has
\[
 v_{\mathrm{in}}(\operatorname{path}_t)=-3t(7t+16),
 \qquad
 v_{\mathrm{out}}(\operatorname{path}_t)=3t(11t+4).
\]
The formulas follow by summing the exact twist and recoupling degrees along
that admissible ray and were checked symbolically over the integers.  The
negative first formula disproves termwise coercivity of the literal inside
expansion.  The positive second formula is evidence only: one ray cannot
prove global coercivity of the outside expansion.
\end{computation}

\subsection{What a chamber trace must contain}

A generic chiral construction therefore needs, for each genus and chamber,
a completed multiplier algebra $\widehat{\mathcal A}_{g,c}$, a completed
handlebody module $\widehat{\mathcal M}_{g,c}$, a right vacuum $v^+_{H,c}$,
a left cotest $\lambda^-_{H,c}$, lifted implementers
$u_{\widetilde\phi,c}$, and a trace or pairing on an explicitly declared
product domain.  The required identities include
\begin{align*}
 u_{\widetilde\phi}xu_{\widetilde\phi}^{-1}&=\alpha_\phi(x),&
 u_{\widetilde\phi\widetilde\psi}
   &=u_{\widetilde\phi}u_{\widetilde\psi},\\
 u_{h_+}v^+_H&=v^+_H,&
 \lambda^-_Hu_{h_-}&=\lambda^-_H,
\end{align*}
as well as slide annihilation, anomaly normalization, sector-transition cocycles, and
stabilization.

The finite-root trace theorem supplies the model for these identities.  The
no-descent and two-sided-twist theorems prove that the generic objects cannot
be obtained by simply reusing one identity-double row and one color lattice
for every filling and both twist directions.

\section[Joint Completions and Finite-Stage Representatives]
{Simultaneous Disk-Adic and Cyclotomic Completions with Compatible Finite-Stage Representatives}
\label{p4:retained:ch:joint-completion-basics}

The chamber analysis dictates a non-Laurent coefficient lattice, but it
does not yet couple disk and cyclotomic convergence.  Start with a marked
boundary state and retain one finite representative for its later disk
reading and root-of-unity cap.  At every finite stage the two ideals are
comaximal, so the Chinese remainder theorem separates the two residues,
without freeness or flatness assumptions on the module.

The remaining issue is compatibility through the stages.  A single sequence
of finite polynomials must have increments in both ideals to represent both
limits.  This common-origin condition couples the representatives; it does
not identify the completed targets.  The section first constructs the finite
splitting and then states the exact approximation conditions that survive
passage to inverse limits.

\subsection{The coefficient ring and the joint regulator}

Use the standard polynomial, Laurent, and generic rings
\[
 \Lambda=\Z[A],\qquad R=\Z[A,A^{-1}],\qquad \FA=\Q(A),
\]
and put $q=A^2$.  For $N\geq0$, define
\[
 P_N(A)=(q;q)_N=\prod_{k=1}^{N}(1-A^{2k}),
 \qquad
 \mathfrak j_N=A^{2N}P_N(A).
\]
Thus $P_0=\mathfrak j_0=1$; this stage-zero value is used for height-zero
approximant terms.  Unless explicitly stated otherwise, the finite-stage CRT
statements below assume $N\geq1$.
We use the same symbols for the generated principal ideals when no
confusion is possible.  The filtrations are nested because
\[
 \mathfrak j_{N+1}=A^2(1-A^{2N+2})\mathfrak j_N
 \qquad(N\geq0).
\]
The factor $A^{2N}$ measures order at the disk origin; $P_N$ measures
cyclotomic divisibility.
The product ideals therefore define the simultaneous disk-adic and
cyclotomic filtration.  As in the local terminology introduced above,
``disk--cyclotomic'' abbreviates this product-ideal construction.

\begin{proposition}[No naive common skein base change]
\label{p4:retained:prop:c10-no-naive-base-change}
For $N\geq1$, the quotient $\Lambda/(\mathfrak j_N)$ is not a coefficient ring to which
the ordinary Kauffman two-handle theorem can be directly base changed:
the image of $A$ is not invertible.  If $A$ is localized first, then
\[
 \mathfrak j_NR=P_NR,
\]
so the disk factor disappears.  Joint finite stages must therefore be
understood as quotients of declared polynomial lattices inside a generic
$\FA$-skein space, not as Kauffman skein modules over
$\Lambda/(\mathfrak j_N)$.
\end{proposition}

\begin{proof}
 The base-change failure is detected before any skein calculation: the
polynomial quotient contains a nonzero class killed by the image of the
parameter, so that parameter is not invertible. Localizing first makes the
disk monomial a unit and removes the disk filtration. The joint stage must
therefore remain a polynomial-lattice quotient inside the generic skein
space.

The nonzero class of $A^{2N-1}P_N$ in
$\Lambda/(A^{2N}P_N)$ is killed by $A$, so $A$ is a zero divisor and cannot
be a unit.  In $R$, the factor $A^{2N}$ is a unit, giving the displayed
equality of ideals.
\end{proof}

This is the coefficient-ring distinction behind the raw and saturated
relations of Section~\ref{p4:retained:ch:raw-saturated}: first define
the genuine slide submodule over $R$, intersect its appropriate span with a
polynomial lattice, and only then reduce by $\mathfrak j_N$.

\subsection{Complementary CRT idempotents}

The two factors of $\mathfrak j_N$ are comaximal because $P_N(0)=1$.
The following explicit complementary idempotents implement the Chinese
remainder projection for every module.

\begin{lemma}[Integral B\'ezout identity and complementary CRT idempotents]
\label{p4:retained:lem:c10-bezout}
For $N\geq1$, let $b_N(A)$ be the truncation through degree $2N-1$ of the formal power
series $P_N(A)^{-1}$.  Then $b_N\in\Z[A]$ and there is an
$a_N\in\Z[A]$ such that
\[
 a_NA^{2N}+b_NP_N=1.
\]
The two elements
\[
 e_N^{\mathrm{disk}}=b_NP_N,
 \qquad
 e_N^{\mathrm{cyc}}=a_NA^{2N}=1-e_N^{\mathrm{disk}}
\]
are complementary orthogonal idempotents modulo $\mathfrak j_N$, with
\begin{align*}
 e_N^{\mathrm{disk}}&\equiv1\pmod {A^{2N}},&
 e_N^{\mathrm{disk}}&\equiv0\pmod {P_N},\\
 e_N^{\mathrm{cyc}}&\equiv0\pmod {A^{2N}},&
 e_N^{\mathrm{cyc}}&\equiv1\pmod {P_N}.
\end{align*}
\end{lemma}

\begin{proof}
 The constant term of \(P_N\) makes its truncated inverse integral, and the
truncation converts the formal inverse into a finite Bézout separator modulo
the disk power. The two complementary residues are then obtained by the
selector pair; no freeness of a later module is involved at this stage.

Recursive inversion of a polynomial with constant coefficient one has
integral coefficients.  Truncation gives $b_NP_N\equiv1\pmod {A^{2N}}$,
so $(1-b_NP_N)/A^{2N}$ is the required $a_N$.  The congruences are
immediate.  They imply idempotence and orthogonality modulo the product
ideal.
\end{proof}

\paragraph{The one-holed-torus model.}
For a marked one-holed torus, keep a boundary state as a vector in the
declared polynomial lattice before capping it with the complementary solid
torus. The cap supplies the root-of-unity reading, while the same finite
polynomial representative can be read at the disk origin. A single Laurent
skein module cannot carry both readings: localizing makes the disk factor a
unit, whereas retaining the polynomial parameter prevents a direct base
change of the ordinary skein relation. The module CRT below is the
finite-stage device that keeps these two readings attached to one
representative.  Figure~\ref{p4:fig:one-holed-torus-running} records this
model and the later root-fiber pairing and cap without adding an evaluation
map on the completed disk coordinate.

\subsection{The module Chinese remainder theorem}

\begin{theorem}[Module CRT]
\label{p4:retained:thm:c10-module-crt}
For $N\geq1$ and every $\Lambda$-module $M$, the diagonal map
\[
 \Theta_{M,N}:M/\mathfrak j_NM
 \longrightarrow
 M/A^{2N}M\times M/P_NM,
 \qquad [x]\longmapsto([x],[x]),
\]
is a natural isomorphism.  No flatness, torsion-freeness, finite generation,
or freeness hypothesis on $M$ is required.  Its inverse is
\[
 ([x],[y])\longmapsto
 [e_N^{\mathrm{disk}}x+e_N^{\mathrm{cyc}}y]_{\mathfrak j_N}.
\]
\end{theorem}

\begin{proof}
The two selectors show directly that the proposed inverse has the requested
disk and cyclotomic residues, proving surjectivity.  For injectivity it is
enough to prove
\[
 A^{2N}M\cap P_NM=A^{2N}P_NM.
\]
If $x=A^{2N}u=P_Nv$ lies in the intersection, the B\'ezout identity gives
\[
 x=(a_NA^{2N}+b_NP_N)x
   =a_NA^{2N}P_Nv+b_NP_NA^{2N}u,
\]
which lies in the product submodule.  The reverse inclusion is immediate.
Naturality follows because the selectors are central scalars.
\end{proof}

\begin{corollary}[CRT after relations]
\label{p4:retained:cor:c10-crt-after-relations}
For every submodule $X\subset M$,
\[
 \frac{M}{X+\mathfrak j_NM}
 \cong
 \frac{M}{X+A^{2N}M}\times
 \frac{M}{X+P_NM}.
\]
Equivalently,
\[
 (X+A^{2N}M)\cap(X+P_NM)=X+\mathfrak j_NM.
\]
\end{corollary}

\begin{proof}
 The relation submodule is absorbed first by passing from \(M\) to \(M/X\).
The module CRT on that quotient supplies both the product decomposition and
the intersection identity, so adding relations does not require a new
flatness or torsion argument.

Apply Theorem~\ref{p4:retained:thm:c10-module-crt} to the module $M/X$.
\end{proof}

In particular, the statement applies equally to raw or saturated full-slide
quotients.  It does not assert that either root fiber is the reduced RT
state space; that remains a separate non-flat specialization problem.

\subsection{Split inverse limits}

Define
\[
 \widehat M_{\mathrm{joint}}=
   \varprojlim_NM/\mathfrak j_NM,
 \qquad
 \widehat M_{\mathrm{disk}}=
   \varprojlim_NM/A^{2N}M,
 \qquad
 \widehat M_{\mathrm{cyc}}=
   \varprojlim_NM/P_NM.
\]

\begin{theorem}[Split joint completion]
\label{p4:retained:thm:c10-split-completion}
For every $\Lambda$-module $M$, there is a canonical natural isomorphism
\[
 \boxed{
 \widehat M_{\mathrm{joint}}
 \cong
 \widehat M_{\mathrm{disk}}\times\widehat M_{\mathrm{cyc}}.}
\]
For $M=\Lambda$, the disk factor is $\Z[[A]]$, while the cyclotomic factor
is
\[
 \varprojlim_N\Z[A]/((A^2;A^2)_N).
\]
\end{theorem}

\begin{proof}
For the disk factor we use the ordinary \(A\)-adic filtration.

The finite-stage CRT maps commute with every reduction map.  Take inverse
limits and use that finite products commute with inverse limits.  The ideals
$(A^{2N})$ are cofinal with the ordinary $A$-adic ideals, yielding
$\Z[[A]]$.
\end{proof}

The product theorem makes the independence of the two coordinates exact.
It also explains why a distinguished compatible disk--cyclotomic lift is extra data: the
cyclotomic coordinate alone does not choose the disk coordinate, as proved
in Theorem~\ref{p4:retained:thm:c07-no-continuous-map}.

\subsection{Strict common-origin approximants}

\begin{definition}[Finite-stage representative sequence]
A sequence $f_N\in M$ is a strict common-origin sequence when
\[
 f_{N+1}-f_N\in\mathfrak j_NM
\]
for every $N$.  The same finite representatives then define both the disk
and cyclotomic limits.
\end{definition}

\begin{theorem}[Criterion for a finite-stage representative sequence]
\label{p4:retained:thm:c10-common-criterion}
For a sequence $f_N\in M$, the following are equivalent:
\begin{enumerate}
\item $f_{N+1}-f_N\in\mathfrak j_NM$ for every $N$;
\item simultaneously,
\[
 f_{N+1}-f_N\in A^{2N}M,
 \qquad
 f_{N+1}-f_N\in P_NM
\]
for every $N$.
\end{enumerate}
The quotient version is obtained by adding one fixed relation submodule
$X$ to all three conditions.
\end{theorem}

\begin{proof}
 The common-origin condition is exactly the intersection of the disk and
cyclotomic increment conditions. The finite-stage CRT identifies that
intersection with the joint regulator ideal, while the quotient formulation
simply carries one fixed relation submodule through the same calculation.

Use the intersection identity in
Theorem~\ref{p4:retained:thm:c10-module-crt}, or its quotient form in
Corollary~\ref{p4:retained:cor:c10-crt-after-relations}.
\end{proof}

The word ``same'' is essential.  One disk-Cauchy sequence and an unrelated
cyclotomic-Cauchy sequence determine a pair in the split product, but they do
not exhibit a common kernel or a common family of finite polynomials.

\begin{theorem}[Constructive bicoercive cutoff]
\label{p4:retained:thm:c10-bicoercive-cutoff}
Let $T_x\in M$ for $x$ in a countable set $X$.  Suppose proper functions
$h,d:X\to\Z_{\geq0}$ satisfy
\[
 T_x\in P_{h(x)}M,
 \qquad
 T_x\in A^{2d(x)}M.
\]
Set
\[
 X_N=\{x:h(x)<N\ \text{or}\ d(x)<N\},
 \qquad
 f_N=\sum_{x\in X_N}T_x.
\]
Then $X_N$ is finite and $f_{N+1}-f_N\in\mathfrak j_NM$.
\end{theorem}

\begin{proof}
 The bicoercive cutoff uses two independent properness tests. Proper height
makes each finite lower set a finite marked-state sum, while the disk and
cyclotomic bounds force every new layer into both branch ideals. Their
intersection is the joint regulator ideal, so successive finite sums define
one common-origin limit.

Properness makes each of the two sublevel sets finite, hence also their
union.  Every term in the new layer has $h(x),d(x)\geq N$.  The layer lies
in both $P_NM$ and $A^{2N}M$, hence in their intersection
$\mathfrak j_NM$.
\end{proof}

A layerwise variant only asks that the sum of each new finite layer lie in
the two branch ideals.  It therefore permits exact equal-degree
cancellation without assuming termwise positivity.

\subsection{Restricted completions and infinite matrices}

Let $X$ be countable and let
\[
 L(X)=\Lambda^{(X)}
\]
be the free direct-sum lattice.  Its joint completion is naturally the
restricted product
\[
 \widehat L_{\mathrm{joint}}(X)=
 \left\{(a_x)\in\prod_{x\in X}\widehat\Lambda_{\mathrm{joint}}:
 \begin{array}{l}
 \text{for every }N,\text{ all but finitely many }a_x\\[-1mm]
 \text{vanish modulo }\mathfrak j_N
 \end{array}
 \right\}.
\]

\begin{theorem}[Restricted-column criterion]
\label{p4:retained:thm:c10-restricted-columns}
A matrix $U=(u_{yx})$ over $\widehat\Lambda_{\mathrm{joint}}$ defines a
continuous map
\[
 U:\widehat L_{\mathrm{joint}}(X)\longrightarrow
 \widehat L_{\mathrm{joint}}(Y)
\]
if and only if every column is restricted:
\[
 \text{for all }x,N,\qquad
 u_{yx}\equiv0\pmod{\mathfrak j_N}
 \quad\text{for all but finitely many }y.
\]
Restricted matrices are closed under composition.
\end{theorem}

\begin{proof}
 At a fixed stage, a restricted-product input has finite support, so
continuity is exactly the requirement that each surviving column have finite
output support modulo \(\mathfrak j_N\).  The same finite-support observation
applied to a composite proves closure under composition.  This is a
completion-theoretic support test, not a basis-change identity.

Modulo $\mathfrak j_N$, an input has finite support.  Its image has finite
support precisely when each of the finitely many columns it uses has finite
support at that stage.  Conversely, the image of a basis vector is one
column, so continuity forces that column to be restricted.  For a composite
and one fixed input column, only finitely many intermediate indices survive
modulo $\mathfrak j_N$; the finite union of the corresponding restricted
output supports is finite.
\end{proof}

This criterion detects a basic failure of the ordinary color-basis Hopf
kernel.  After removing a Laurent monomial, its entry is
\[
 G_{mn}(q)=1+q+\cdots+q^{(m+1)(n+1)-1}.
\]
For a fixed $n$,
\[
 G_{mn}(1)=(m+1)(n+1)\ne0
\]
for infinitely many $m$.  Thus the column is not restricted even modulo
$1-q$, and multiplying rows or columns by monomials cannot change the value
at $q=1$.  A non-diagonal cyclotomic basis is necessary.

\subsection{A diagonal annular seed}

In the representation ring, define
\[
 P_n^{\mathrm H}=\prod_{i=0}^{n-1}
 \left(V_1-v^{2i+1}-v^{-2i-1}\right),
\]
and in its even subalgebra define
\[
 S_n^{\mathrm H}=\prod_{i=1}^{n}
 \left(V_1^2-(v^i+v^{-i})^2\right).
\]
These are bases of two different modules.  Their Hopf pairing is diagonal:
\[
 \langle P_m^{\mathrm H},S_n^{\mathrm H}\rangle
   =\delta_{mn}\{2m+1\}_{2m}.
\]
These two integral bases and their diagonal pairing are Habiro's
construction \cite{Habiro}.
With $q=v^2$, the polynomial part of the diagonal norm, up to sign and a
Laurent monomial, is
\[
 D_n(q)=q^n\prod_{j=2}^{2n+1}(1-q^j).
\]

\begin{theorem}[Annular joint tail]
\label{p4:retained:thm:c10-annular-tail}
For every $n\geq N\geq0$,
\[
 D_n(q)\in q^N(q;q)_N\Z[q].
\]
\end{theorem}

\begin{proof}
 The annular tail is certified coefficientwise by two independent factors: the
leading monomial supplies the disk order, and counting each cyclotomic factor
in the product supplies the required \(P_N\)-divisibility. This is a pairing
tail estimate, not an assertion that the two annular bases define one
invertible operator.

The monomial supplies $q^N$.  For $d\geq2$, the exponent of the cyclotomic
polynomial $\Phi_d(q)$ in the product is
\[
 \left\lfloor\frac{2n+1}{d}\right\rfloor
 \geq\left\lfloor\frac Nd\right\rfloor,
\]
its exponent in $(q;q)_N$.  For $d=1$, the product has $2n$ factors and
again supplies at least the required $N$.
\end{proof}

This is a pairing-tail theorem, not an invertible annular $S$ operator: the
two displayed families are not bases of the same module.  A relative
operator still needs source and target lattices, boundary colors, inverse
basis shifts, and the restricted-column property.

\subsection{Literal Poincar\'e finite-stage representatives}

The modified Poincar\'e series has the exact summands
\[
 T_n(q)=q^n(q^n;q)_n.
\]
This is the distinguished joint formula in Habiro's source
\cite{Habiro}.
For $n\geq1$,
\[
 (q^n;q)_n
 =\frac{(q;q)_{2n-1}}{(q;q)_{n-1}}
 =(q;q)_n\genfrac{[}{]}{0pt}{}{2n-1}{n}_q,
\]
and therefore
\[
 T_n(q)=q^n(q;q)_n\genfrac{[}{]}{0pt}{}{2n-1}{n}_q
 \in q^n(q;q)_n\Z[q].
\]

\begin{theorem}[Poincar\'e finite-stage representatives]
\label{p4:retained:thm:c10-poincare-common}
The literal partial sums
\[
 B_N(q)=\sum_{n=0}^{N-1}q^n(q^n;q)_n
\]
satisfy
\[
 B_{N+1}-B_N\in q^N(q;q)_N\Z[q].
\]
They therefore define one joint element whose disk and cyclotomic
projections come from the same finite polynomials.
\end{theorem}

\begin{proof}
 The displayed factorization puts the Poincaré summand at stage \(n\)
in both required ideals: its leading power supplies the disk order, and its
cyclotomic product supplies the divisibility.  The literal partial sums
therefore represent both limits through the same finite polynomials.

The increment is $T_N$, and the preceding factorization gives the required
divisibility.
\end{proof}

This explicit compatible disk--cyclotomic lift is special data supplied by the formula.  It is not
obtained from the closed cyclotomic coordinate by a continuous map.

\addtocontents{toc}{\protect\pagebreak}
\subsection{Proper-height approximants after the slide quotient}

\leavevmode\newline
Let $L=\bigoplus_{\lambda\in X}\Lambda u_\lambda$ be a declared polynomial
lattice, let $H:X\to\Z_{\geq0}$ be proper, and let
$\mathscr X\subset L$ be either a raw or saturated full-slide relation
lattice.  Put
\[
 C_N=\{\lambda:H(\lambda)<N\}.
\]
For a polynomial coefficient family $x=(x_\lambda)$, define
\[
 v_N(x)=
 \left[
 \sum_{\lambda\in C_N}
 \mathfrak j_{H(\lambda)}x_\lambda u_\lambda
 \right]
 \in L/(\mathscr X+\mathfrak j_NL).
\]

\begin{theorem}[Quotient-valued finite-stage representatives]
\label{p4:retained:thm:c10-quotient-approximants}
The classes $v_N(x)$ are compatible under the stage transition maps and
define an element
\[
 \varprojlim_NL/(\mathscr X+\mathfrak j_NL).
\]
More generally, if $C\subset C'$ are finite lower sets and
\[
 \nu(C)=\min_{\lambda\notin C}H(\lambda),
\]
then the corresponding finite sums differ by an element of
$\mathfrak j_{\nu(C)}L$.
\end{theorem}

\begin{proof}
 Proper height makes each finite stage a finite marked-state sum, while the
regulator \(\mathfrak j_N\) makes the new height layer invisible at the
preceding stage.  This gives a common joint limit in the quotient; an exact
groupoid arrow transports it only when it transports both the lattice and
the declared relation submodule.

The new terms from stage $N$ to stage $N+1$ have height $N$ and hence carry
the factor $\mathfrak j_N$.  They vanish at stage $N$.  The same argument
with $\nu(C)$ proves the lower-set statement.
\end{proof}

The finite-stage module itself need not have finite rank.  Finiteness of the
approximant comes from properness of $H$.  If an exact $\Lambda$-linear
groupoid arrow transports both $L$ and $\mathscr X$, it transports every
$v_N$ and its joint limit exactly.  This comparison is based at one declared
source chamber; it does not compare independently chosen height sections or
cotests in unrelated chambers.

Finally, a scalar sequence appears only after choosing compatible cotests
\[
 \epsilon_N:L\longrightarrow\Lambda/(\mathfrak j_N)
\]
which annihilate $\mathscr X$.  The universal property of the quotient says
that this condition is both necessary and sufficient for descent.  The CRT,
restricted completion, and proper-height regulator construct the domain of
such a cap; they do not manufacture the nonzero root-specialized cap, its one-sided
handlebody covariance, or its stabilization normalization.

\section{Regulated Lattices from the Generic Lollipop Basis}
\label{p4:retained:ch:lollipop-lattices}

To make the two completion problems calculable, we first need a lattice whose
basis records color growth and whose pairing is controlled.  This section
starts from the established generic lollipop basis and builds the particular
Newton-corrected, regulated polynomial lattice used by the later chamber and
cap constructions.  Thus ``lollipop lattice'' below names the present lattice
construction, not a claim that every lattice associated with a lollipop basis
has the same definition.

The construction has three separate ingredients: a generic orthogonal
lollipop basis, a proper height on its color set, and a regulator which is
simultaneously small in the disk and cyclotomic topologies.  Proper height
makes each cutoff finite; the regulator places the pairing increments in
both filtration ideals, so the finite pairings define one joint
inverse-limit class.  No mapping-class or filling assertion is needed for
this first layer.  The relative and higher-genus lollipop normalizations are
those of integral TQFT \cite{GilmerMasbaum}; the cyclotomic regulator follows
the Habiro filtration \cite{Habiro}.

The intended topological test is to cap a marked handlebody state with its
complementary handlebody.  The non-Laurent lattice records the states used in
this pairing, and the joint inverse-limit class supplies controlled finite
approximants for both specializations.  The choice of cap remains separate
from the basis and regulator.

\subsection{The coefficient system and the joint ideals}

Let
\[
  \Lambda=\mathbb Z[A],\qquad q=A^2,\qquad \FA=\mathbb Q(A),
\]
and, for $N\geq 0$, put
\[
  C_N=(q;q)_N=\prod_{j=1}^N(1-q^j),\qquad
  J_N=q^NC_N=A^{2N}(A^2;A^2)_N.
\]
The ideals are nested because
\[
  \frac{J_h}{J_N}
  =J_{h-N}\genfrac{[}{]}{0pt}{}{h}{N}_q\in\Lambda
  \qquad (h\geq N).
\]
We write
\[
  \widehat\Lambda_J=\varprojlim_N\Lambda/(J_N).
\]
The factor $A^{2N}$ makes a $J_N$-small term small at $A=0$, while
$(q;q)_N$ kills it at every $q$-root whose order is at most $N$.  A single
sequence with increments in $(J_N)$ is therefore a literal common-origin
sequence for the two topologies.

\subsection{Relative Newton lollipops}

Fix a one-holed torus whose boundary has color $2c$.  Let $L_{c,n}$ denote
the usual generic lollipop basis and let $z$ be the core curve.  Set
\[
  \lambda_i=-q^{i+1}-q^{-i-1},\qquad
  Q_n^{(c)}=L_{c,0}\prod_{i=c}^{c+n-1}(z-\lambda_i).
\]
These are Newton interpolation products in the core variable $z$, at the
successive nodes $\lambda_c,\lambda_{c+1},\ldots$, multiplied by
$L_{c,0}$.  The basis assertion below is over $\FA$; polynomial clearing
and regulation are separate steps.  The relative Hopf pairing will be
denoted by $B_c$.

\begin{theorem}[Generic relative Newton basis]
\label{p4:retained:thm:c11-newton}
For every $c\geq0$, the vectors $Q_n^{(c)}$, $n\geq0$, form a monic
triangular basis over $\FA$ and are pairwise orthogonal for $B_c$.
\end{theorem}

\begin{proof}
Multiplication by $z$ is monic raising in the lollipop filtration, so the
change from $L_{c,n}$ to $Q_n^{(c)}$ is unitriangular.  Encircling
$L_{c,m}$ by a color-one core has eigenvalue $\lambda_{c+m}$.  If $k>0$,
the first argument of
$B_c(Q_{n+k}^{(c)},Q_n^{(c)})$ contains $z-\lambda_{c+m}$ for every
$0\leq m\leq n$ appearing in the second argument, hence annihilates each
term.  Symmetry gives orthogonality in the reverse order.
\end{proof}

Write
\[
  \eta_{c,n}=B_c(Q_n^{(c)},Q_n^{(c)}),\quad
  L=c+n+1,\quad M=2c+n+1,
\]
and
\[
  D(c,n)=(c+n)^2+3c+2n.
\]
The generic norm obtained from the lollipop evaluation is
\[
 \eta_{c,n}=q^{-c(c+1)/2}\{n\}!\{2c+2n+1\}!!
 \{2c+n+1\}^{+}!
 \frac{(\{c\}_q!)^2}{\{1\}_q\{2c\}_q!}.
\]

\begin{theorem}[Exact norm factorization]
\label{p4:retained:thm:c11-norm}
One has
\[
 \eta_{c,n}=(-1)^cq^{-D(c,n)}
 \frac{(q;q)_n(q;q^2)_L(-q;q)_M}
 {(1-q^2)\genfrac{[}{]}{0pt}{}{2c}{c}_{q^2}}.
\]
The quotient after the Laurent monomial is removed lies in $\mathbb Z[q]$
and is divisible by $(q;q)_n$.  Consequently
\[
 \mathcal D_{c,n}:=q^{D(c,n)+n}\eta_{c,n}
 \in q^n(q;q)_n\mathbb Z[q],
 \qquad \operatorname{ord}_q\mathcal D_{c,n}=n.
\]
\end{theorem}

\begin{proof}
 The norm factorization is obtained by substituting the three quantum-integer
identities, collecting the Laurent powers into the declared exponent, and
then comparing cyclotomic exponents by residue class. The residual polynomial
has constant coefficient one, so the exponent comparison gives the stated
divisibility and sharp disk order; the extra monomial is what supplies the
nonzero disk order.

Use
\[
 \{j\}=-q^{-j/2}(1-q^j),\quad
 \{j\}^{+}=q^{-j/2}(1+q^j),\quad
 \{j\}_q=-q^{-j}(1-q^{2j}).
\]
Collecting Laurent powers gives $-D(c,n)$.  For a cyclotomic polynomial
$\Phi_d(q)$, the exponent in the numerator is
\[
 e_d=\left\lfloor\frac nd\right\rfloor
 +\mathbf1_{d\,\mathrm{odd}}
   \left\lfloor\frac{L+(d-1)/2}{d}\right\rfloor
 +\mathbf1_{d\,\mathrm{even}}
   \left\lfloor\frac{M+d/2}{d}\right\rfloor,
\]
whereas the denominator exponent is
\[
 \delta_d=\mathbf1_{d=1\text{ or }2}
 +\left\lfloor\frac{2c\gcd(d,2)}d\right\rfloor
 -2\left\lfloor\frac{c\gcd(d,2)}d\right\rfloor.
\]
A residue-class check, separately for odd $d$, even $d>2$, and $d=1,2$,
gives
\[
 e_d-\delta_d\geq\left\lfloor\frac nd\right\rfloor.
\]
These are precisely the cyclotomic exponents of $(q;q)_n$.  The residual
polynomial has constant coefficient one, proving both divisibility and the
sharp disk order.
\end{proof}

The extra factor $q^n$ is essential: multiplying only by $q^{D(c,n)}$
clears the Laurent pole but leaves disk order zero.

\paragraph{Worked checkpoint.}
For the first nonvacuum relative lollipop, $c=0$ and $n=1$, the normalized
norm is
\[
 \mathcal D_{0,1}=q(1-q)^2(1+q^2)(1+q+q^2)
 =q(1-q)(1-q^3)(1+q^2).
\]
Thus
\[
 \frac{\mathcal D_{0,1}}{J_1}=(1-q^3)(1+q^2)\in\mathbb Z[q],
 \qquad \ord_q\mathcal D_{0,1}=1.
\]
This is the smallest nontrivial instance in which the disk and cyclotomic
factors occur simultaneously.

\subsection{Orthogonal lollipops in arbitrary genus}

Let $G$ be a lollipop spine in a genus-$g$ handlebody.  Write a generic
admissible coloring as $\lambda=(a,b,c_{\rm tree})$: the stick colors are
$2a_i$, the loop colors are $a_i+b_i$, and $c_{\rm tree}$ records the
remaining tree colors.  Denote the countable color set by $X_G$.  The
generic divided lollipop vectors $\widetilde b_\lambda$ are obtained by
taking the Newton factor in each handle and the ordinary clasped graph on
the remaining tree.

\begin{theorem}[Generic arbitrary-genus orthogonality]
\label{p4:retained:thm:c11-global-orthogonality}
The family $\{\widetilde b_\lambda\}_{\lambda\in X_G}$ is a $\FA$-basis of
the generic graph state space $V_G$.  For the higher-genus Hopf pairing,
\[
 B_G(\widetilde b_\lambda,\widetilde b_\mu)
 =\delta_{\lambda\mu}\eta_\lambda,
 \qquad \eta_\lambda\in \FA^\times.
\]
\end{theorem}

\begin{proof}
 The arbitrary-genus statement is assembled handle by handle. Each Newton
change is triangular and invertible over the generic field, while the
fixed-tree factors supply the remaining basis. Orthogonality is first known
at sufficiently many admissible roots; because each fixed pair gives a
rational function of the parameter, those infinitely many equalities
promote to generic equality.

In each handle the Newton change of basis is triangular and invertible over
$\FA$, so their tensor product, together with the fixed tree basis, is a
basis.  Orthogonality and the factorized norm hold at every sufficiently
large admissible odd level.  For any fixed pair of generic colorings both
sides are rational functions of $A$; equality at infinitely many roots
therefore gives equality in $\FA$.  The diagonal evaluations are nonzero
generically.
\end{proof}

This does not identify one generic $\mathbb Z[q]$-lattice whose
specializations are all prime-level integral lattices.  Jones--Wenzl
recursions have color-dependent denominators, and unbounded colors would
require infinitely many inversions.  The next definition instead chooses a
lattice directly inside $V_G$.

\subsection{Proper-height primal lattices and lattices of test functionals}

Here a \emph{cotest} is a test functional in the algebraic dual.

\begin{definition}
A height $H:X_G\to\mathbb Z_{\geq0}$ is \emph{proper} when
$H^{-1}([0,N))$ is finite for every $N$.  We require $H(0)=0$ in the closed
vacuum sector and may take the maximum of all dynamic edge colors and
derived vertex half-sums.  Put
\[
 \rho_\lambda=J_{H(\lambda)},\qquad
 P_\lambda=\rho_\lambda\widetilde b_\lambda,\qquad
 S_\lambda=\eta_\lambda^{-1}\widetilde b_\lambda,
\]
and define
\[
 L_G^P=\bigoplus_{\lambda}\Lambda P_\lambda,\qquad
 L_G^S=\bigoplus_{\lambda}\Lambda S_\lambda.
\]
If $\widetilde b^\lambda(\widetilde b_\mu)=\delta_{\lambda\mu}$, let
\[
 L_G^{S,*}=\bigoplus_\lambda\Lambda\widetilde b^\lambda.
\]
\end{definition}

The generators may be rational vectors; integrality refers to their
declared coefficient lattices.

\begin{theorem}[Regulated Hopf pairing]
\label{p4:retained:thm:c11-regulated}
For all $\lambda,\mu$,
\[
 B_G(P_\lambda,S_\mu)
 =\widetilde b^\mu(P_\lambda)
 =\delta_{\lambda\mu}J_{H(\lambda)}.
\]
For arbitrary coefficient families $x_\lambda,y_\lambda\in\Lambda$, the
sum
\[
 \sum_{\lambda\in X_G}
 x_\lambda y_\lambda J_{H(\lambda)}
\]
is well defined in $\widehat\Lambda_J$.
\end{theorem}

\begin{proof}
The first identity is immediate from orthogonality.  Modulo $J_N$, only
the finitely many labels with $H(\lambda)<N$ survive, because
$J_{H(\lambda)}$ is a multiple of $J_N$ for every other label.  Hence the
sum is finite at every stage and determines a unique inverse-limit class.
\end{proof}

The formal coefficient products used here are larger than the $J$-adic
completion of the direct sum.  Convergence is supplied by the diagonal
regulator, not by silently identifying those two products.

\subsection{Literal finite lower-ideal pairing representatives and algebraic word chambers}

Let $\mathcal C_N=\{\lambda:H(\lambda)<N\}$.  Define
\[
 K_N(x,y)=\sum_{\lambda\in \mathcal C_N}
 x_\lambda y_\lambda J_{H(\lambda)}.
\]

\begin{theorem}[Common approximants for the disk-adic and cyclotomic filtrations]
\label{p4:retained:thm:c11-common}
Every $K_N$ is a finite polynomial and
\[
 K_{N+1}-K_N
 =\sum_{H(\lambda)=N}x_\lambda y_\lambda J_N
 \in J_N\Lambda.
\]
Thus the same finite formula gives its disk approximation modulo $A^{2N}$
and its cyclotomic approximation at every $q$-root of order at most $N$.
\end{theorem}

\begin{proof}
Proper height makes each color cutoff finite, and the difference between
successive cutoffs is exactly the new height layer. Every term in that layer
carries the same joint regulator \(J_N\), so the finite formula is Cauchy in
both the disk and cyclotomic branches. The later word transport preserves
this construction only when it carries both sides of the pairing.
\end{proof}

Now let $U_p:V_{G_0}\to V_G$ be a word in algebraic recoupling maps: both
$U_p$ and $U_p^{-1}$ have finite columns on the algebraic direct sums.  The
full dual is used on cotests, so no row-finiteness assumption is required.
Set
\[
 L_{G,p}^P=U_pL_{G_0}^P,\qquad
 L_{G,p}^{S,*}=(U_p^{-1})^*L_{G_0}^{S,*}.
\]

\begin{proposition}[Word-chamber covariance]
\label{p4:retained:prop:c11-word}
For an algebraic arrow $a:G\to G'$,
\[
 U_a:L_{G,p}^P\xrightarrow{\sim}L_{G',ap}^P,\qquad
 (U_a^{-1})^*:L_{G,p}^{S,*}\xrightarrow{\sim}L_{G',ap}^{S,*},
\]
and
\[
 \big\langle U_pP_\lambda,(U_p^{-1})^*\widetilde b^\mu\big\rangle
 =\delta_{\lambda\mu}J_{H(\lambda)}.
\]
Consequently the finite common approximants are unchanged under simultaneous
primal and contragredient transport.
\end{proposition}

\begin{proof}
 Word-chamber covariance transports the primal basis and the contragredient
cotest together. The arrow composition identities give the new chamber,
scalar regulator ideals commute with the generic maps, and inverse-dual
pairing preserves the diagonal value. The finite lower-ideal pairing representative is therefore
unchanged only under simultaneous two-sided transport.

The transport identities are definitions and $U_{ap}=U_aU_p$.  Scalar
ideals commute with $\FA$-linear maps.  Finally
$\langle U_pv,(U_p^{-1})^*f\rangle=\langle v,f\rangle$.
\end{proof}

At this stage the word remains part of the chamber label.  Pure recoupling
path independence, endpoint descent, root-specialized caps, full slide
annihilation, stabilization, and comparison with WRT or $\widehat Z$ require
additional theorems developed below.

\section[Opposite Twists and Endpoint Chambers]
{Opposite Twists, Polynomial Endpoints, and Chamber Approximants}
\label{p4:retained:ch:opposite-endpoints}

The generic longitude twist has infinite columns in the Newton basis, so it
is not an endomorphism of the algebraic direct sum.  It nevertheless has
row-finite triangular coordinates, an exact generic inverse, polynomial
source and target endpoint bases, and integral Hopf-contracted kernels after
explicit separable clearing.  These facts produce an arbitrary-genus
chamber system for standard handles without pretending that one
non-Laurent primal lattice is invariant under both twist signs.
The one-holed-torus basis and twist conventions are matched to
\cite{GilmerMasbaum}, with the graphical normalization fixed by
\cite{Costantino}.

\subsection{Positive and negative longitude matrices}

Retain
\[
 \Lambda=\mathbb Z[A],\qquad q=A^2,\qquad \FA=\mathbb Q(A),
 \qquad J_h=q^h(q;q)_h.
\]
For boundary color $2c$, set
\[
 Q_n^{\prime(c)}=\frac{Q_n^{(c)}}{\{n\}!},\qquad
 \{j\}=(-A)^j-(-A)^{-j}.
\]
The positive and negative Kirby multipliers have coefficients
\[
 \gamma_k^+=
 \frac{(-A)^{(k^2+5k)/2}}
      {\prod_{j=1}^k(A^{2j+1}-1)},
 \qquad
 \gamma_k^-=A^{-3k}\gamma_k^+.
\]
With
\[
 C^l_{a,b}=(-1)^l
 \frac{\{a\}!\{b\}!\{a+b+1\}!}
 {\{a-l\}!\{b-l\}!\{a+b+1-l\}!\{l\}!},
\]
define, for $n\geq m$ and $k=l+n-m$,
\[
 b_{n,m,l}^{\pm(c)}=
 C^l_{k,m+c}\frac{\gamma_k^\pm}{\{k\}!}
 \frac{\{n\}!}{\{m\}!},
 \qquad
 b_{n,m}^{\pm(c)}=\sum_{l=0}^{m+c}b_{n,m,l}^{\pm(c)}.
\]
Then
\[
 t_\pm^\star Q_m^{\prime(c)}
 =\sum_{n=m}^{\infty}b_{n,m}^{\pm(c)}Q_n^{\prime(c)},
\]
and the diagonal entries are
\[
 b_{m,m}^{+(c)}=\mu_{c+m},\qquad
 b_{m,m}^{-(c)}=\mu_{c+m}^{-1},\qquad
 \mu_j=(-1)^jA^{j(j+2)}.
\]

Each coefficient $b_{n,m}^{\pm(c)}$ is a finite sum, but a fixed column
has infinitely many rows.  These formulas therefore define formal
lower-triangular matrices; the next proposition asserts an entrywise inverse
identity, not an endomorphism of the algebraic direct sum.

\begin{proposition}[Formal inverse identity]
\label{p4:retained:prop:c12-inverse}
The two infinite lower-triangular matrices $B^+$ and $B^-$ are formal
inverses: every matrix-product entry is a finite sum and equals
$\delta_{nm}$ in $\FA$.
\end{proposition}

\begin{proof}
 The inverse statement is checked entry by entry, rather than by multiplying
infinite operators on the direct sum.  For fixed source and target indices the
triangular shape leaves only finitely many intermediate colors.  Root-level
inverse twists identify that finite rational expression at infinitely many
admissible specializations, which forces the generic identity.

For fixed $(n,m)$ the product uses only $m\leq k\leq n$.  At every
sufficiently large admissible odd level, the chosen lifts are inverse
geometric twists, so this finite rational function of $A$ equals
$\delta_{nm}$.  Equality at infinitely many values of $A$ proves the
generic identity.
\end{proof}

\subsection{Endpoint-local products}

The following general lemma explains why row-finite triangular operators
act on product completions even when their columns are infinite.

\begin{theorem}[Two-sided triangular endpoint products]
\label{p4:retained:thm:c12-formal-products}
Let $V=\bigoplus_{h\geq0}V_h$, with every $V_h$ finite dimensional, and
let $T_{hk}=0$ for $h<k$ with $T_{hh}$ invertible.  There are finite free
lattices $L_h^-$ and $L_h^+=T_{hh}L_h^-$ for which the normalized matrix
$B$ of $T$ and its inverse $C=B^{-1}$ are lower unitriangular over
$\Lambda$.

On
\[
 \mathcal P_\pm=\prod_{h\geq0}
  (\widehat\Lambda_J\otimes_\Lambda L_h^\pm)
\]
the maps $T$ and $T^{-1}$ are continuous inverse homeomorphisms.  For
normalized dual-coordinate products the covector push-forward is
\[
 (T_\#y)_k=\sum_{h\geq k}\frac{J_h}{J_k}C_{hk}^*y_h,
\]
and
\[
 \langle x,y\rangle_\pm=\sum_hJ_hy_h(x_h)
\]
is convergent and invariant under $(T,T_\#)$.
\end{theorem}

\begin{proof}
 The endpoint lattices absorb the diagonal denominators first, and the
successive denom\-inator-clearing factors absorb the finitely many lower-triangular blocks at each
height.  The remaining inverse is integral by finite triangular recursion.
The $J$-filtration then suppresses the distant tail in the dual action, so
finite-support pairing invariance extends to the product completion.

Choose reference lattices $M_h$.  Clearing the finitely many blocks
$T_{hh}^{-1}T_{hk}$ with $k<h$ by factors $\Delta_h$, and putting
$D_h=\prod_{j\leq h}\Delta_j$, gives
\[
 L_h^-=D_h^{-1}M_h,\qquad L_h^+=T_{hh}L_h^-,\qquad
 B_{hk}=\frac{D_h}{D_k}T_{hh}^{-1}T_{hk}\in\operatorname{Mat}(\Lambda).
\]
Finite triangular recursion makes $C$ integral and row finite.  For the
dual tail use the exact identity
\[
 \frac{J_h}{J_k}
 =J_{h-k}\genfrac{[}{]}{0pt}{}{h}{k}_q\in(J_{h-k}).
\]
Hence the terms with $h\geq k+N$ vanish modulo $J_N$.  Ordinary finite
matrix algebra proves inversion and pairing invariance on finite-support
sequences, and continuity and separatedness extend the identities.
\end{proof}

This theorem is formal: arbitrary denominator-clearing factors $D_h$ can have unbounded disk
or cyclotomic divisors.  The explicit endpoint theorem below removes this
defect for a standard longitude coordinate matrix.

\subsection{Closed matrices and the universal polynomial endpoint pair}

Put
\[
 d=n-m,\qquad M=m+c,\qquad
 \tau_{n,m}=\frac{d(n+m+1)}2,
\]
\[
 \Xi(c,n,m)=\frac{d^2+3d+M^2+2Md+M}{2},\qquad
 D_{M,d}(A)=\prod_{j=1}^{d}(1-A^{2(M+j)+1}).
\]

\begin{theorem}[Closed raw matrices]
\label{p4:retained:thm:c12-raw}
The divided-Newton matrices satisfy
\[
 b_{n,m}^{+(c)}=
 (-1)^d(-A)^{M-\tau_{n,m}}q^{\Xi(c,n,m)}
 \frac{\genfrac{[}{]}{0pt}{}{n}{m}_q}{D_{M,d}(A)},
\]
\[
 b_{n,m}^{-(c)}(A)=(-1)^d b_{n,m}^{+(c)}(A^{-1}).
\]
Their exact $A$-orders are
\[
 v_+=M(M+2)+d(m+2c)+\frac{d(d+5)}2,\qquad
 v_-=-M(M+2)-dm+\frac{d(d-1)}2.
\]
\end{theorem}

\begin{proof}
 The raw coefficient calculation separates three tasks: convert the brace
quotients to a Gaussian polynomial, collect the Laurent monomial, and leave
the finite denominator $D_{M,d}$ visible.  Because the two non-monomial
factors have constant coefficient one, the resulting orders are read from
the collected monomial without an unproved cancellation claim.

The brace quotient is
\[
 \frac{\{n\}!}{\{m\}!(q;q)_d}
 =(-1)^d(-A)^{-\tau_{n,m}}
 \genfrac{[}{]}{0pt}{}{n}{m}_q.
\]
Substitution into the terminating contracted formula proved below gives the
positive identity; mirror substitution gives the negative one.  Both the
Gaussian polynomial and $D_{M,d}$ have constant coefficient one, so the
remaining monomial powers give the exact orders.
\end{proof}

Define
\[
 f(n)=\binom n2,\qquad
 F_n^{(c)}=(Aq^{c+1};q)_n,
\]
and the endpoint vectors
\[
 \mathsf E_n^-=\frac{A^{-f(n)}}{F_n^{(c)}}Q_n^{\prime(c)},
 \qquad
 \mathsf E_n^+=\mu_{c+n}\mathsf E_n^-.
\]

\begin{theorem}[Polynomial endpoint pair]
\label{p4:retained:thm:c12-endpoints}
In the source and target endpoint bases, the two twist matrices are
\[
 \widehat\beta^+_{n,m}
 =(-1)^{\tau_{n,m}}\genfrac{[}{]}{0pt}{}{n}{m}_q,
\]
\[
 \widehat\beta^-_{n,m}
 =(-1)^{d+\tau_{n,m}}A^{d(d-1)}
 \genfrac{[}{]}{0pt}{}{n}{m}_q.
\]
They lie in $\mathbb Z[A]$, are independent of $c$, are lower
unitriangular, and are formal inverses.
\end{theorem}

\begin{proof}
 The endpoint basis is chosen to contain exactly the denominator string that
appears in the raw coefficient.  Conjugating by those basis factors therefore
turns the two twist matrices into signed Gaussian matrices.  Finite
$q$-binomial inversion supplies the opposite direction and explains why the
result is polynomial and independent of the boundary color.

Because $D_{M,d}=F_n^{(c)}/F_m^{(c)}$, endpoint conjugation cancels the
entire denominator.  If
$G_{n,m}=\genfrac{[}{]}{0pt}{}{n}{m}_q$ and
$R_{nn}=(-1)^{n(n+1)/2}$, then
$\widehat\beta^+=RGR^{-1}$.  The finite $q$-binomial inversion formula
\[
 (G^{-1})_{n,m}=(-1)^{n-m}q^{\binom{n-m}{2}}
 \genfrac{[}{]}{0pt}{}{n}{m}_q
\]
gives $\widehat\beta^-=RG^{-1}R^{-1}$.
\end{proof}

The factor $F_n^{(c)}$ is an $A$-adic unit.  At the admissible odd-prime
branch $A=-q^{(p+1)/2}$ it is also a unit on every admissible color block.
This is a cutoff-dependent finite-level statement, not an untruncated
branch-independent Habiro operator.

There is a sharp obstruction to using one bounded-below diagonal chart.

\begin{proposition}[Diagonal two-sided no-go]
\label{p4:retained:prop:c12-diagonal-nogo}
If source and target weights $s_m,t_m\in \FA^\times$ make both raw twist
directions entrywise $A$-regular, and
$a_m=\operatorname{ord}_A(s_m)$, $b_m=\operatorname{ord}_A(t_m)$, then
\[
 b_m-a_m=(m+c)(m+c+2),\qquad
 a_m-a_{m+d}\geq dm+\frac{d(d-1)}2.
\]
In particular $a_n\leq a_0-n(n-1)/2$.  The exponent in
Theorem~\ref{p4:retained:thm:c12-endpoints} is optimal among diagonal coordinate
weights.
\end{proposition}

\begin{proof}
 The no-go calculation reads the diagonal eigenvalue relation first, then
uses the lowest off-diagonal order of the positive twist to force a
monotone loss in the source weights. Iterating that inequality gives the
quadratic bound, and the explicit endpoint chart attains it; the obstruction
is therefore a coordinate-weight obstruction, not a failure of the formal
inverse identity.

The diagonal eigenvalues force the first equality.  Substitution into the
positive off-diagonal order gives the second inequality; setting $m=0$
gives the bound.  The displayed endpoint pair attains equality.
\end{proof}

\subsection{Hopf-contracted kernels}

Let $\eta_{c,n}$ be the relative norm from
Theorem~\ref{p4:retained:thm:c11-norm}.  Define
\[
 \mathcal K_{n,m,l}^{\pm(c)}=
 \eta_{c,n}C^l_{l+n-m,m+c}
 \frac{\gamma_{l+n-m}^\pm}{\{l+n-m\}!},
 \qquad
 \mathcal K_{n,m}^{\pm(c)}=\sum_{l=0}^{m+c}
 \mathcal K_{n,m,l}^{\pm(c)}.
\]
Thus
$\mathcal K_{n,m}^{\pm(c)}=B_c(t_\pm^\star Q_m^{(c)},Q_n^{(c)})$.

\begin{theorem}[Terminating product and Laurent cancellation]
\label{p4:retained:thm:c12-kernel}
For $n\geq m$,
\[
 \mathcal K_{n,m}^{+(c)}=
 \eta_{c,n}\frac{(-A)^Mq^{\Xi(c,n,m)}}
 {(q;q)_d(Aq^{M+1};q)_d},
\]
and
\[
 \mathcal K_{n,m}^{-(c)}(A)=
 (-1)^cA^{-2c(c+1)}\mathcal K_{n,m}^{+(c)}(A^{-1}).
\]
Both kernels lie in $\mathbb Z[A,A^{-1}]$ for all indices.
\end{theorem}

\begin{proof}
 The Hopf pairing converts the infinite twist column into a finite sum indexed
by the contracted color.  A terminating $q$-identity evaluates that sum, and
the relative norm supplies precisely the factors needed to cancel the
remaining Pochhammer denominator.  The positive calculation and its mirrored
negative version are performed before the common separable clearing is
introduced.

After converting braces to $q$-products, the positive finite sum is a
terminating $q$-Chu--Vandermonde sum:
\[
 \sum_{l=0}^{M}
 \frac{(q^{-M};q)_l(q^{n+c+2};q)_l}
 {(Aq^{d+1};q)_l(q;q)_l}q^l.
\]
Its finite product evaluation, followed by cancellation of the two
Pochhammer strings, gives the first formula.  Mirroring each summand gives
the second.  For Laurent polynomiality, use
\[
 \frac{\eta_{c,n}}{\eta_{c,m}}
 =\frac{\{n\}!}{\{m\}!}
 \prod_{r=1}^d\{2M+2r+1\}
 \prod_{r=1}^d\{2c+m+1+r\}^{+}.
\]
The first quotient cancels $(q;q)_d$ up to a Gaussian polynomial, and
\[
 \frac{\{j\}}{1-A^j}=-(-A)^{-j}(1+A^j)
\]
cancels each factor of $(Aq^{M+1};q)_d$.  The mirror identity handles the
negative kernel.
\end{proof}

The vacuum column is especially simple:
\[
 \mathcal K_{n,0}^{+(0)}=
 A^{-n(n+1)}\prod_{j=3}^{2n+2}(1+A^j),
 \qquad
 \mathcal K_{n,0}^{-(0)}=
 A^{-n(n+4)}\prod_{j=3}^{2n+2}(1+A^j).
\]
\paragraph{Worked checkpoint.}
For $c=m=0$ and $n=1$ these formulas give
\[
 \mathcal K_{1,0}^{+(0)}=A^{-2}(1+A^3)(1+A^4),
 \qquad
 \mathcal K_{1,0}^{-(0)}=A^{-5}(1+A^3)(1+A^4).
\]
Since $R_0(1)+R_0(0)=8+2=10$, the common clearing produces
\[
 A^{10}\mathcal K_{1,0}^{+(0)}=A^8(1+A^3)(1+A^4),
 \qquad
 A^{10}\mathcal K_{1,0}^{-(0)}=A^5(1+A^3)(1+A^4),
\]
both in $\mathbb Z[A]$.

One separable two-sided polynomial shift is
\[
 R_c(s)=2(s+c+1)^2.
\]

\begin{corollary}[Separable kernel clearing]
\label{p4:retained:cor:c12-separable}
For both signs and every $n\geq m$,
\[
 A^{R_c(n)+R_c(m)}\mathcal K_{n,m}^{\pm(c)}\in\mathbb Z[A].
\]
\end{corollary}

\begin{proof}
 The uniform clearing is obtained by bounding the valuation of each summand,
then writing \(n=m+d\) so the proposed separable exponent dominates both
sign-specific losses coefficientwise. Laurent polynomiality finishes the
integrality claim; the sharper cancellation in the positive case is not needed
for this uniform statement.

Direct summand valuation gives sufficient exponents
\[
 E_{\Sigma,+}=n^2+(4c+2m+1)n+3c^2+2cm+5c+2m,
\]
and $E_{\Sigma,-}=E_{\Sigma,+}+3(n+c)$.  Subtracting these from
$R_c(n)+R_c(m)$ gives polynomials with nonnegative coefficients after
writing $d=n-m$.  Laurent polynomiality then proves the claim.  The exact
full positive order contains additional cancellation, but is not needed for
this uniform separable bound.
\end{proof}

\subsection{Arbitrary-genus cutoff and endpoint chambers}

For a fixed lollipop marking $G$, encode each dynamic coloring injectively
by a multidegree $d_G(\lambda)\in\mathbb N^r$ and order the admissible set
componentwise.  Let $\mathcal C_G$ be its finite lower ideals.  Intersection
and union make $\mathcal C_G$ a directed distributive lattice; every
principal lower ideal is finite.  The height
\[
 H_G(\lambda)=\max_jd_G(\lambda)_j
\]
is proper and monotone, and $C_N=\{H_G<N\}$ is a cofinal sequence.

For a sign vector $\varepsilon\in\{-,+\}^g$, define
\[
 \mathsf e_\lambda^\varepsilon=
 \left(\prod_{i=1}^g\alpha_{a_i,b_i}^{\varepsilon_i}\right)
 \widetilde b_\lambda,
\]
where
\[
 \alpha^-_{a,n}=\frac{A^{-\binom n2}}{F_n^{(a)}},
 \qquad \alpha^+_{a,n}=\mu_{a+n}\alpha^-_{a,n}.
\]
For a finite lower ideal $C$, let
$L_\varepsilon(C)=\bigoplus_{\lambda\in C}\Lambda
\mathsf e_\lambda^\varepsilon$ and take the inverse limit under coordinate
projection.

\begin{theorem}[Endpoint chamber cube]
\label{p4:retained:thm:c12-cube}
If $\varepsilon_s=-$, the positive standard twist on handle $s$ is a
continuous isomorphism from the $\varepsilon$ product to the product with
the $s$th sign changed to $+$; the negative twist is its inverse.  The
local matrices are those of Theorem~\ref{p4:retained:thm:c12-endpoints}.  Twists on
distinct handles tensor and commute, producing a $g$-dimensional Boolean
endpoint cube.
\end{theorem}

\begin{proof}
 The endpoint cube is assembled at finite lower ideals. A fixed output color
uses only finitely many lower source colors, so each truncation sees the
finite Gaussian inverse pair; coordinate projections commute with those
finite matrices. The tensor factors belong to distinct handles, which is
what makes the endpoint changes commute without turning the cube into an
integral action by repeated same-sign powers.

For any fixed output color only lower source colors occur.  A lower ideal
therefore contains every source coordinate needed to compute each output.
Every finite truncation is an exact Gaussian inverse pair, and coordinate
projection is compatible with the matrices.  Distinct handles act on
distinct tensor factors.
\end{proof}

The cube is square-free, not an integral $\mathbb Z^g$ action: repeated
same-sign twists introduce a negative off-diagonal disk order.  Arbitrary
powers require retaining an orbit degree.

\subsection{Spectator denominator-clearing factors and scalar chambers}

First single out one handle $s$.  Let its stick half-color be
$a_s=\kappa$, let
$\sigma=(a,b_{\widehat s},c_{\rm tree})$ collect the spectator labels, and
write
\[
 r_\sigma=\left\lfloor
 \frac{-e+\sum_i a_i}{2}\right\rfloor
\]
when the trunk color is $2e$.  Unprime only the active factor:
\[
 V_{\sigma,n}=\{n\}!\,\widetilde b_{(a,b_{\widehat s},n,c_{\rm tree})}.
\]
Higher-genus orthogonality factorizes as
\[
 B_G(V_{\sigma,n},V_{\tau,m})
 =\delta_{\sigma\tau}\delta_{nm}\rho_\sigma(A)\eta_{\kappa,n},
\]
where
\[
 \rho_\sigma=(1-q)^{-2r_\sigma}
 \langle DG(a,c_{\rm tree})\rangle
 \frac{\{1\}_q}{\{2\kappa+1\}_q}
 \prod_{i\ne s}
 \left(
  \frac{\eta_{a_i,b_i}}{\{b_i\}!^2}
  \frac{\{1\}_q}{\{2a_i+1\}_q}
 \right).
\]
This factor is independent of $n$ and $m$.

For $a,b\geq0$, put
\[
 E(a,b)=a^2+2ab+a+\frac{b^2+3b}{2}
\]
and
\[
 S_{a,b}(q)=
 \frac{(q;q^2)_{a+b+1}(-q;q)_{2a+b+1}}
 {(q;q)_b\genfrac{[}{]}{0pt}{}{2a}{a}_{q^2}
  (1-q^{4a+2})}.
\]

\begin{theorem}[Polynomial divided-spectator factor]
\label{p4:retained:thm:c12-spectator}
One has
\[
 \frac{\eta_{a,b}}{\{b\}!^2}
 \frac{\{1\}_q}{\{2a+1\}_q}
 =(-1)^aq^{-E(a,b)}S_{a,b}(q),
\]
with
\[
 S_{a,b}(q)\in\mathbb Z[q],\qquad
 S_{a,b}(0)=1,\qquad
 \operatorname{ord}_{1-q}S_{a,b}=a.
\]
\end{theorem}

\begin{proof}
 The factorization is an inventory of cyclotomic exponents after the exact norm
substitution. Separating odd and even indices reduces each exponent to a
residue calculation, while the \(q=1\) order is read from the remaining
linear factors. This proves polynomiality and the stated initial/order data
without promoting the factor to a new endpoint operator.

Substitute the exact norm factorization of
Theorem~\ref{p4:retained:thm:c11-norm}.  For a cyclotomic polynomial $\Phi_j(q)$,
the exponent in the resulting quotient is
\[
 \sigma_j=f_j(a,b)-2\left\lfloor\frac bj\right\rfloor
 +\mathbf1_{j\mid2}-\mathbf1_{j\mid(4a+2)},
\]
where $f_j(a,b)$ is the numerator exponent from the norm
factorization.  If $j>1$ is odd, write $a=kj+r$ and $b=tj+s$; the
remaining residue contribution is
\[
 k+\left\lfloor\frac{r+s+(j+1)/2}{j}\right\rfloor
 -\left\lfloor\frac{2r}{j}\right\rfloor
 -\mathbf1_{r=(j-1)/2}\geq0.
\]
If $j=2h>2$, write $a=kh+r$ and $b=2ht+s$; the residue contribution is
\[
 k+\left\lfloor\frac{2r+s+1+h}{2h}\right\rfloor
 -\left\lfloor\frac{2r}{h}\right\rfloor
 -\mathbf1_{h\ {\rm odd},\,r=(h-1)/2}\geq0.
\]
In each case the numerator floor cancels the only possible subtraction
when the residue crosses the midpoint; the remaining $k$ is nonnegative.
For $j=1,2$ the exponent is exactly $a$.  Thus the quotient is a
polynomial, its constant coefficient is one, and its $(1-q)$-order is
$a$.
\end{proof}

The theorem cancels every divided local spectator factorial.  The remaining
possible denominators lie in the trunk factor, the active quantum-dimension
factor, and the doubled-tree graph gauge; they are finite in each fixed
spectator sector.

Let $S\subset\{1,\dots,g\}$ be nonempty, let $\theta$ collect all
complementary labels, and unprime the active Newton factors:
\[
 V^S_{\theta,\mathbf n}=
 \left(\prod_{i\in S}\{n_i\}!\right)\widetilde b_\lambda.
\]
For a signed square-free product
$T_{S,\delta}=\prod_{i\in S}t_{\delta_i,i}^\star$, higher-genus
orthogonality gives
\[
 B_G(T_{S,\delta}V^S_{\theta,\mathbf m},
             V^S_{\vartheta,\mathbf n})
 =\delta_{\theta\vartheta}\rho_\theta^S
  \prod_{i\in S}\mathcal K_{n_i,m_i}^{\delta_i,(a_i)}.
\]
Here $\rho_\theta^S\in \FA^\times$ is independent of the active indices.

Write $\rho_\theta^S=N_\theta^S/Q_\theta^S$ in lowest terms.  A
\emph{spectator denominator-clearing factor} is a nonzero
$D_\theta^S\in\Lambda$ such that
$D_\theta^S\rho_\theta^S\in\Lambda$.

\begin{proposition}[Lattice of denominator-clearing factors]
Every denominator-clearing factor is a multiple of $Q_\theta^S$, and every nonzero multiple is
a denominator-clearing factor.  Modulo signs, gcd and lcm give a directed distributive lattice
with minimum $Q_\theta^S$.  Taking the coordinatewise product over sectors
preserves these properties.
\end{proposition}

\begin{proof}
 The denominator-clearing factor statement is a divisibility calculation in the coefficient UFD.
Writing the spectator factor in lowest terms isolates the exact denominator;
coprimality forces every denominator-clearing factor to contain it, and multiplication by any
extra factor preserves clearing. The gcd/lcm operations and the
coordinatewise sector product then give the stated directed lattice.

In the UFD $\mathbb Z[A]$, $Q\mid DN$ and $(N,Q)=1$ imply $Q\mid D$.
The converse is immediate, and the gcd/lcm claims follow in a UFD.
\end{proof}

Set
\[
 \widehat V^{S,D}_{\theta,\mathbf n}
 =D_\theta^SA^{\sum_{i\in S}R_{a_i}(n_i)}
  V^S_{\theta,\mathbf n}.
\]

\begin{theorem}[Integral square-free scalar chamber]
\label{p4:retained:thm:c12-scalar}
For every sign choice and $\mathbf m\leq\mathbf n$,
\[
 B_G(T_{S,\delta}\widehat V^{S,D}_{\theta,\mathbf m},
             \widehat V^{S,D}_{\theta,\mathbf n})
 =D_\theta^S(D_\theta^S\rho_\theta^S)
 \prod_{i\in S}
 \left[A^{R_{a_i}(n_i)+R_{a_i}(m_i)}
 \mathcal K_{n_i,m_i}^{\delta_i,(a_i)}\right]
 \in\Lambda.
\]
\end{theorem}

\begin{proof}
 The scalar chamber proof separates spectator denominators from active twist
orders. The sector denominator-clearing factor first makes the spectator factor integral, while
the uniform local shift makes each active Hopf-contracted kernel polynomial;
the product formula then assembles those independent factors over the
selected handles. This is a square-free chamber construction, not a claim
that one diagonal chart is stable under arbitrary twist powers.

The first two factors are polynomial by the definition of a denominator-clearing factor, and
each bracketed local factor is polynomial by
Corollary~\ref{p4:retained:cor:c12-separable}.
\end{proof}

For polynomial coefficient families define, on a finite lower ideal $C$,
\[
 \mathsf G_C=
 \sum_{(\theta,\mathbf n)\in C}
 \sum_{\mathbf m\leq\mathbf n}
 x_{\theta,\mathbf n}y_{\theta,\mathbf m}
 J_{H_G(\theta,\mathbf n)}
 B_G(T_{S,\delta}\widehat V_{\theta,\mathbf m},
                    \widehat V_{\theta,\mathbf n}).
\]

\begin{theorem}[Arbitrary-genus common scalar approximants]
\label{p4:retained:thm:c12-common-net}
If $C\subset C'$ and
$\nu(C)=\min_{\lambda\notin C}H_G(\lambda)$, then
\[
 \mathsf G_{C'}-\mathsf G_C\in J_{\nu(C)}\Lambda.
\]
In particular, the height sequence has increments in $J_N\Lambda$, so the
same finite polynomials converge in the disk and cyclotomic branches.
\end{theorem}

\begin{proof}
 The common-net estimate is finite before it is completed. A larger lower
ideal adds only finitely many outputs and finitely many lower sources, and
the height of every new output supplies the corresponding $J$-factor.
Consequently the same scalar finite sums are Cauchy in the disk and
cyclotomic branches; the conclusion belongs to the common chamber because
the construction retains both filtrations.

There are finitely many outputs in $C'$, and each has finitely many lower
sources.  Every newly added output has height at least $\nu(C)$; the exact
quotient $J_h/J_{\nu(C)}\in\Lambda$ supplies the divisibility.
\end{proof}

This scalar chamber and the polynomial endpoint cube are distinct charts.
The additional scalar shift satisfies
\[
 R_c(m)-R_c(n)<0\qquad(n>m),
\]
and destroys the sharp two-sided endpoint inequality.\newline An endpoint-valuation bridge,
not a diagonal identification, is needed to combine them.

\section[Endpoint-Valuation Geometry and the Universal Core]
{Two-Sector Endpoint-Valuation Geometry and the Universal Contracted Core}
\label{p4:retained:ch:stokes-core}

The polynomial endpoints of Section~\ref{p4:retained:ch:opposite-endpoints} are not two
bases of one disk-regular module.  They are opposite endpoint-valuation sectors.  This
section computes their exact inside and outside valuations, places one
integral scalar core inside every endpoint chamber, proves that the raw
twist cannot preserve that core, and constructs the regulated pairing which
survives this no-go.
The local recoupling and norm inputs use the integral graphical conventions
of \cite{Costantino,GilmerMasbaum}; all new endpoint-valuation statements
are proved below.

The section follows the obstruction that forces the different constructions.
We first compare the inside- and outside-disk valuations, which identifies the
two endpoint sectors.  We then take common denominator-clearing factors and form one universal
contracted core.  The next step shows that this core lies in every endpoint
lattice but is not preserved by the raw twists; that failure is the
scalar-primal obstruction.  Finally, an output regulator and finite-lower-ideal
approximation produce the rigged pairing.  Thus the common core is a shared
contracted object, while the endpoint lattices and their twist actions remain
distinct.

\subsection{Exact inside and outside valuations}

For $c,n\geq0$ define
\[
 \mathscr U_{c,n}(X,z)=
 \frac{\prod_{j=1}^{n}
  (1+X^{2(c+j)}z+X^{4(c+j)})}
 {\prod_{j=1}^{n}(1-X^{2j})
  \prod_{j=1}^{n}(1-X^{2(c+j)+1})}.
\]
It belongs to $\mathbb Z[[X]][z]$.  Let $\operatorname{ord}_0$ be
$A$-order, and let $\operatorname{ord}_\infty$ be the $B$-order after
$A=B^{-1}$.

\begin{lemma}[Coefficient valuation]
\label{p4:retained:lem:c13-Uorder}
For $0\leq k\leq n$,
\[
 \operatorname{ord}_X[z^k]\mathscr U_{c,n}(X,z)=2ck+k(k+1).
\]
\end{lemma}

\begin{proof}
 Every denominator is a unit at \(X=0\), so the lowest \(X\)-order in the
\(z^k\) coefficient comes from selecting the \(z\)-term in the first \(k\)
numerator factors and the constant term in the rest. Summing those \(k\)
exponents gives the displayed valuation.

Every denominator factor has constant coefficient one.  The unique lowest
term in the $z^k$ coefficient selects the $z$ term from the first $k$
numerator factors and $1$ from the rest, with order
$\sum_{j=1}^k2(c+j)=2ck+k(k+1)$.
\end{proof}

Recall
\[
 \mathsf E_n^-=\frac{A^{-\binom n2}}{(Aq^{c+1};q)_n}Q_n^{\prime(c)},
 \qquad
 \mathsf E_n^+=\mu_{c+n}\mathsf E_n^-.
\]

\begin{theorem}[Exact two-sector polarization]
\label{p4:retained:thm:c13-polarization}
With $N_n=n(n+1)/2$,
\begin{align*}
 \mathsf E_n^-(A)
 &=(-1)^{n+N_n}A^{-n(n+2c)}\mathscr U_{c,n}(A,z),\\
 \mathsf E_n^+(A)
 &=(-1)^{c+N_n}A^{c(c+2)+2n}\mathscr U_{c,n}(A,z),\\
 \mathsf E_n^-(B^{-1})
 &=(-1)^{n+N_n}B^{n(n+1)}\mathscr U_{c,n}(B,z).
\end{align*}
Consequently
\begin{align*}
 \operatorname{ord}_0[z^k]\mathsf E_n^-
 &=-n(n+2c)+2ck+k(k+1),\\
 \operatorname{ord}_0[z^k]\mathsf E_n^+
 &=c(c+2)+2n+2ck+k(k+1),\\
 \operatorname{ord}_\infty[z^k]\mathsf E_n^-
 &=n(n+1)+2ck+k(k+1),\\
 \operatorname{ord}_\infty[z^k]\mathsf E_n^+
 &=n(n+1)+2ck+k(k+1)-(c+n)(c+n+2).
\end{align*}
Thus $\mathsf E^+$ is the inside-disk endpoint and $\mathsf E^-$ is the
outside-disk endpoint; the opposite endpoint has an unbounded pole.
\end{theorem}

\begin{proof}
 The endpoint formulas come from one common Newton product, but the monomial
factored from that product is different in the inside and outside chambers.
The coefficient valuation records the remaining regular factor, and the
endpoint exponents then expose the unbounded pole at the opposite end.  The
same calculation tensorizes handle by handle; it does not identify the two
analytic sectors.

Factoring the lowest monomial from each Newton factor gives
\[
 Q_n^{(c)}=A^{-2cn-n(n+1)}
 \prod_{j=1}^n(1+A^{2(c+j)}z+A^{4(c+j)}).
\]
Use
\[
 \{n\}!=(-1)^{n(n+3)/2}A^{-n(n+1)/2}(q;q)_n
\]
and the endpoint definitions.  The closed forms follow, and
Lemma~\ref{p4:retained:lem:c13-Uorder} gives the coefficient orders.  Their minima are
at $k=0$.
\end{proof}

The handlewise tensor product gives the same polarization in every finite
genus.  A sector-constant graph normalization does not alter it; uniform
valuation under a change of marking is a separate recoupling problem.

\subsection{The all-subset denominator-clearing data}

Fix a genus-$g$ lollipop marking $G$.  Let $\mathcal C_G$ be its finite
lower-ideal cutoff lattice, and let $\mathcal D_{G,S}$ be the denomi\-nator-clearing factor
lattice of Section~\ref{p4:retained:ch:opposite-endpoints} for every nonempty
$S\subset[g]$.  Choose a positive-leading denominator-clearing factor
$D^S_{\theta_S(\lambda)}$ in every complementary sector and set
\[
 D_\star(\lambda)=
 \operatorname{lcm}_{\varnothing\neq S\subset[g]}
 D^S_{\theta_S(\lambda)}.
\]
The sign cube $\mathbb B_g=\{-,+\}^g$, ordered by $-<+$, and the product
\[
 \mathfrak A_G=
 \mathcal C_G\times\mathbb B_g\times
 \prod_{\varnothing\neq S\subset[g]}\mathcal D_{G,S}
\]
form a directed distributive lattice under coordinatewise intersection or
union, minimum or maximum, and gcd or lcm.  This statement is for each fixed
finite genus; it contains no stabilization assertion.

Define
\[
 R_a(b)=2(a+b+1)^2,\qquad
 p_b(A)=A^{b(b+1)/2}\{b\}!
       =(-1)^{b(b+3)/2}(q;q)_b.
\]
For the generic divided orthogonal lollipop vector
$\widetilde b_\lambda$, put
\begin{equation}
 \mathbb U_\lambda=
 D_\star(\lambda)A^{\sum_{i=1}^gR_{a_i}(b_i)}
 \left(\prod_{i=1}^gp_{b_i}(A)\right)\widetilde b_\lambda,
 \qquad
 L_\star=\bigoplus_{\lambda}\Lambda\mathbb U_\lambda.
 \label{p4:retained:eq:c13-core}
\end{equation}

For a nonempty active set $S$, the subset-specific scalar vector is
\[
 \widehat V^S_\lambda=
 D^S_{\theta_S(\lambda)}
 A^{\sum_{i\in S}R_{a_i}(b_i)}
 \left(\prod_{i\in S}\{b_i\}!\right)
 \widetilde b_\lambda.
\]

\begin{theorem}[Universal square-free contracted core]
\label{p4:retained:thm:c13-universal-core}
For every nonempty $S\subset[g]$,
\[
 \mathbb U_\lambda=E_S(\lambda)\widehat V^S_\lambda,
\]
where
\[
 E_S(\lambda)=
 \frac{D_\star(\lambda)}{D^S_{\theta_S(\lambda)}}
 A^{\sum_{j\notin S}R_{a_j}(b_j)
    +\sum_{i\in S}b_i(b_i+1)/2}
 \prod_{j\notin S}p_{b_j}(A)\in\Lambda.
\]
If $T_{S,\delta}$ is any square-free signed standard multitwist, then
\[
 \kappa^{\star,S,\delta}_{\lambda\mu}
 :=B_G(T_{S,\delta}\mathbb U_\mu,\mathbb U_\lambda)
 \in\Lambda
\]
on the triangular range and is zero otherwise.  One lattice therefore
supports all $3^g-1$ nontrivial square-free signed contracted kernels.
\end{theorem}

\begin{proof}
 The universal core is assembled by taking the lcm of the finite-sector
denomi\-nator-clearing factors and adjoining the fixed factorial factors from the complementary
handles.  Dividing by a selected subset vector leaves the displayed
polynomial multiplier; the previously established subset kernel then gives
integrality by bilinearity.  The construction is therefore a common
contracted core, not an invariant primal module.

The selected subset denominator-clearing factor divides $D_\star$.  Dividing
\eqref{p4:retained:eq:c13-core} by $\widehat V^S_\lambda$ gives the displayed
polynomial $E_S$.  Bilinearity expresses the new kernel as
$E_S(\lambda)E_S(\mu)$ times the integral subset kernel of
Theorem~\ref{p4:retained:thm:c12-scalar}.
\end{proof}

The theorem concerns contracted pairings; it does not claim
$T_{S,\delta}L_\star\subset L_\star$.

\subsection{The common core inside every endpoint}

Put $F_b^{(a)}=(Aq^{a+1};q)_b$ and define
\begin{align*}
 m^-_{a,b}&=(-1)^{b(b+3)/2}
 A^{R_a(b)+\binom b2}F_b^{(a)}(q;q)_b,\\
 m^+_{a,b}&=(-1)^{b(b+3)/2+a+b}
 A^{R_a(b)+\binom b2-(a+b)(a+b+2)}F_b^{(a)}(q;q)_b.
\end{align*}
The positive exponent simplifies to
\[
 (a+b+1)^2+1+\frac{b(b-1)}2\geq2b.
\]

\begin{theorem}[Loop-coercive endpoint inclusions]
\label{p4:retained:thm:c13-endpoint-inclusion}
For every sign vertex $\varepsilon\in\mathbb B_g$,
\[
 \mathbb U_\lambda=M_\lambda^\varepsilon
 \mathsf e_\lambda^\varepsilon,
 \qquad
 M_\lambda^\varepsilon=
 D_\star(\lambda)\prod_{i=1}^g
 m_{a_i,b_i}^{\varepsilon_i}\in\Lambda,
\]
and
\[
 M_\lambda^\varepsilon\in
 \left(\prod_{i=1}^gJ_{b_i}\right)\Lambda.
\]
Thus $L_\star$ lies integrally in every endpoint lattice.
\end{theorem}

\begin{proof}
 The endpoint inclusion is checked one handle at a time.  Dividing the core
by an endpoint vector produces the explicit multiplier \(m^\pm\); its
factorial string and the stated exponent bound give \(J_b\) divisibility.
Multiplying over handles and by the global denominator-clearing factor places the same core in
each endpoint chamber, while the nonunit multipliers explain why this
inclusion is not equality.

Divide the core vector by the endpoint scalar handle by handle.  The
displayed $m^\pm$ result.  Each contains $(q;q)_b$ and at least $A^{2b}$,
hence a factor $J_b$.
\end{proof}

\paragraph{Worked checkpoint.}
For one handle and unit denominator-clearing factor, the vacuum multipliers are
\[
 m^-_{0,0}=m^+_{0,0}=A^2.
\]
For the first loop excitation they are
\[
 m^-_{0,1}=A^8(1-A^2)(1-A^3),
 \qquad
 m^+_{0,1}=-A^5(1-A^2)(1-A^3).
\]
Their exact $A$-orders are $8$ and $5$, while both contain
$J_1=A^2(1-A^2)$.  The example displays both the opposite-sector
asymmetry and the common joint divisibility.

The inclusion is one way: these multipliers are nonunits.  They are
coercive when loop colors grow, but not when only stick or tree labels
grow; the output factor $J_{H_G(\lambda)}$ below supplies uniform decay.

\subsection{Closed endpoint-valuation images}

\begin{lemma}[Cofinal colon estimate]
\label{p4:retained:lem:c13-colon}
For every nonzero $z\in\Lambda$ and every $k$, there is $N=N(z,k)$ such
that
\[
 (J_N):z\subset(J_k).
\]
Multiplication by $z$ on $\widehat\Lambda_J$ is therefore injective, a
homeomorphism onto its image, and has closed image.
\end{lemma}

\begin{proof}
 The closed-image statement is a valuation-growth argument in the coefficient
UFD.  A fixed multiplier can remove only finitely much of the irreducible
content of \(J_N\), so sufficiently deep regulators force the residual
quotient into any prescribed \(J_k\).  This gives injectivity and continuity
of multiplication and, with completeness, closedness; coordinatewise
application then handles the product sector.

In the UFD $\Lambda$, $(J_N):z$ is generated by
$J_N/\gcd(J_N,z)$.  The fixed polynomial $z$ removes only finitely many
powers of finitely many irreducibles, whereas their multiplicities in
$J_N$ grow without bound.  Choose $N$ so that the residual divisor contains
$J_k$.  This also makes division continuous on the image; completeness and
separatedness make that image closed.
\end{proof}

Let
\[
 \mathcal S_\star=\prod_\lambda\widehat\Lambda_J\mathbb U_\lambda,
 \qquad
 \mathcal P_\varepsilon=
 \prod_\lambda\widehat\Lambda_J\mathsf e_\lambda^\varepsilon.
\]
The ambient identity induces
\[
 \iota_\varepsilon(x_\lambda)_\lambda
 =(M_\lambda^\varepsilon x_\lambda)_\lambda.
\]

\begin{corollary}[Closed endpoint-valuation sector]
Each $\iota_\varepsilon$ is a homeomorphism onto the closed product
submodule
\[
 \prod_\lambda
 M_\lambda^\varepsilon\widehat\Lambda_J
 \mathsf e_\lambda^\varepsilon.
\]
It is not onto the full endpoint product.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{p4:retained:lem:c13-colon} coordinatewise.  Product topology requires
no uniform bound.  Non-surjectivity follows because nonvacuum multipliers
are divisible by $A$.
\end{proof}

\subsection{Why the scalar core is not a primal twist lattice}

Fix a handle with boundary half-color $c$ and write
\[
 \widehat V_n=DA^{R_c(n)}\{n\}!\widetilde b_n
 =Z_n^-\mathsf E_n^-=Z_n^+\mathsf E_n^+.
\]
Direct substitution gives, for $n=m+d$,
\begin{align*}
 \mathsf M^+_{n,m}
 &=(-1)^{m+c}
 \frac{A^{(m+c)(m+c+2)-d(2(m+c)+d+1)}}
 {(q;q)_d(Aq^{m+c+1};q)_d},\\
 \mathsf M^-_{n,m}
 &=(-1)^{m+c}
 \frac{A^{-(m+c)(m+c+2)-d^2-4d(m+c+1)}}
 {(q;q)_d(Aq^{m+c+1};q)_d}.
\end{align*}

\begin{proposition}[Scalar-primal no-go]
\label{p4:retained:prop:c13-primal-nogo}
Neither signed standard twist preserves the scalar product lattice.  In the
vacuum column $c=m=0$, the off-diagonal $A$-orders are respectively
$-d(d+1)$ and $-d^2-4d$.  No finite free non-Laurent lattice can carry both
a finite twist truncation and its inverse unless the determinant is a unit.
\end{proposition}

\begin{proof}
 The scalar-primal obstruction is already visible in the vacuum column:
constant-term-one denominators leave the displayed negative monomial orders
unchanged.  The finite-height determinant packages the same defect
invariantly; if a matrix and its inverse preserved one finite free lattice,
their determinants would be mutual units, contradicting the nonunit twist
eigenvalue.

The denominator products have constant coefficient one, so the displayed
monomial exponents are exact.  They are negative for every $d>0$.  More
invariantly, the determinant through height $N$ is
\[
 \prod_{n=0}^{N}\mu_{c+n}=\pm A^{\Delta_{c,N}},
\]
with $\Delta_{c,N}>0$ outside the vacuum.  If both a matrix and its inverse
were endomorphisms of one finite free $\Lambda$-lattice, their determinants
would be inverse units, a contradiction.
\end{proof}

The obstruction is the algebraic shadow of the two topological fillings:
positive and negative longitude twists require opposite endpoint chambers.
The scalar core can therefore be paired with both fillings after the stated
regulator is inserted, but it cannot itself be the common primal lattice on
which both twist directions act integrally.

\subsection{The rigged endpoint-valuation pairing and finite-stage representatives}

Define the weighted cotest product
\[
 \mathcal S_\star^\dagger=
 \prod_{\lambda}J_{H_G(\lambda)}
 \widehat\Lambda_J\mathbb U_\lambda.
\]
For a nonempty $S$ and sign choice $\delta$, set
\[
 (\mathsf K_{S,\delta}^Jy)_\lambda
 =J_{H_G(\lambda)}
 \sum_{\mu\preceq_S\lambda}
 \kappa^{\star,S,\delta}_{\lambda\mu}y_\mu.
\]

\begin{theorem}[Rigged endpoint-valuation bridge]
\label{p4:retained:thm:c13-rigged}
The displayed formula defines a continuous map
$\mathcal S_\star\to\mathcal S_\star^\dagger$.  For arbitrary coefficient
families, the finite-lower-ideal net
\[
 \mathfrak B_C^{S,\delta}(x,y)=
 \sum_{\lambda\in C}
 \sum_{\mu\preceq_S\lambda}
 x_\lambda y_\mu J_{H_G(\lambda)}
 \kappa^{\star,S,\delta}_{\lambda\mu}
\]
converges in $\widehat\Lambda_J$ and defines a continuous bilinear pairing.
On finite-support vectors it is precisely the root-specialized Hopf-contracted
kernel with the regulator inserted once on the output cotest.
\end{theorem}

\begin{proof}
 The rigged bridge uses the universal core kernel only after the output
regulator has been inserted.  Proper height makes the surviving output rows
finite modulo each \(J_N\), and row-finiteness makes each such output depend
on finitely many inputs.  This stagewise finiteness proves convergence and
continuity on the product, while the finite-support calculation identifies
the resulting pairing with the root-specialized contracted kernel.

All kernel entries are integral by
Theorem~\ref{p4:retained:thm:c13-universal-core}, and every output row is finite.
Modulo $J_N$, only the finitely many outputs with $H_G<N$ remain.  Each
depends on finitely many input coordinates, proving convergence and
continuity.  The finite-support identity is bilinearity; continuity extends
it to the product domain.
\end{proof}

Collecting the $3^g-1$ operator choices into one finite vector gives
simultaneous finite representatives for the disk truncations and root
evaluations: if $C\subset C'$, their difference lies
in $J_{\nu(C)}\Lambda^{3^g-1}$.  Hence the same finite vector of
polynomials gives the disk truncations and all root evaluations.  This does
not remove scalar denominator-clearing factors or prove unrescaled WRT normalization.

Arbitrary standard-twist powers are represented by orbit lattices
\[
 L_{\mathbf k,C}=T_{1,C}^{k_1}\cdots T_{g,C}^{k_g}L_{\mathbf0,C},
 \qquad \mathbf k\in\mathbb Z^g,
\]
and a restricted orbit--Rees completion.  A twist shifts $\mathbf k$ and is
an exact isomorphism between adjacent degrees.  Collapsing the degrees
would force both a nonunit eigenvalue and its inverse onto one disk lattice,
contradicting Proposition~\ref{p4:retained:prop:c13-primal-nogo}.

\section{Separating-Meridian Twists and Bridge Chambers}
\label{p4:retained:ch:separating-twists}

A separating compressing disk is dual to a bridge in a suitable trivalent
handlebody spine.  Its Dehn twist is therefore diagonal in the graph basis.
This section constructs that missing generic seed, distinguishes scalar
denominator-clearing factors from honest polarized endpoints, and adjoins all bridge powers to
the recoupling chamber groupoid.

Begin with the disk twist on one graph edge and use bridge parity to identify
the integral exponent available on a closed separating bridge.  The inverse
twist then presents three different tasks: clearing one scalar coefficient,
regularizing a bounded symmetric family of pairings, or transporting an
honest polarized endpoint lattice.  After those tasks are separated, the
bridge degrees can be added to the recoupling groupoid and completed with
restricted degree support.  The final compatibility discussion records the
local ribbon relation and its finite-level limitation, without extending the
verified generic bridge chamber to an unproved mapping-class presentation.

\subsection{Polynomial Gram entries}

Fix a closed genus-$g$ lollipop spine $G$ and its universal core
$L_\star=\bigoplus_\lambda\Lambda\mathbb U_\lambda$.  Write
\[
 \varrho_\lambda^\star=B_G(\mathbb U_\lambda,\mathbb U_\lambda).
\]

\begin{lemma}[Polynomial Gram diagonal]
\label{p4:retained:lem:c15-gram}
For every coloring $\lambda$, one has
$\varrho_\lambda^\star\in\Lambda$.
\end{lemma}

\begin{proof}
 The Gram diagonal is obtained by using one negative twist eigenvalue as a
test rather than dividing by it.  The contracted kernel is already
polynomial on the universal core, so multiplying back by the monomial
eigenvalue proves polynomiality in the coefficient ring without any
unstated cancellation.

Choose any standard handle whose loop color is $\ell$.  The diagonal
coefficient of the negative twist is $\mu_\ell^{-1}$.  The corresponding
contracted kernel on the universal core is polynomial, hence
$\mu_\ell^{-1}\varrho_\lambda^\star\in\Lambda$.  Multiplication by
$\mu_\ell\in\Lambda$ proves the claim; no division in $\Lambda$ is used.
\end{proof}

\subsection{The direct disk twist}

Let $e$ be an edge of $G$ with integer Jones--Wenzl color $j_e(\lambda)$,
and let $D_e$ be its transverse dual disk.  Denote the two disk twists by
$T_{e,+}$ and $T_{e,-}$.  Costantino's half twist on spin $s$ is
\cite{Costantino}
\[
 H_s=\mathrm i^{2s}x^{s(s+1)}\operatorname{id}_s.
\]
Use the formal identification $j=2s$ and $x^{1/2}=A$; this is a formal
square-root convention, not an analytic branch simplification.

\begin{theorem}[Source-matched disk-twist eigenvalue]
\label{p4:retained:thm:c15-eigenvalue}
On every fixed-color graph line,
\[
 T_{e,+}\mathbb U_\lambda=\mu_{j_e(\lambda)}\mathbb U_\lambda,
 \qquad
 T_{e,-}\mathbb U_\lambda=\mu_{j_e(\lambda)}^{-1}\mathbb U_\lambda,
\]
where
\[
 \mu_j=(-1)^jA^{j(j+2)}.
\]
\end{theorem}

\begin{proof}
 The disk twist is diagonal on the graph line because the transverse disk is
dual to one colored edge.  Squaring the half twist gives the full-twist
eigenvalue, and the bridge parity calculation then identifies the integral
exponent available on a separating bridge.  This supplies a local chamber
seed; it does not make a scalar denominator-clearing factor into an invertible polarized action.

Squaring the half twist gives
\[
 H_s^2=\mathrm i^{4s}x^{2s(s+1)}
 =(-1)^jA^{j(j+2)}.
\]
This agrees with the standard Kauffman full-twist eigenvalue on a colored
edge.  The universal core vector is a scalar multiple of the same definite
edge-color graph vector, so it has the same eigenvalue.
\end{proof}

\begin{lemma}[Closed bridge parity]
\label{p4:retained:lem:c15-parity}
If $e$ is a bridge of a closed trivalent spine, then every admissible
coloring has $j_e=2a_e$ even, and
\[
 \mu_{j_e}=A^{4a_e(a_e+1)},\qquad
 \frac{j_e(j_e+2)}2=2a_e(a_e+1)\in\mathbb N.
\]
\end{lemma}

\begin{proof}
Remove the bridge and sum the vertex parity equations over one component.
Every internal edge is counted twice and the bridge once, forcing its color
to be even.  The formula follows from
Theorem~\ref{p4:retained:thm:c15-eigenvalue}.
\end{proof}

Conversely, a separating compressing disk can be made dual to a bridge:
cut along the disk, choose a spine on each side with one endpoint on the cut
disk, and join the two endpoints.  Thus every separating meridian has such
a seed in an appropriate marking.

If $w(j)=j(j+2)$, then for $n\in\mathbb Z$,
\[
 \operatorname{ord}_{A=0}(\mu_j^n)=nw(j),\qquad
 \operatorname{ord}_{A^{-1}=0}(\mu_j^n)=-nw(j),
\]
and every cyclotomic valuation of $\mu_j^n$ is zero.  Hence all nonmonomial
denominators in an $F$-conjugated disk twist come from the recoupling
coordinates, not from the twist eigenvalue.

\subsection{Three inequivalent responses to the inverse pole}

The raw inverse contracted coefficient is
\[
 B_G(T_{e,-}\mathbb U_\lambda,\mathbb U_\lambda)
 =(-1)^{j_e}A^{-w(j_e)}\varrho_\lambda^\star.
\]
If $v_\lambda=\operatorname{ord}_A\varrho_\lambda^\star$, the least
nonnegative one-sided scalar denominator-clearing factor is
\[
 r^-_\lambda=\max\{0,w(j_e)-v_\lambda\}.
\]
It regularizes one scalar coefficient but does not change the inverse
operator.

If both pairing arguments are multiplied by $A^r$, the least symmetric
exponent is
\[
 r_\lambda^{\mathrm{sym}}=
 \max\left\{0,
 \left\lceil\frac{w(j_e)-v_\lambda}{2}\right\rceil\right\}.
\]
For a closed bridge, $w(j_e)/2$ is a canonical norm-independent choice.

For the honest invertible action define polarized endpoint lattices
\[
 L_{e,k}=\bigoplus_\lambda
 \Lambda\mu_{j_e(\lambda)}^k\mathbb U_\lambda,
 \qquad k\in\mathbb Z.
\]
Then
\[
 T_{e,+}:L_{e,k}\xrightarrow{\sim}L_{e,k+1},
 \qquad
 T_{e,-}:L_{e,k+1}\xrightarrow{\sim}L_{e,k}.
\]

\begin{proposition}[Denominator-clearing factor versus endpoint]
\label{p4:retained:prop:c15-three}
For a nonvacuum color:
\begin{enumerate}
\item a one-sided denominator-clearing factor regularizes one coefficient but is not an inverse
twist;
\item a symmetric half-shift handles a bounded signed family of contracted
pairings but not arbitrary negative powers;
\item only the polarized endpoint sequence carries the exact inverse pair.
\end{enumerate}
No nonzero finite free $\Lambda$-lattice on the eigenline is preserved by
both signs.
\end{proposition}

\begin{proof}
 The three responses are separated by what they preserve.  A one-sided
denominator-clearing factor changes a coefficient, a symmetric shift handles only a bounded
family of pairings, and the polarized degree sequence is the object on
which the twist and its inverse act exactly.  The nonunit eigenvalue rules
out collapsing those degrees into one finite free lattice.

Preservation by both signs would make $\mu_j$ and $\mu_j^{-1}$
endomorphism scalars and hence units, impossible for $j>0$.  For a fixed
symmetric denominator-clearing factor the $k$-fold negative coefficient has order
$2r+v_\lambda-kw(j)\to-\infty$.  The endpoint identities are immediate
from their definition.
\end{proof}

The common intersection of the three degrees $-1,0,1$ is the fully shifted
line $L_{e,1}$, not the half-shift used for a bilinear contraction.

\subsection{Simultaneous bridge scalarization}

Let $E$ be a finite set of bridge edges and define
\[
 w_e(\lambda)=j_e(\lambda)(j_e(\lambda)+2),\qquad
 W_E(\lambda)=\sum_{e\in E}w_e(\lambda).
\]
Every term is even.  Put
\[
 \mathbb S_\lambda^E=A^{W_E(\lambda)/2}\mathbb U_\lambda,
\]
and, for $\boldsymbol\delta\in\{-1,0,1\}^E$,
\[
 T_E^{\boldsymbol\delta}=
 \prod_{e\in E}T_{e,+}^{\delta_e}.
\]
The factors commute because their dual disks are disjoint.

\begin{theorem}[Separating-edge contracted core]
\label{p4:retained:thm:c15-separating-core}
For every square-free signed separating multitwist,
\[
 B_G(T_E^{\boldsymbol\delta}\mathbb S_\mu^E,
                 \mathbb S_\lambda^E)
 =\delta_{\lambda\mu}
 A^{W_E(\lambda)+\sum_e\delta_ew_e(\lambda)}
 \varrho_\lambda^\star\in\Lambda.
\]
The all-negative corner has zero additional exponent, so the half-shift is
sharp without further Gram divisibility.
\end{theorem}

\begin{proof}
 The separating core calculation is diagonal after bridge parity.  Orthogonality
reduces the contracted pairing to one coloring, the half-shift contributes
one copy of the bridge weight, and the signed power contributes the second
copy or removes it at the negative corner.  The remaining Gram entry is
polynomial by the earlier lemma, so every square-free corner is integral.

Bridge parity removes all signs from the eigenvalues.  Orthogonality makes
the kernel diagonal, and the exponent is
$\sum_e(1+\delta_e)w_e(\lambda)\geq0$.  The remaining Gram factor is
polynomial by Lemma~\ref{p4:retained:lem:c15-gram}.
\end{proof}

\paragraph{Worked checkpoint.}
For one closed bridge of color $j=2$,
\[
 w(2)=8,\qquad \mu_2=A^8,\qquad \frac{w(2)}2=4.
\]
After extracting the polynomial Gram entry
$\varrho_\lambda^\star$, the canonically shifted contracted factors at
$\delta=-1,0,1$ are respectively
\[
 1,\qquad A^8,\qquad A^{16}.
\]
The all-negative corner has exponent zero exactly, while the other two
corners have positive disk order.

A standard-handle triangular twist changes only its active loop excess and
fixes all bridge colors.  Hence its nonzero contracted entries have the
same $W_E$ on source and output.

\begin{corollary}[Combined standard and separating family]
\label{p4:retained:cor:c15-combined}
For every square-free signed standard multitwist $T_{S,\varepsilon}$,
\[
 B_G(T_E^{\boldsymbol\delta}T_{S,\varepsilon}\mathbb S_\mu^E,
                     \mathbb S_\lambda^E)
 =A^{W_E(\lambda)+\sum_e\delta_ew_e(\lambda)}
 \kappa^{\star,S,\varepsilon}_{\lambda\mu}\in\Lambda
\]
on the inherited triangular support, and it vanishes elsewhere.
\end{corollary}

\begin{proof}
A standard-handle triangular twist changes only its active loop excess and
fixes all bridge colors.  The preceding separating-edge theorem therefore
applies without changing the bridge weight, and the separating twists
contribute exactly \(\sum_e\delta_e w_e(\lambda)\).  This gives the
displayed formula on the inherited triangular support and zero elsewhere.
\end{proof}

For a relative graph, bridge parity can be odd because external colors
contribute.  Replacing $W_E/2$ by $\lceil W_E/2\rceil$ leaves residual
order zero or one.  The closed Heegaard sector needs no ceiling.

\subsection{Polarized bridge degrees and literal approximants}

For $\mathbf k\in\mathbb Z^E$, define
\[
 m_{\mathbf k}(\lambda)=\prod_{e\in E}
 \mu_{j_e(\lambda)}^{k_e},
\]
\[
 \mathbb U_{\mathbf k,\lambda}=m_{\mathbf k}(\lambda)\mathbb U_\lambda,
 \qquad
 \mathbb U_{\mathbf k}^{\lambda}=
 m_{\mathbf k}(\lambda)^{-1}\mathbb U^\lambda.
\]
Then
\[
 \mathbb U_{\mathbf k+\boldsymbol\delta}^{\lambda}
 \bigl(T_E^{\boldsymbol\delta}
 \mathbb U_{\mathbf k,\mu}\bigr)=\delta_{\lambda\mu}.
\]
For a finite lower ideal $C$, set
\[
 X_{\mathbf k,C}(x)=\sum_{\lambda\in C}
 x_\lambda\mathbb U_{\mathbf k,\lambda},
\]
\[
 F_{\mathbf k,C}(y)=\sum_{\lambda\in C}
 J_{H_G(\lambda)}y_\lambda\mathbb U_{\mathbf k}^{\lambda}.
\]

The index $\mathbf k$ records the current bridge-twist degree.  The factor
$m_{\mathbf k}$ changes the primal frame and its inverse changes the cotest,
so the pairing remains Kronecker; $X_{\mathbf k,C}$ and
$F_{\mathbf k,C}$ are the corresponding finite primal and regulated cotest
sums.

\begin{theorem}[Bridge-degree finite representatives]
\label{p4:retained:thm:c15-bridge-common}
For every integer power vector $\boldsymbol\delta$,
\[
 F_{\mathbf k+\boldsymbol\delta,C}(y)
 \bigl(T_E^{\boldsymbol\delta}X_{\mathbf k,C}(x)\bigr)
 =\sum_{\lambda\in C}J_{H_G(\lambda)}x_\lambda y_\lambda.
\]
The polynomial is independent of the bridge degree.  If $C\subset C'$, its
increment is in $J_{\nu(C)}\Lambda$ and hence is simultaneously small in
the disk and cyclotomic topologies.
\end{theorem}

\begin{proof}
 The bridge-degree identity is labelwise contragredient cancellation.  The
finite lower-ideal increment is controlled by the height regulator, so the
same diagonal polynomial survives both disk and cyclotomic projection.
The actual root-specialized kernel still retains its operator coefficient; only the
transported coordinate pairing is degree-independent.

The target cotest cancels the source multiplier label by label.  Every new
label has height at least $\nu(C)$, so its regulator is a multiple of
$J_{\nu(C)}$.
\end{proof}

The root-specialized contracted net retains the actual operator coefficient:
\[
 \sum_{\lambda\in C}\sum_{\mu\preceq_S\lambda}
 x_\lambda y_\mu J_{H_G(\lambda)}
 A^{W_E(\lambda)+\sum_e\delta_ew_e(\lambda)}
 \kappa^{\star,S,\varepsilon}_{\lambda\mu}.
\]
It is polynomial and has the same tail estimate, but unlike the coordinate
pairing it is not degree-independent.

\subsection{The bridge-extended chamber theorem}

Adjoin at every marked spine the bridge generators and their inverses to
the algebraic recoupling groupoid.  Quotient by exact pure recoupling
relations, literal twist inverse relations, commutation for disjoint disks,
and coordinate naturality
\[
 T_e^{(G')}=U_{G'G}T_e^{(G)}U_{GG'}
\]
whenever both markings describe the same disk twist.  Retain all nonunit
central degrees.  Let $D_G^{\rm br}$ be the resulting degrees from the base
marking to $G$ and set
\[
 \mathfrak A_G^{\mathrm{orb,br}}=
 \bigoplus_{\gamma\in D_G^{\rm br}}^{\mathrm{lat}}
 (\mathfrak A_0\sqcup\{\bot\}).
\]

\begin{theorem}[Arbitrary-genus bridge chamber]
\label{p4:retained:thm:c15-bridge-chamber}
For every fixed finite genus:
\begin{enumerate}
\item the bridge orbit chamber is a directed distributive lattice;
\item every verified recoupling or bridge arrow acts by an exact lattice
isomorphism and polarized $\Lambda$-linear transport;
\item the $J$-completion of the external orbit--Rees sum is the restricted
product with finite degree support modulo every $J_N$;
\item the transported finite polynomial of
Theorem~\ref{p4:retained:thm:c15-bridge-common} is independent of degree; and
\item every separating compressing-disk twist and all its powers occur
after choosing a bridge marking in the verified recoupling component.
\end{enumerate}
\end{theorem}

\begin{proof}
 The bridge chamber is built by adjoining exact degree shifts to the
recoupling orbit.  The finite-support and restricted-product arguments
transport unchanged, while the bridge marking realizes every separating
compressing disk in the verified component.  Keeping the nonunit degree
visible is what lets all bridge powers coexist with the common completion.

The bridge seed is diagonal and algebraic in both directions over $\FA$ and
acts by an endpoint degree shift.  The finite-support lattice and restricted
completion arguments of Section~\ref{p4:retained:ch:recoupling-groupoid} apply
unchanged.  Contragredient cancellation proves the common polynomial.  The
bridge realization following Lemma~\ref{p4:retained:lem:c15-parity} gives the final
claim.
\end{proof}

This covers separating meridians, not separating curves which do not bound
disks in the chosen handlebody.

\subsection{Ribbon consistency and the chain limitation}

The phased braiding satisfies the balancing identity
\[
 \theta_c=\theta_a\theta_b(R_c^{ab})^2,
 \qquad
 \theta_s=\mathrm i^{4s}x^{2s(s+1)}.
\]
With new channels as rows and old channels as columns, the correct
conjugations are
\[
 D_{\rm old}^{(\rm new)}=FD_{\rm old}F^{-1},
 \qquad
 D_{\rm new}^{(\rm old)}=F^{-1}D_{\rm new}F.
\]
Unequal-boundary blocks distinguish this orientation from the reverse one.

For three equal inner colors $a$ and total color $d$, let
$B_1=R$, $B_2=F^{-1}RF$, and define
\[
 A_{12}=B_1^2,\qquad A_{13}=B_2B_1^2B_2^{-1},\qquad A_{23}=B_2^2.
\]
The braid and ribbon identities imply
\[
 A_{12}A_{13}A_{23}=(B_1B_2)^3
 =\frac{\theta_d}{\theta_a^3}\operatorname{id}.
\]
Restoring the two inner-boundary twists in each pair curve gives the local
ribbon-lantern identity
\[
 T_{12}T_{13}T_{23}=\theta_a^3\theta_d\operatorname{id}.
\]
This is a verified local compatibility relation, not a complete
arbitrary-label map\-ping-class presentation.  The braid and pair-curve arrows
used in this certificate are not adjoined to the bridge-only groupoid above;
the identity is an external compatibility certificate, not an additional
quotient relation in that groupoid.

At prime level $p\geq5$, for an admissible integer
$0\leq c\leq(p-3)/2$, the one-holed-torus chain relation
\cite{GilmerMasbaum} gives
\[
 (tt^*)^6=q^{-6}T_\delta=A^{-12}T_\delta.
\]
This root-level central character does not select a canonical generic disk
degree: adding multiples of the root order changes the formal $A$-valuation
without changing the root scalar.  The untruncated opposite-torus/Hopf
operator also has infinite columns, so no generic chain relation is inferred
from this finite-level identity.

\section{Raw and Saturated Slide Quotients}
\label{p4:retained:ch:raw-saturated}

The chamber data become a closed-manifold construction only after quotienting
by every successive attaching-slide relation.  This section compares the raw
integral quotient with its generic saturation and tracks the torsion that can
appear at cyclotomic specialization.  There are two natural polynomial
relation lattices: the relations inherited from the genuine Laurent skein
module and their saturation inside the generic fraction-field slide
subspace.  They agree generically but can differ by cyclotomic torsion, so the
distinction must be made before root specialization.

First form the complete
geometric filling quotient by attaching the two-handles and pulling each
later slide kernel back through the preceding quotient.  Then compare the
polynomial relation lattice with its generic saturation inside the localized
slide space.  The coefficient-ring obstruction explains why localization
cannot be performed before the joint disk--cyclotomic regulator is fixed;
finite-stage quotients must instead remain inside the embedded polynomial
lattice.  Finally, transport the relation-before-reduction construction along
verified degrees and state the torsion and specialization limits separately.

\subsection{The complete generic filling quotient}

Fix a finite genus and a Heegaard diagram
$\mathcal D=(\Sigma_g,\boldsymbol\alpha,\boldsymbol\beta)$.  Put
\[
 R=\mathbb Z[A,A^{-1}],\qquad
 M_R=\operatorname{Sk}_A(H_\alpha;R),\qquad
 V=\mathbb Q(A)\otimes_RM_R.
\]
Attach the $\beta$-two-handles successively.  Pull every later slide kernel
back to $M_R$ through the preceding quotient maps, and let
$\mathcal J_{\mathcal D}^R$ be the sum of all these pulled-back kernels.
Set
\[
 \mathcal I_{\mathcal D}^{\FA}=\FA\mathcal J_{\mathcal D}^R\subset V,
 \qquad \FA=\mathbb Q(A).
\]

\begin{theorem}[Complete successive-slide quotient]
\label{p4:retained:thm:c16-generic-quotient}
In every finite genus,
\[
 M_R/\mathcal J_{\mathcal D}^R
 \cong\operatorname{Sk}_A(M_\mathcal D;R),
 \qquad
 V/\mathcal I_{\mathcal D}^{\FA}
 \cong\operatorname{Sk}_A(M_\mathcal D;\FA).
\]
A restricted family of slides need not generate the kernel.
This warning is essential even for connected sums of handlebodies
\cite{BakshiPrzytycki}.
\end{theorem}

\begin{proof}
 The quotient is built in the order in which the two-handles are attached.
The one-handle theorem supplies each full slide kernel, pullback records the
earlier quotient maps, and flat localization gives the generic statement.
Only after this complete geometric quotient is fixed do the raw and
saturated polynomial relation lattices become comparable.

For one two-handle, the standard handle-attachment theorem
\cite{Przytycki} identifies the
surjection and its full slide kernel.  Apply it in order and pull every
later kernel back through the preceding surjections.  The final three-handle
induces an isomorphism.  Localization to $\FA$ is flat and gives the generic
vector-space statement.
\end{proof}

The pointed uncompleted quotient is invariant under Heegaard moves because
it is the filled skein module.  This alone says nothing about the polynomial
chamber height, its completion, a cap, or the anomaly line.

\subsection{The coefficient-ring obstruction}

Set
\[
 \Lambda=\mathbb Z[A],\qquad q=A^2,
 \qquad \mathfrak j_N=A^{2N}(q;q)_N\quad(N\geq0),
 \qquad \mathfrak j_0=1.
\]
Then
\[
 \mathfrak j_{N+1}=A^2(1-q^{N+1})\mathfrak j_N
 \qquad(N\geq0).
\]

\begin{proposition}[No naive common skein base change]
\label{p4:retained:prop:c16-ring-obstruction}
The finite-stage ring $\Lambda/(\mathfrak j_N)$ is not an admissible
coefficient ring for a direct application of the ordinary Kauffman-bracket
two-handle theorem, because the image of $A$ is not invertible.  If $A$ is
localized first, then
\[
 \mathfrak j_N\Lambda[A^{-1}]
 =(q;q)_N\Lambda[A^{-1}],
\]
so the disk factor $A^{2N}$ disappears.  Thus naive skein base change
cannot retain the joint disk--cyclotomic regulator.
\end{proposition}

\begin{proof}
 The coefficient-ring obstruction is a noncommuting-operations check.  In the
polynomial quotient the disk parameter remains a zero divisor, whereas
localizing to use the Laurent skein relation makes the disk monomial a unit.
The finite stage must therefore be formed inside the already embedded
polynomial lattice, keeping disk and cyclotomic control simultaneously.

In $\Lambda/(\mathfrak j_N)$ the nonzero class of $A$ is killed by
$A^{2N-1}(q;q)_N$, so it is a zero divisor and cannot be a unit.  After
localization $A^{2N}$ is a unit.  The Kauffman relation uses both $A$ and
$A^{-1}$, while disk order requires $A$ to remain a nonunit; the operations
cannot be interchanged.
\end{proof}

Accordingly, the finite stages below are abstract quotients of polynomial
lattices already embedded in the generic $\FA$-skein space.  They are not
called Kauffman skein modules over $\Lambda/(\mathfrak j_N)$.

\subsection{Diagram-labeled degrees and two relation lattices}

Let $\gamma$ be a verified recoupling/bridge degree with generic operator
$U_\gamma$ and transported lattice
$L_{\gamma,\alpha}=U_\gamma L_{0,\alpha}$ for a fixed source chamber
$\alpha$.  Carry the filling with the degree:
\[
 \mathcal J_{\mathcal D,\gamma}^R
 =U_\gamma\mathcal J_{\mathcal D}^R,
 \qquad
 \mathcal I_{\mathcal D,\gamma}^{\FA}
 =U_\gamma\mathcal I_{\mathcal D}^{\FA}.
\]
The base label $\mathcal D$ remains fixed; the current geometric diagram is
$\gamma\mathcal D$.  Replacing it by an independently chosen diagram would
change the filling problem.

\begin{definition}[Raw and saturated slide lattices]
\label{p4:retained:def:c16-two-lattices}
Set
\begin{align*}
 \mathscr R_{\mathcal D,\gamma,\alpha}
 &=L_{\gamma,\alpha}\cap
   \mathcal J_{\mathcal D,\gamma}^R,\\
 \mathscr S_{\mathcal D,\gamma,\alpha}
 &=L_{\gamma,\alpha}\cap
   \mathcal I_{\mathcal D,\gamma}^{\FA},
\end{align*}
and
\[
 Q^{\rm raw}_{\mathcal D,\gamma,\alpha}
 =L_{\gamma,\alpha}/\mathscr R_{\mathcal D,\gamma,\alpha},
 \qquad
 Q^{\rm sat}_{\mathcal D,\gamma,\alpha}
 =L_{\gamma,\alpha}/\mathscr S_{\mathcal D,\gamma,\alpha}.
\]
The raw lattice remembers genuine Laurent slide relations.  The saturated
lattice is the kernel of the map to the generic filled $\FA$-skein space.
Both intersections are taken before disk or root reduction.
\end{definition}

\begin{proposition}[Raw torsion and generic saturation]
\label{p4:retained:prop:c16-raw-sat}
There are inclusions and an exact sequence
\[
 \mathscr R\subset\mathscr S\subset L,
 \qquad
 0\longrightarrow\mathscr S/\mathscr R
 \longrightarrow Q^{\rm raw}
 \longrightarrow Q^{\rm sat}\longrightarrow0.
\]
The two relation lattices have the same $\FA$-span.  Hence
$\mathscr S/\mathscr R$ is polynomial torsion and may carry cyclotomic
information.
\end{proposition}

\begin{proof}
 Raw and saturated relations are compared by denominator clearing inside the
generic slide subspace.  A saturated relation has a finite fraction-field
expression in raw generators; one common polynomial multiplier returns it to
the raw lattice.  This exposes the quotient torsion as the finite
specialization defect rather than identifying the two relation systems.

For $s\in\mathscr S$, express $s$ as a finite $\FA$-linear combination of
raw slide elements.  Clearing all rational and Laurent denominators gives a
nonzero $f\in\Lambda$ with $fs\in\mathcal J^R$.  Since $s\in L$, also
$fs\in L$, so $fs\in\mathscr R$.  This proves equality of $\FA$-spans; the
exact sequence is the third isomorphism theorem.
\end{proof}

\begin{lemma}[Saturation and torsion-freeness]
\label{p4:retained:lem:c16-saturated}
If $0\neq f\in\Lambda$, $x\in L$, and $fx\in\mathscr S$, then
$x\in\mathscr S$.  Consequently $Q^{\rm sat}$ is torsion-free over
$\Lambda$.
\end{lemma}

\begin{proof}
The polynomial $f$ is invertible in $\FA$, and $\mathcal I^{\FA}$ is a
$\FA$-subspace.  Thus $fx\in\mathcal I^{\FA}$ implies
$x=f^{-1}(fx)\in\mathcal I^{\FA}$.  Intersecting with $L$ proves the first
claim, which is equivalent to torsion-freeness of the quotient.
\end{proof}

Torsion-free is the correct conclusion; $\mathbb Z[A]$ is not a PID, so
freeness is not inferred.

\begin{theorem}[Exact quotient transport]
\label{p4:retained:thm:c16-transport}
For every verified arrow $a:\gamma\to a\gamma$, the map $U_a$ carries
both $\mathscr R$ and $\mathscr S$ exactly to their counterparts and
induces $\Lambda$-linear isomorphisms
\[
 Q^\square_{\mathcal D,\gamma,\alpha}
 \xrightarrow{\sim}
 Q^\square_{\mathcal D,a\gamma,\alpha},
 \qquad \square\in\{\mathrm{raw},\mathrm{sat}\}.
\]
Pure recoupling substitutions with the same endpoints induce the same map.
\end{theorem}

\begin{proof}
 Transport is exact because the same verified arrow carries the chamber
lattice and the pulled-back filling relations.  The identity
$U_a(L\cap\mathscr X)=U_aL\cap U_a\mathscr X$ transfers both intersections,
and the recoupling groupoid then supplies endpoint path independence.

For either carried relation space $\mathscr X$,
\[
 U_a(L\cap\mathscr X)=U_aL\cap U_a\mathscr X.
\]
This proves exact relation transport and hence the quotient map.  Pure
recoupling path independence follows from the common underlying skein
realization of Section~\ref{p4:retained:ch:recoupling-groupoid}.
\end{proof}

The directed distributive structure belongs to the chamber index.  Images
of intersections need not equal intersections of quotient images, so no
unproved distributive law for quotient submodules is asserted.

\subsection{Relation-before-reduction towers}

For $N\geq1$, define
\[
 Q_{\mathcal D,\gamma,\alpha}^{\rm raw,(N)}=
 \frac{L_{\gamma,\alpha}}
 {\mathscr R_{\mathcal D,\gamma,\alpha}
  +\mathfrak j_NL_{\gamma,\alpha}},
\]
\[
 Q_{\mathcal D,\gamma,\alpha}^{\rm sat,(N)}=
 \frac{L_{\gamma,\alpha}}
 {\mathscr S_{\mathcal D,\gamma,\alpha}
  +\mathfrak j_NL_{\gamma,\alpha}}.
\]
The nesting of the $\mathfrak j_N$ gives transition maps and inverse limits
$\widehat Q^{\square,J}$.

\begin{theorem}[Two quotient towers]
\label{p4:retained:thm:c16-towers}
Every verified arrow preserves $\mathfrak j_N$, induces exact isomorphisms
in both towers at every stage, and extends bicontinuously to both inverse
limits.  The raw-to-saturated maps commute with all transitions and arrows.
Taking the external orbit direct sum before completion yields restricted
orbit--Rees quotients with finite degree support modulo every
$\mathfrak j_N$.
\end{theorem}

\begin{proof}
 The two towers are formed by imposing the relation lattice before the
$\mathfrak j_N$ reduction.  Centrality of the scalar ideal makes transported
lattice isomorphisms commute with each stage quotient; the restricted
orbit--Rees statement is then the inverse-limit form of finite degree
support at every precision.

The scalar ideal is central, so a transported-lattice isomorphism maps
$\mathfrak j_NL$ onto $\mathfrak j_NU_aL$.  Combine this with
Theorem~\ref{p4:retained:thm:c16-transport} and pass to inverse limits.  The restricted
support statement is the inverse limit of external direct sums.
\end{proof}

The whole stage need not have finite rank.  Proper-height approximants are
finite because only finitely many output colors survive at a fixed
precision.

\subsection{Quotient-valued finite-stage representatives}

Fix one source chamber $\alpha$ with regulated core
$\{\mathbb U_{\alpha,\lambda}\}_{\lambda\in X_0}$ and proper height
$H_0$.  Put $C_N=\{\lambda:H_0(\lambda)<N\}$.  For polynomial
coefficients $x_\lambda$, define
\[
 v_{N,\alpha}^{\mathcal D,\square}(x)=
 \left[\sum_{\lambda\in C_N}
 \mathfrak j_{H_0(\lambda)}x_\lambda
 \mathbb U_{\alpha,\lambda}\right]
 \in Q_{\mathcal D,0,\alpha}^{\square,(N)}.
\]

\begin{theorem}[Universal quotient approximants]
\label{p4:retained:thm:c16-quotient-approximants}
For both raw and saturated towers:
\begin{enumerate}
\item the family $v_N$ is compatible under the stage maps and determines an
inverse-limit class;
\item if $C\subset C'$ are finite lower ideals, the corresponding partial
sums differ by an element of $\mathfrak j_{\nu(C)}L$;
\item in degree $\gamma$, define $v_{N,\gamma}$ by the quotient transport of
Theorem~\ref{p4:retained:thm:c16-transport}; every verified arrow carries it exactly to
the next degree; and
\item modulo $A^{2N}$ the disk projection is determined by height $N$, while
the abstract root projection at $q$-order $\ell$ is determined by height
$\ell$.
\end{enumerate}
No equality between the raw and saturated root fibers is implied.
\end{theorem}

\begin{proof}
 The quotient approximants are built from the same proper-height finite
cutoffs in both relation towers.  The new height layer is killed by
$\mathfrak j_N$, transport carries the finite sum exactly between degrees,
and the two factors of the regulator give the disk and root projections.
The construction keeps raw and saturated fibers distinct.

The new height-$N$ layer is multiplied by $\mathfrak j_N$ and vanishes at
stage $N$.  The same divisibility proves the lower-ideal estimate.  Exact
transport follows from Theorem~\ref{p4:retained:thm:c16-towers}.  Finally
$\mathfrak j_N$ contains $A^{2N}$, and $(q;q)_h$ contains $1-q^\ell$ for
$h\geq\ell$.
\end{proof}

This is a source-gauged regulated section.  It does not claim that the
height regulator preserves the slide subspace or compare independently
chosen source chambers.

\subsection{The exact cap criterion}

At stage $N$, a cap is a $\Lambda$-linear map
\[
 \epsilon_{\gamma,N}:L_{\gamma,\alpha}
 \longrightarrow\Lambda/(\mathfrak j_N).
\]
It descends through the raw or saturated stage precisely when it kills the
corresponding relation lattice.

\begin{theorem}[Cap factorization]
\label{p4:retained:thm:c16-cap}
Suppose compatible source caps $\epsilon_{0,N}$ annihilate one of the two
complete relation lattices.  Set
\[
 \epsilon_{\gamma,N}=\epsilon_{0,N}\circ U_\gamma^{-1}.
\]
Then each transported cap annihilates the complete transported relation
lattice, and
\[
 \epsilon_{\gamma,N}(v_{N,\gamma})
 =\epsilon_{0,N}(v_{N,0})
\]
is independent of $\gamma$.  The compatible residue classes define an
element of $\widehat\Lambda_J$.  Conversely, a cotest factors through a
stage quotient exactly when it annihilates that stage's relation lattice.
\end{theorem}

\begin{proof}
 Cap factorization is a quotient-universal-property argument after transport.
Annihilation of the complete source relation lattice survives composition
with the inverse arrow, while the transported approximant cancels the same
arrow labelwise.  Conversely, a row descends exactly when it kills the
stage relation submodule.

For $s$ in the source relation lattice,
\[
 (\epsilon_0\circ U_\gamma^{-1})(U_\gamma s)=\epsilon_0(s)=0.
\]
The same cancellation proves the scalar equality.  Compatibility follows
from Theorem~\ref{p4:retained:thm:c16-quotient-approximants}; the converse is the
universal property of a quotient.
\end{proof}

\begin{corollary}[An integral raw cap kills the saturation]
\label{p4:retained:cor:c16-integral-cap}
If a $\Lambda$-valued row $\epsilon:L\to\Lambda$ annihilates
$\mathscr R$, then it also annihilates $\mathscr S$ and descends through
both towers.
\end{corollary}

\begin{proof}
For $s\in\mathscr S$, Proposition~\ref{p4:retained:prop:c16-raw-sat} gives
$0\neq f\in\Lambda$ with $fs\in\mathscr R$.  Hence
$f\epsilon(s)=0$.  The coefficient ring is a domain, so
$\epsilon(s)=0$.
\end{proof}

The theorem is a criterion, not a construction of a root-specialized cap.  Such a
cap must additionally be nonzero and normalized, annihilate all successive
slides, have coherent left/right covariance and anomaly, stabilize
integrally, compare correctly with the reduced root quotient, and yield WRT
and the intended disk block.

\subsection{Root caps and three obstructions}

At a fixed semisimple modular root, the usual complementary-handlebody row
\[
 \epsilon_{r,\widetilde\phi}(w)=
 N_{r,g}(\widetilde\phi)
 \langle v_{r,g},U_{\widetilde\phi}w\rangle_r
\]
uses the modular handlebody vacuum, a coherently lifted gluing operator, and
the declared genus and Maslov normalization.

\begin{theorem}[Reduced-root cap]
\label{p4:retained:thm:c16-root-cap}
In every finite genus the displayed row annihilates the complete reduced
attaching-slide kernel, factors through the reduced filled state space, and
evaluates the vacuum to the anomaly-corrected WRT invariant.  It is
invariant under coherently lifted handlebody moves and Heegaard
stabilization with the declared normalization.
\end{theorem}

The extended-cobordism and Heegaard-vacuum inputs are those of
\cite{Hansen,AlagicLo}.

\begin{proof}
 The reduced-root cap is obtained from the finite modular TQFT state map, not
from polynomial base change.  Each successive reduced slide is killed after
the corresponding two-handle attachment; complementary gluing supplies the
row, and the extended-cobordism law carries the declared anomaly and
stabilization factors.

The modular TQFT assigns equal states to reduced skeins which become
isotopic after a two-handle attachment.  Hence each reduced slide difference
lies in the kernel of the corresponding filled-state map.  Applying this at
every successive attachment annihilates the full successive reduced slide
module.  Gluing the complementary handlebody produces the displayed row;
the extended-cobordism composition law supplies the Maslov factor.
Handlebody covariance and the canceling-handle identity give the stated
move and stabilization invariance.
\end{proof}

This finite-label theorem is not the specialization of either polynomial
tower until a non-flat base-change theorem is proved.

Three elementary obstructions delimit the missing generic cap.

\paragraph{Identity-double row.}
The normalized identity-double functional is the skein-theo\-retic
Yang--Mills row \cite{YangMills}.
In a solid-torus polynomial lattice
$L_H=\Lambda\,1\oplus\Lambda(A^2z)$, longitude filling gives the raw slide
relation
\[
 A^2z+(A^4+1)1.
\]
The coefficient row which is one on the vacuum and zero on nonvacuum core
colors evaluates it to $A^4+1\neq0$, so it does not descend.

\paragraph{Naive infinite-color cutoff.}
The ordinary truncation of the weak infinite capping color leaves a
boundary slide term $(-1)^L[L+1]$.  After any Laurent monomial clearing,
its value at $A=1$ is still $(-1)^L(L+1)\neq0$.  It is not divisible by
$1-q$, so it fails already at $\mathfrak j_1$.

\paragraph{Saturation versus specialization.}
For the integral two-strand relation
\[
 s_{\rm TL}=\binom{A^8-1}{A^4-1}
 =(A^4-1)\binom{A^4+1}{1},
\]
the raw line has saturation generated by the primitive column and torsion
$\Lambda/(A^4-1)$.  At a root the raw generator may vanish while the
primitive saturated generator remains nonzero.  Thus saturation and
non-flat root specialization need not commute.

The exact row
\[
 c_{\rm TL}=(1,-(1+A^4))
\]
annihilates both the raw column and its primitive.  In a different projector
lattice the same geometric relation can appear as
$(A^8-1)(0,1)^T$, with saturation generated by $(0,1)^T$ and torsion
$\Lambda/(A^8-1)$.  These are different integral lattices, not an integral
basis equality.  Under an invertible recoupling $F$ and diagonal twist $D$,
\[
 s_{F,k}=D^kFs_0,\qquad c_{F,k}=c_0F^{-1}D^{-k}
\]
satisfy $c_{F,k}s_{F,k}=0$ identically.  This verifies simultaneous
primal--ideal--cotest transport in a low sector but does not construct a cap
for every successive slide.

\paragraph{Worked checkpoint.}
At $A=1$, the raw two-strand column and its primitive saturation specialize
differently:
\[
 s_{\rm TL}(1)=\binom00,
 \qquad
 s_{\rm TL}^{\rm sat}(1)=\binom21.
\]
The cap becomes
\[
 c_{\rm TL}(1)=(1,-2),
 \qquad
 c_{\rm TL}(1)s_{\rm TL}^{\rm sat}(1)=2-2=0.
\]
Thus specialization erases the raw generator but not its saturation, while
the integral cap continues to annihilate both.

For the spin-$\tfrac12$ Costantino block used in the exact certificate,
with rows indexed by the new channel and columns by the old channel,
\[
 F(x)=\frac1{1+x^2}
 \begin{pmatrix}
  -x&(1+x^2+x^4)/x\\
  x&x
 \end{pmatrix},
 \qquad x=A^2,\qquad\det F=-1.
\]
Taking $D=\operatorname{diag}(1,A^8)$ gives the same identity for every
integer $k$ for which the expressions are formed.  Keeping the cap fixed
while moving only the slide is a nonzero negative control.

\section{Hopf Caps and Split Joint Completions}
\label{p4:retained:ch:hopf-cap-split}

The joint regulator stores a disk coordinate and a cyclotomic coordinate,
but neither coordinate determines the other.  This section proves the exact
module-level splitting, gives a sharp obstruction to recovering the disk
series from Habiro data alone, and constructs the standard
complementary-handlebody Hopf cap on a declared endpoint lattice in every
finite genus.  The cap theorem is intentionally one-sided: it handles the
standard filling and its simultaneous transported copies, not arbitrary
Heegaard gluings.  The section then constructs the rigged genus-one cap pair,
proves the contracted stabilization margin, and obtains an all-boundary-
color one-way inside-disk endpoint-valuation arrow with a fixed-marking arbitrary-genus tensor
extension.  Its exact first-cyclotomic obstruction identifies why this still
does not give the universal scalar.

For the cap application, the module Chinese remainder theorem separates
the two directions at each finite stage; its inverse limit gives the joint
completion and the finite-stage representative criterion.  The cap problem
then has its own obstruction: one fixed row cannot encode both complementary
solid-torus fillings.  The rigged genus-one pair supplies the two
contractions, and the stabilization margin controls the genus-normalized
contracted kernels.  The endpoint-valuation arrow is constructed separately
on its one-way disk domain.  Its fixed-marking arbitrary-genus tensor
extension does not remove the first-cyclotomic obstruction: the raw cutoffs
still fail to be cyclotomic Cauchy.

\subsection{Finite-stage splitting of the disk-adic and cyclotomic factors}

Let
\[
 \Lambda=\mathbb Z[A],\qquad
 P_N(A)=\prod_{k=1}^N(1-A^{2k}),
\]
and define the ideals
\[
 I_N=(A^{2N}),\qquad C_N=(P_N),\qquad
 J_N=I_NC_N=(A^{2N}P_N).
\]

\begin{lemma}[Integral Bezout certificate]
\label{p4:retained:lem:c17-bezout}
The ideals $I_N$ and $C_N$ are comaximal.  If $b_N(A)$ is the truncation
through degree $2N-1$ of the formal power series $P_N(A)^{-1}$, then
$b_N\in\mathbb Z[A]$ and
\[
 b_N(A)P_N(A)\equiv1\pmod{A^{2N}}.
\]
Thus some $a_N\in\mathbb Z[A]$ satisfies
\[
 a_NA^{2N}+b_NP_N=1.
\]
\end{lemma}

\begin{proof}
The constant coefficient of $P_N$ is one, so recursive formal inversion
has integral coefficients.  Truncating through degree $2N-1$ gives the
congruence, and its difference from one is divisible by $A^{2N}$.
\end{proof}

Set
\[
 e_N^{\rm disk}=b_NP_N,
 \qquad e_N^{\rm cyc}=1-e_N^{\rm disk}.
\]
Modulo $J_N$, these are complementary orthogonal idempotents: the first is
$1$ modulo $A^{2N}$ and $0$ modulo $P_N$, while the second has the opposite
residues.

\begin{theorem}[Module Chinese remainder theorem]
\label{p4:retained:thm:c17-module-crt}
For every $\Lambda$-module $M$, without any flatness or finiteness
hypothesis,
\[
 M/J_NM\xrightarrow{\sim}
 M/A^{2N}M\times M/P_NM,
 \qquad [x]\longmapsto([x],[x]).
\]
An inverse sends $([x],[y])$ to
\[
 [e_N^{\rm disk}x+e_N^{\rm cyc}y]_{J_N}.
\]
\end{theorem}

\begin{proof}
 The two ideals are separated by a finite Bezout identity: the idempotents
produce the two prescribed residues, while the same identity sends an
element lying in both submodules into their product.  This proves the module
statement directly and explains why no flatness or finiteness hypothesis is
needed.

The idempotents prove surjectivity.  If
$x\in A^{2N}M\cap P_NM$, the Bezout identity gives
\[
 x=(a_NA^{2N}+b_NP_N)x.
\]
Because $x$ belongs to both submodules, both summands are in
$A^{2N}P_NM$.  Hence
\[
 A^{2N}M\cap P_NM=A^{2N}P_NM=J_NM,
\]
which proves injectivity.
\end{proof}

\paragraph{Worked checkpoint.}
At joint stage $N=2$,
\[
 P_2=1-A^2-A^4+A^6,
 \qquad
 J_2=A^4-A^6-A^8+A^{10}.
\]
The Bezout pair $a_2=2-A^4$, $b_2=1+A^2$ satisfies
\[
 (2-A^4)A^4+(1+A^2)P_2=1.
\]
Hence
\[
 e_2^{\rm disk}=1-2A^4+A^8,
 \qquad
 e_2^{\rm cyc}=2A^4-A^8.
\]
Their idempotency defects, their product, and
$e_2^{\rm disk}+e_2^{\rm cyc}-1$ all vanish modulo $J_2$.

Apply this theorem to either raw or saturated quotient module of
Section~\ref{p4:retained:ch:raw-saturated}.  It gives, naturally under every verified
diagram-labeled transport,
\[
 \frac{L}{\mathscr X+J_NL}
 \cong
 \frac{L}{\mathscr X+A^{2N}L}
 \times
 \frac{L}{\mathscr X+P_NL},
\]
where $\mathscr X$ is either complete relation lattice.

\subsection{The split completion and finite-stage representatives}

The finite-stage splittings commute with the transition maps.

\begin{theorem}[Split joint completion]
\label{p4:retained:thm:c17-split}
For every $\Lambda$-module $M$ there is a canonical natural isomorphism
\[
 \widehat M_{\rm joint}:=\varprojlim_NM/J_NM
 \cong
 \widehat M_{\rm disk}\times\widehat M_{\rm cyc},
\]
where
\[
 \widehat M_{\rm disk}=\varprojlim_NM/A^{2N}M,
 \qquad
 \widehat M_{\rm cyc}=\varprojlim_NM/P_NM.
\]
For $M=\Lambda$, the disk factor is $\mathbb Z[[A]]$ and the cyclotomic
factor is the $A^2$-Habiro-type completion
$\varprojlim_N\mathbb Z[A]/(A^2;A^2)_N$.
\end{theorem}

\begin{proof}
 The split completion is obtained in two layers.  First the finite-stage
Chinese remainder theorem gives compatible disk and cyclotomic coordinates;
then inverse limits turn those compatible splittings into the joint completed
module.  The finite-stage representative criterion is checked against both filtrations,
which is why it does not collapse the two completion directions into one.

Take the inverse limit of Theorem~\ref{p4:retained:thm:c17-module-crt}.  Finite
products commute with inverse limits.  The even powers $(A^{2N})$ are
cofinal with the ordinary $A$-adic filtration.
\end{proof}

\begin{theorem}[Criterion for finite-stage representatives in the split completion]
\label{p4:retained:thm:c17-common-criterion}
For a sequence $f_N\in M$, the following are equivalent:
\begin{enumerate}
\item $f_{N+1}-f_N\in J_NM$ for every $N$;
\item simultaneously
\[
 f_{N+1}-f_N\in A^{2N}M,
 \qquad
 f_{N+1}-f_N\in P_NM
\]
for every $N$.
\end{enumerate}
Such a sequence determines one pair in
$\widehat M_{\rm disk}\times\widehat M_{\rm cyc}$.  Conversely, every
pair has compatible joint residues reconstructed by the CRT idempotents.
\end{theorem}

\begin{proof}
 The criterion is the module intersection identity behind the finite CRT:
the joint regulator is exactly the intersection of the disk and cyclotomic
regulators.  Passing to inverse limits then records the two compatible
coordinates, while the finite idempotents reconstruct a joint residue from
any such pair.

The equivalence is exactly
$A^{2N}M\cap P_NM=J_NM$ from
Theorem~\ref{p4:retained:thm:c17-module-crt}.  The inverse-limit statement is
Theorem~\ref{p4:retained:thm:c17-split}.
\end{proof}

Thus a proper-height construction is ``common'' because the same finite
polynomials converge in both topologies.  The two limits remain independent
coordinates.

\subsection{No continuous Habiro-to-disk identity map}

\begin{theorem}[Cyclotomic-to-disk obstruction]
\label{p4:retained:thm:c17-no-map}
There is no continuous additive map
\[
 \Psi:\widehat\Lambda_{\rm cyc}\longrightarrow\mathbb Z[[A]]
\]
whose restriction to $\Lambda$ is ordinary polynomial inclusion.  In
particular, there is no continuous ring homomorphism with that property.
\end{theorem}

\begin{proof}
 The obstruction compares the two topologies on the same polynomial sequence.
The cyclotomic filtration makes the sequence tend to zero because fixed
factors eventually divide it, while its constant coefficient keeps its disk
order at zero.  A continuous extension of polynomial inclusion would have
to preserve both behaviors, giving the contradiction.

The polynomial sequence $P_N=(A^2;A^2)_N$ tends to zero in the cyclotomic
topology because every fixed $P_m$ divides $P_N$ for $N\geq m$.  If
$\Psi$ extended the identity, then $\Psi(P_N)=P_N$.  But each $P_N$ has
constant coefficient one, hence $A$-order zero, and does not even tend to
zero modulo $A$.  This contradicts continuity at zero.
\end{proof}

The disk factor in $J_N$ is therefore genuine extra data.  A closed unified
Habiro invariant can supply a cyclotomic coordinate, but not a canonical
disk series by continuous polynomial extension.  When an identity such as
a false-theta formula presents both coordinates, it is a chosen compatible
disk--cyclotomic lift,
not a consequence of the closed cyclotomic coordinate alone.

\subsection{The standard arbitrary-genus Hopf cap}

Work in the closed, unpointed handlebody sector.  Let $g\geq1$, let
$H_g\subset S^3$ be the standard unknotted genus-$g$ handlebody and
$H'_g$ its complement.  Define the Laurent skein cap
\[
 \epsilon_H:\operatorname{Sk}_A(H_g;R)\longrightarrow R,
 \qquad
 \epsilon_H(x)=\langle x\cup\varnothing\rangle_{S^3},
 \qquad R=\mathbb Z[A,A^{-1}],
\]
and extend it $\FA$-linearly to the ambient generic space.  Let
$\mathcal D_0$ be an ordered complete disk system of $H'_g$; filling along
it and adding the final three-handle gives $S^3$.

For $g=0$ the statement is tautological: take $H_0=B^3$,
$L_H=L_\star=\Lambda\mathbf1$, and $c_0=1$.

Choose any endpoint sign $\varepsilon\in\{-,+\}^g$ and its lattice
\[
 L_H^\varepsilon=
 \bigoplus_\lambda\Lambda\mathsf e_\lambda^\varepsilon.
\]
At the all-zero coloring $\lambda_0$, every endpoint scalar equals one,
so $\mathsf e_{\lambda_0}^\varepsilon=1$.  The universal core basis is
\[
 \mathbb U_\lambda=
 D_\star(\lambda)
 A^{\sum_{i=1}^g2(a_i+b_i+1)^2}
 \prod_{i=1}^gp_{b_i}(A)\widetilde b_\lambda.
\]
Put
\[
 c_g=D_\star(\lambda_0)A^{2g}\in\Lambda\setminus\{0\}.
\]

\begin{theorem}[Standard Hopf-cap theorem]
\label{p4:retained:thm:c17-hopf-cap}
For every finite $g\geq1$:
\begin{enumerate}
\item the cap annihilates the complete successive-slide module of the
standard complementary filling,
\[
 \epsilon_H(\mathcal J_{\mathcal D_0}^R)=0;
\]
\item on every declared endpoint lattice it is the primitive
$\Lambda$-valued row
\[
 \epsilon_H(\mathsf e_\lambda^\varepsilon)
 =\delta_{\lambda,\lambda_0};
\]
\item on the universal core it is
\[
 \epsilon_H(\mathbb U_\lambda)
 =\delta_{\lambda,\lambda_0}c_g;
\]
\item taking $L_H^\varepsilon$ as the source chamber, the cap annihilates
both the raw and saturated relation lattices and descends at every joint
stage; and
\item on a regulated finite core vector
$v_N=\sum_\lambda x_{N,\lambda}\mathbb U_\lambda$,
\[
 \epsilon_H(v_N)=c_gx_{N,\lambda_0}.
\]
Hence a joint-Cauchy vector net gives a joint-Cauchy scalar net.
\end{enumerate}
\end{theorem}

\begin{proof}
 The complementary filling identifies the full successive-slide kernel, while
the Hopf pairing isolates the all-zero coloring as the vacuum row.  Restricting
that row to the declared endpoint lattice makes it integral and allows it to
descend through both relation lattices; the universal-core formula then
records the same scalar at finite joint stages.  The theorem remains tied to
this declared filling and lattice.

The successive two-handle theorem \cite{Przytycki} identifies the kernel of
\[
 \operatorname{Sk}_A(H_g;R)\longrightarrow
 \operatorname{Sk}_A(S^3;R)=R
\]
with the full successive-slide module, proving the first claim.  The
lollipop vectors are orthogonal for the complementary-handlebody Hopf
pairing, and the empty complementary vector is the all-zero vector.  Pairing
with it therefore kills every $\widetilde b_\lambda$ except
$\lambda_0$.  Endpoint normalization is one there, proving the primitive
row.  On the core, all $p_{b_i}$ equal one at the vacuum and the displayed
monomial is $A^{2g}$, giving $c_g$; the lollipop pairing normalization is
matched to \cite{GilmerMasbaum}.

The endpoint raw relation lattice lies in the full slide module.  The
$\FA$-linear extension of $\epsilon_H$ kills its $\FA$-span and hence the
saturated intersection.  Because the endpoint row is $\Lambda$-valued, it
reduces modulo every $J_N$.  The final scalar formula follows immediately.
\end{proof}

\paragraph{Exact scope.}
The theorem is an integral cotest theorem on the declared endpoint lattice
and its universal-core sublattice.  It is not a claim that $\epsilon_H$ is
$\Lambda$-valued on the whole Laurent skein module.  For the solid-torus
core $z$,
\[
 \epsilon_H(z)=-(A^2+A^{-2}).
\]
It also does not compare two endpoint source chambers chosen independently.

\subsection{Transport covariance is not a Heegaard amplitude}

For a verified diagram-labeled arrow $\gamma$, set
\[
 L_\gamma^H=U_\gamma L_H^\varepsilon,\qquad
 L_{\gamma,\star}=U_\gamma L_\star,\qquad
 \epsilon_\gamma=\epsilon_H\circ U_\gamma^{-1},
\]
and carry the disk system to $\gamma\mathcal D_0$.

\begin{theorem}[Cap local system on the verified orbit]
\label{p4:retained:thm:c17-cap-local}
The row $\epsilon_\gamma$ is $\Lambda$-valued on $L_\gamma^H$, kills the
transported raw and saturated relation lattices, and satisfies
\[
 \epsilon_\gamma(U_\gamma\mathsf e_\lambda^\varepsilon)
 =\delta_{\lambda,\lambda_0},
 \qquad
 \epsilon_\gamma(U_\gamma\mathbb U_\lambda)
 =\delta_{\lambda,\lambda_0}c_g.
\]
Every stage scalar is invariant under the exact relations already imposed
in the verified orbit.  Unidentified twist degrees remain distinct.
\end{theorem}

\begin{proof}
 The cap local system is transported rather than recomputed at each endpoint:
conjugate the fixed cap row by the inverse transport, carry the marking and
disk system with it, and use exact lattice and relation transport.  Evaluation
on a transported basis then reduces to the base cap, while the later mixed
amplitude keeps one handlebody datum fixed and is therefore a different
operation.

Apply $\epsilon_H$ after $U_\gamma^{-1}$ and use exact simultaneous
transport of the lattice, diagram, and relation module.
\end{proof}

For every source vector $v$,
\[
 \epsilon_\gamma(U_\gamma v)=\epsilon_H(v).
\]
This identity is coordinate covariance, not a root-specialized mixed amplitude.
Transporting the state and cap contragrediently cancels the gluing operator.
A Heegaard amplitude instead keeps one handlebody datum fixed and takes a
mixed coefficient such as
\[
 \epsilon_H(U_\phi v_0).
\]

\begin{proposition}[Genus-one fixed-cap obstruction]
\label{p4:retained:prop:c17-two-fills}
No nonzero $\FA$-linear row on the solid-torus skein module annihilates both
the complete longitude-filling and meridian-filling ideals.  Thus one
normalized row cannot be both the standard $S^3$ Hopf cap and the
$S^1\times S^2$ identity-double cap.
\end{proposition}

\begin{proof}
The $S^3$ cap has
\[
 \epsilon_H(1)=1,\qquad
 \epsilon_H(z)=-(A^2+A^{-2}),
\]
whereas the normalized identity-double row \cite{YangMills} has
\[
 \operatorname{YM}(1)=1,\qquad \operatorname{YM}(z)=0.
\]
Each filled generic skein quotient is one-dimensional, so its annihilator
is a one-dimensional row line.  The normalized generators differ on $z$;
the lines are distinct and intersect only in zero.
\end{proof}

This is the sharp separator: re-expressing one cap with its carried diagram
is proved, but arbitrary fillings require a coherent family indexed by
handlebody double cosets.

\subsection{The genus-one rigged two-cap pair}
\label{p4:retained:sec:c17-rigged-two-cap}

The preceding obstruction forbids one fixed row, not a compatible pair of
rows on a rigged primal--cotest system.  Habiro's diagonal annular bases
provide such a pair at genus one \cite{Habiro}.  Use his variables
\(v=e^{h/2}\), \(q_H=v^2\), and translate to the chamber convention by
\[
 v=A^2,\qquad q_H=A^4=q^2,
 \qquad q=A^2.
\]
The braided dictionary also rephases colors:
\[
 V_i^{\rm H}\longmapsto(-1)^if_i^{\rm \FA},
 \qquad V_1^{\rm H}\longmapsto -V_1.
\]
Indeed, the Kauffman Hopf matrix is
\(\Pi_{ij}=(-1)^{i+j}[(i+1)(j+1)]_{A^2}\)
\cite{Marche}, while Habiro's is \([(i+1)(j+1)]_v\).
The two signs from the rephased colors cancel those in \(\Pi\).
This full dictionary is forced: the scalar shortcut \(v=-A^2\) matches
the first quantum dimension but gives the wrong odd--odd Hopf entries.
Write \(V_i\) for the irreducible color basis, so
\(V_i=U_i(V_1/2)\).  Habiro's Newton and even families are
\[
 P_n=\prod_{i=0}^{n-1}
 (V_1-v^{2i+1}-v^{-2i-1}),
 \qquad
 S_n=\prod_{i=1}^n
 (V_1^2-(v^i+v^{-i})^2).
\]
His exact Hopf diagonal is
\begin{equation}
 \langle P_m,S_n\rangle_H
 =\delta_{mn}\prod_{j=2}^{2n+1}(v^j-v^{-j}).
 \label{p4:retained:eq:c17-habiro-diagonal}
\end{equation}
The identity-double Yang--Mills row is the coefficient of \(V_0\),
\(\operatorname{YM}(V_i)=\delta_{i0}\) \cite{YangMills}.  Habiro's
basis-change formula therefore gives
\begin{equation}
 h_n(v):=\operatorname{YM}(P_n)
 =(-1)^n\frac{[2]}{[n+2]}
   \begin{bmatrix}2n+1\\n+1\end{bmatrix}_{\!v}
 =(-1)^nv^{-n^2}\mathcal C_n(v^2),
 \label{p4:retained:eq:c17-YM-Pn}
\end{equation}
where
\begin{equation}
 \mathcal C_n(q)=
 \frac{1-q^2}{1-q^{n+2}}
 \begin{bmatrix}2n+1\\n+1\end{bmatrix}_{\!q}
 \in\mathbb Z[q].
 \label{p4:retained:eq:c17-Cn}
\end{equation}
Indeed, if \(d\mid n+2\) and \(d\geq3\), the exponent of
\(\Phi_d(q)\) in the Gaussian polynomial in
\eqref{p4:retained:eq:c17-Cn} is
\[
 \left\lfloor\frac{2n+1}{d}\right\rfloor
 -\left\lfloor\frac{n+1}{d}\right\rfloor
 -\left\lfloor\frac n d\right\rfloor=1.
\]
For \(d=1,2\), the numerator \(1-q^2\) supplies the required factor.
Thus the quotient is polynomial; it has constant coefficient one, and
\[
 \mathcal C_n(1)=\frac{2}{n+2}\binom{2n+1}{n+1}
 =\operatorname{Cat}_{n+1}.
\]

The raw master regulator does not by itself clear this row:
\[
 \ord_A\bigl(J_nh_n(A^2)\bigr)=2n-2n^2,
\]
which is negative for \(n\geq2\).  The required polynomial primal and
cotest families are instead
\begin{align*}
 \mathsf P_n
 &=(-1)^nA^{2n^2}
   P_n\big|_{v=A^2,\,V_1^{\rm H}=-V_1}
 =\prod_{i=0}^{n-1}
   (A^{4i+2}V_1+A^{8i+4}+1),\\
 \mathsf S_n
 &=A^{2n^2+8n}
   S_n\big|_{v=A^2,\,V_1^{\rm H}=-V_1}\\
 &=A^{6n}\prod_{i=1}^n
   \bigl(A^{4i}V_1^2-(A^{4i}+1)^2\bigr).
\end{align*}
Put
\[
 D_n=A^{2n}\prod_{j=2}^{2n+1}(1-A^{4j}).
\]
Then
\begin{equation}
 \langle\mathsf P_m,\mathsf S_n\rangle_{\rm \FA}
 =\delta_{mn}(-1)^nD_n,
 \qquad D_n\in J_n\Lambda,
 \label{p4:retained:eq:c17-cleared-Hopf-diagonal}
\end{equation}
For \(n\geq1\), the divisibility can be seen without localization from
the explicit quotient
\[
 \frac{D_n}{J_n}
 =\frac{1-A^{4n+4}}{1-A^2}
  \prod_{k=2}^{n}(1+A^{2k})
  \prod_{j=n+2}^{2n+1}(1-A^{4j})\in\Lambda,
\]
with empty products understood.  Hence \(D_n\in J_n\Lambda\), and the
chosen power \(A^{2n^2+8n}\) is the smallest polynomial clearing of
\(S_n\) for which the paired diagonal has the master regulator's disk
order \(2n\).  Indeed, raw \(S_n\) has the unique lowest order
\(-2n(n+1)\), while, after the fixed \(A^{2n^2}\) primal clearing, an
\(A^sS_n\) cotest clearing gives paired order
\(s-2n^2-6n\).  Requiring this to be at least \(2n\) forces
\(s\geq2n^2+8n\), with equality above.

Define the fractional cotest generator over \(\FA\) by
\[
 \mathsf S_n^\dagger=D_n^{-1}\mathsf S_n.
\]
This is a declaration of a lattice in the generic dual; it does not invert
\(D_n\) inside \(\widehat\Lambda_J\).  Let the ambient restricted primal
module be
\[
 \mathscr P^{\rm res}=
 \left\{\begin{gathered}\sum_{n\geq0}a_n\mathsf P_n:
 a_n\in\widehat\Lambda_J,\ \\
 \text{for every \(N\), all but finitely many \(a_n\) lie in }
 J_N\widehat\Lambda_J\end{gathered}\right\}.
\]
Equivalently, this is the inverse limit of the finite-support coordinate
modules modulo \(J_N\).  It contains both the algebraic lattice
\(L_P=\bigoplus_n\Lambda\mathsf P_n\) and the stricter coercive module
\[
 \mathscr P^{\rm coer}=
 \left\{\sum_{n\geq0}J_nx_n\mathsf P_n:
 x_n\in\widehat\Lambda_J\right\}\subset\mathscr P^{\rm res}.
\]
On the cotest side put
\[
 \mathscr S^\dagger=
 \prod_{n\geq0}\widehat\Lambda_J\mathsf S_n^\dagger.
\]
Give \(\mathscr P^{\rm res}\) its inverse-limit restricted-product topology
and \(\mathscr S^\dagger\) the coefficientwise product topology.

\begin{theorem}[Rigged genus-one two-cap theorem]
\label{p4:retained:thm:c17-rigged-two-cap}
The formula
\begin{equation}
 \left\langle
  \sum_na_n\mathsf P_n,
  \sum_nb_n\mathsf S_n^\dagger
 \right\rangle_{\rm rig}
 =\sum_{n\geq0}(-1)^na_nb_n
 \label{p4:retained:eq:c17-rigged-pairing}
\end{equation}
defines a continuous
\(\widehat\Lambda_J\)-valued pairing
\(\mathscr P^{\rm res}\times\mathscr S^\dagger\to\widehat\Lambda_J\).
The two cotests
\[
 Y_{S^3}=\mathsf S_0^\dagger,
 \qquad
 Y_{\rm id}=\sum_{n\geq0}
 (-1)^n\mathcal C_n(A^4)\mathsf S_n^\dagger
\]
represent the standard \(S^3\) and identity-double cap rows.  Explicitly,
\begin{align*}
 \epsilon_{S^3}\left(\sum_na_n\mathsf P_n\right)&=a_0,\\
 \epsilon_{\rm id}\left(\sum_na_n\mathsf P_n\right)
 &=\sum_{n\geq0}\mathcal C_n(A^4)a_n.
\end{align*}
On \(\mathscr P^{\rm coer}\), these become
\[
 \epsilon_{S^3}=x_0,\qquad
 \epsilon_{\rm id}=\sum_{n\geq0}J_n\mathcal C_n(A^4)x_n.
\]
For polynomial coordinates \(x_n\in\Lambda\), their finite partial sums
are literal common disk--cyclotomic polynomial approximants.  For general
\(x_n\in\widehat\Lambda_J\), the partial sums are joint-Cauchy truncations;
polynomial approximants require a compatible choice of representatives at
each finite level.

On the algebraic primal lattice \(L_P\subset\mathscr P^{\rm res}\), the
rows have the correctly typed filling descent
\begin{align*}
 \epsilon_{S^3}
 (L_P\cap\mathcal J_{\rm longitude}^{R})&=0,\\
 \epsilon_{\rm id}
 (L_P\cap\mathcal J_{\rm meridian}^{R})&=0.
\end{align*}
They also kill the corresponding saturations inside \(L_P\), and, by
continuity, the closures in \(\mathscr P^{\rm res}\) of the two displayed
intersections.
\end{theorem}

\begin{proof}
 The cleared diagonal pairing turns the primal and fractional cotest families
into a coefficientwise rigged pairing.  Restricted support makes the pairing
finite at every joint stage, while the two selected cotests recover the
standard \(S^3\) and identity-double rows separately.  Filling descent is
then inherited from the corresponding relation annihilators; the construction
does not identify the two rows.

Equation~\eqref{p4:retained:eq:c17-cleared-Hopf-diagonal} gives
\eqref{p4:retained:eq:c17-rigged-pairing}.  Modulo \(J_N\), the definition of
\(\mathscr P^{\rm res}\) leaves only finitely many primal coordinates.
This proves convergence and continuity; on
\(\mathscr P^{\rm coer}\), every term with \(n\geq N\) vanishes.
Pairing with \(Y_{S^3}\) selects the zeroth coefficient.  Pairing with
\(Y_{\rm id}\) cancels the two signs in the diagonal and gives
\(\operatorname{YM}(\mathsf P_n)
=\mathcal C_n(A^4)\), proving the displayed rows and their common-tail
property.  Moreover,
\[
 \mathsf P_1=A^2V_1+A^4+1=r_\ell,
\]
so the fixed Kauffman \(S^3\) cap kills \(\mathsf P_n\) for every
\(n\geq1\), while it sends \(\mathsf P_0\) to one.  This identifies the
coefficient selector with the actual cap, rather than merely a formally
similar row.

The first row is the standard complementary-handlebody cap, while the
second is inclusion into the identity double followed by the Yang--Mills
coefficient functional.  The successive two-handle theorem therefore
annihilates the appropriate full Laurent slide module before restriction
to \(L_P\).  Corollary~\ref{p4:retained:cor:c16-integral-cap} gives saturated descent,
and continuity gives the stated closures inside
\(\mathscr P^{\rm res}\).
\end{proof}

The rows remain genuinely distinct.  For the cleared longitude relation
\[
 r_\ell=A^2V_1+(A^4+1)1,
\]
one has
\[
 \epsilon_{S^3}(r_\ell)=0,
 \qquad
 \epsilon_{\rm id}(r_\ell)=A^4+1\neq0.
\]
Thus the theorem constructs two filling-specific row lines; it does not
evade Proposition~\ref{p4:retained:prop:c17-two-fills}.

There is also a basis-independent obstruction to turning the generic
color Hopf kernel into a bare integral \(S\)-isomorphism.  Let
\[
 H_r(v)=([ab]_v)_{1\leq a,b\leq r}.
\]

\begin{proposition}[Unbounded integral Hopf index]
\label{p4:retained:prop:c17-Hopf-index}
One has the exact determinant
\begin{equation}
 \det H_r(v)=
 \prod_{j=1}^r[j]_v
 \prod_{1\leq i<j\leq r}
 \bigl(v^j+v^{-j}-v^i-v^{-i}\bigr).
 \label{p4:retained:eq:c17-Hopf-determinant}
\end{equation}
Consequently
\[
 \ord_{v=1}\det H_r=r(r-1),
\]
with leading coefficient
\[
 r!\prod_{i<j}(j^2-i^2).
\]
No source and target lattices both related to the ordinary color lattice
by changes invertible over the local ring at \((v-1)\) can make every
finite truncation an integral Hopf isomorphism.  Equivalently, the
\((v-1)\)-adic cokernel length grows without bound with \(r\).  Under the
braided Kauffman dictionary \(v=A^2\), this is the cyclotomic point
\(A^2=1\).  The statement obstructs truncation-compatible,
filtration-preserving integral Hopf isomorphisms; it does not by itself
exclude a conceivable infinite operator that abandons that filtration.
\end{proposition}

\begin{proof}
 The obstruction is read from the finite Hopf determinant. Factoring one
quantum-integer term from each row leaves a monic polynomial determinant in
the variables \(v^a+v^{-a}\); expanding their pairwise differences at the
cyclotomic point gives the growing valuation. Local-unit changes of basis
cannot change that valuation, which proves the stated truncation obstruction
while leaving the weaker infinite-operator question open.

Put \(x_a=v^a+v^{-a}\).  The identity
\[
 [ab]_v=[a]_vU_{b-1}(x_a/2)
\]
factors \(\prod_a[a]_v\) from the determinant.  Since
\(U_{b-1}(x/2)\) is monic of degree \(b-1\), the remaining determinant is
the Vandermonde \(\prod_{i<j}(x_j-x_i)\), proving
\eqref{p4:retained:eq:c17-Hopf-determinant}.  At \(v=1+t\),
\[
 x_j-x_i=(j^2-i^2)t^2+O(t^3),
 \qquad [j]_v=j+O(t),
\]
which proves the order and leading coefficient.  Changes of basis
invertible over the local ring at \((v-1)\) do not change this determinant
valuation.
\end{proof}

This degeneration does not contradict modularity after root reduction:
the reduced color set and negligible quotient depend on the level, and
the fractional generators \(\mathsf S_n^\dagger\) cannot be specialized
term by term where \(D_n\) vanishes.  The theorem supplies a continuous
two-cap pairing, not a state-to-state \(S\), its inverse, an
\(SL_2(\mathbb Z)\) relation, or a root base-change theorem.

\subsection{The vacuum stabilization gauge}

\leavevmode\newline
Assume the vacuum denominator-clearing factors are minimal, so
$D_\star(\lambda_0)=1$.  Then
\[
 \mathbb U_{\lambda_0,g}=A^{2g}1.
\]

\begin{proposition}[Vacuum-line stabilization defect]
\label{p4:retained:prop:c17-stabilization}
Under empty-graph stabilization,
\[
 \operatorname{stab}(\mathbb U_{\lambda_0,g})
 =A^{-2}\mathbb U_{\lambda_0,g+1}.
\]
Thus the minimally cleared core is not stabilization-integral even on the
vacuum line.
\end{proposition}

\begin{proof}
 Empty-skein stabilization fixes the underlying vector, while the core
normalization changes by a factor of \(A^2\) with the genus.  Expressing the
old normalized vector in the next vacuum basis therefore requires \(A^{-2}\),
which is not integral.  This isolates the vacuum-line failure before the
later genus-normalized contracted gauge.

Stabilization sends the empty skein to the empty skein, so
$A^{2g}1=A^{-2}A^{2g+2}1$.  The vacuum line of the higher-genus core is
exactly $\Lambda\mathbb U_{\lambda_0,g+1}$, and
$A^{-2}\notin\Lambda$.
\end{proof}

The vacuum defect suggests the genus-normalized core
\[
 \overline{\mathbb U}_{\lambda,g}=A^{-2g}\mathbb U_{\lambda,g},
 \qquad
 \overline L_{\star,g}=
 \bigoplus_\lambda\Lambda\overline{\mathbb U}_{\lambda,g}.
\]
The required $A^{4g}$ margin can in fact be proved for every contracted
operator constructed in Sections~\ref{p4:retained:ch:opposite-endpoints}--
\ref{p4:retained:ch:separating-twists}.

\begin{theorem}[Contracted stabilization gauge]
\label{p4:retained:thm:c17-contracted-gauge}
Choose the reduced minimum denominator-clearing factors.  Then
$D_\star(\lambda_0)=1$, and for every finite genus $g$:
\begin{enumerate}
\item the handlewise endpoint multipliers have exact orders
\begin{align*}
 \ord_A m^-_{a,b}
 &=2(a+b+1)^2+\frac{b(b-1)}2,\\
 \ord_A m^+_{a,b}
 &=(a+b+1)^2+1+\frac{b(b-1)}2.
\end{align*}
Both orders are $2$ exactly at $(a,b)=(0,0)$ and are at least $5$
otherwise.  Hence $\overline L_{\star,g}$ lies in every endpoint chamber,
with unit inclusion coefficient on the vacuum and strictly positive
$A$-order on every nonvacuum handle.
\item every square-free signed standard contracted kernel on $L_\star$ is
divisible by $A^{4g}$;
\item the Gram diagonal $\varrho_\lambda^\star$ is divisible by $A^{4g}$,
and therefore every canonically half-shifted square-free separating, or
combined standard and separating, contracted kernel is divisible by
$A^{4g}$; and
\item after replacing both pairing inputs by the genus-normalized core,
all these kernels, with the canonical separating half-shift where
applicable, remain in $\Lambda$.  The vacuum entry is exactly one, and
empty-graph stabilization fixes the normalized vacuum line literally.
\end{enumerate}
\end{theorem}

\paragraph{Vacuum normalization and handlewise divisibility.}
The vacuum calculation fixes the normalization before the contracted estimates
are used: the all-zero local rows have unit denominator, and the endpoint
orders then supply the positive margin on every nonvacuum handle.  The
handlewise margins combine with the exact local pole orders to give the
$A^{4g}$ divisibility of the contracted kernels; genus normalization removes
the remaining vacuum shift.  Thus the conclusion is a lattice statement for
the declared contracted operators, not a new universal scalar or an
unrestricted stabilization law.

\begin{proof}
At the all-zero label, every local contracted kernel and the empty-skein
pairing equal one.  The spectator factorization therefore gives
$\rho^S_{\rm vac}=1$ for every nonempty $S$; its reduced minimum denominator
and hence their least common multiple are one.  Thus
$D_\star(\lambda_0)=1$.

The factors $F_b^{(a)}$ and $(q;q)_b$ have constant coefficient one, so
the displayed endpoint orders follow directly from the formulas for
$m^\pm_{a,b}$.  Their difference from $2$ is manifestly nonnegative; if
$a+b>0$, the positive endpoint has minimum $5$ and the negative endpoint
has minimum $8$.

For an active standard handle put $c=a$, $n=m+d$, $d\geq0$.  The exact
pole orders of the full positive and negative contracted local kernels are
\begin{align*}
 P_+(c,n,m)&=(n+c)^2+n+m+4c,\\
 P_-(c,n,m)&=n^2+(4c+2m+1)n+3c^2+2cm+5c+2m
              +3(n+c).
\end{align*}
The first is read from the terminating product in
Theorem~\ref{p4:retained:thm:c12-kernel}; for the second, the mirror formula has a
unique lowest term.  With $R_c(s)=2(c+s+1)^2$, the two shifted margins are
\begin{align*}
 R_c(n)+R_c(m)-P_+
 &=4+4c+3c^2+6m+6cm+3m^2
   +3d+2cd+2md+d^2,\\
 R_c(n)+R_c(m)-P_-
 &=4+(c+m)^2+2m+d^2.
\end{align*}
They are at least $4$, with equality only for $c=n=m=0$.  The passage from
the subset-specific scalar vector to the full universal core adds the
nonnegative active order
\(n(n+1)/2+m(m+1)/2\), so these are conservative lower bounds for the
full core kernel.
An inactive handle contributes
$R_{a}(b)+R_{a'}(b')\geq4$ through the two factors $E_S$.
All remaining denominator-clearing and spectator factors in
Theorem~\ref{p4:retained:thm:c13-universal-core} are polynomials, so they cannot lower
the $A$-order.  Summing the handlewise bounds proves divisibility by
$A^{4g}$ for every nonempty square-free standard family.

For the all-negative standard multitwist, orthogonality and triangularity
give on the diagonal
\[
 \kappa^{\star,-[g]}_{\lambda\lambda}
 =\left(\prod_{i=1}^g\mu_{a_i+b_i}^{-1}\right)
   \varrho_\lambda^\star.
\]
Multiplying by the polynomial monomial $\prod_i\mu_{a_i+b_i}$ proves
$\varrho_\lambda^\star\in A^{4g}\Lambda$.  The sep\-arating-edge formula
adds only
\[
 \sum_{e\in E}(1+\delta_e)j_e(j_e+2)\geq0
\]
to this order, and the combined formula adds the same nonnegative
monomial to an already divisible standard kernel.  This proves the third
claim.

If all handle pairs are $(a_i,b_i)=(0,0)$, admissibility forces every tree
color to vanish: remove the lollipop loops and induct from a cherry of the
remaining rooted tree, where a triple $(0,0,x)$ forces $x=0$.  Hence the
global equality case is the unique vacuum.

Regauging both inputs multiplies a contracted kernel by $A^{-4g}$, so the
preceding divisibility proves polynomiality.  Finally
$\overline{\mathbb U}_{\lambda_0,g}=1$; the empty skein has pairing one and
is fixed by every displayed twist and by empty-graph stabilization.
\end{proof}

\paragraph{Scope.}
The theorem closes the contracted stabilization-margin question for the operator
families already constructed: standard square-free twists, separating
square-free twists, and their combined contracted kernels.  It does not
construct the generic Hopf/$S$ row, prove a complete mixed
mapping-class presentation, or supply the Maslov and normalization data
required by Theorem~\ref{p4:retained:thm:c07-conditional-descent}.  Nor does it yet
prove a genus-$g$ to genus-$(g+1)$ lattice embedding away from the vacuum;
that would require compatibility of the nonvacuum denominator-clearing factor systems.  Those
inputs must be checked on the same normalized core when they are
constructed.

\subsection{Relative Newton duals and the one-holed-torus disk
\texorpdfstring{\(S\)}{S} arrow}
\label{p4:retained:sec:c17-relative-disk-S-arrow}

This section isolates a construction which is stronger than the two-cap
pairing but weaker than the missing generic mapping-class operator.  For
every boundary half-color \(c\geq0\), the relative Newton basis admits a
polynomial rigging with a jointly restricted Hopf diagonal.  In the fixed
Gilmer--Masbaum coordinates, the finite word \(t t^\star t\) then has a
coefficientwise \(A\)-adic limit after the exact boundary-dependent input
shift computed below.  The resulting map is a one-way inside-disk valuation
arrow.  Its raw cutoffs fail even the first cyclotomic congruence, so it is
neither an invertible generic \(S\)-operator nor a root base change.

\paragraph{Convention boundary.}
The relative lollipop formulas use the Gilmer--Masbaum variable \(q=A^2\).
For the uncolored Habiro pair, the full braided dictionary is
\[
 v=A^2,\qquad q_H=v^2=A^4,\qquad
 V_i^{\rm H}\longmapsto(-1)^if_i^{\rm \FA}.
\]
In particular \(V_1^{\rm H}\mapsto -V_1^{\rm \FA}\).  The scalar shortcut
\(v=-A^2\) happens to reproduce the Newton polynomials but gives the wrong
odd--odd Hopf entries; it is not a braided dictionary.

\subsubsection{The all-color relative Newton rigging}

Recall
\[
 Q_n^{(c)}
 =L_{c,0}\prod_{i=c}^{c+n-1}(z-\lambda_i),
 \qquad
 \lambda_i=-q^{i+1}-q^{-i-1},
\]
and put
\[
 D(c,n)=(c+n)^2+3c+2n,\qquad J_n=q^n(q;q)_n.
\]
Define
\[
 u_{c,n}=n(n+2c+1),\qquad
 v_{c,n}=n^2+2cn+5n+2c^2+6c.
\]
Then
\[
 u_{c,n}+v_{c,n}=2\bigl(D(c,n)+n\bigr).
\]
Set
\begin{align*}
 \mathsf P_{c,n}
 &=A^{u_{c,n}}Q_n^{(c)}\\
 &=L_{c,0}\prod_{r=1}^{n}
   \bigl(1+A^{2(c+r)}z+A^{4(c+r)}\bigr),\\
 \mathsf R_{c,n}
 &=A^{v_{c,n}}Q_n^{(c)}
 =A^{2c^2+6c+4n}\mathsf P_{c,n}.
\end{align*}
The letters \(\mathsf P,\mathsf R\) avoid confusing this self-dual relative
Newton system with Habiro's distinct \(P_n,S_n\) pair.  Habiro's \(P_n\)
samples the even-index eigenvalue nodes, whereas \(Q_n^{(c)}\) uses the
consecutive nodes \(\lambda_c,\ldots,\lambda_{c+n-1}\).

\begin{theorem}[Relative Newton rigging]
\label{p4:retained:thm:c17-relative-Newton-rigging}
For every \(c,n\geq0\), both displayed families are polynomial relative to
the fixed graph \(L_{c,0}\), span the same \(\FA\)-space, and satisfy
\[
 B_c(\mathsf P_{c,m},\mathsf R_{c,n})
 =\delta_{mn}\Delta_{c,n},
\]
where
\[
 \Delta_{c,n}
 =q^{D(c,n)+n}\eta_{c,n}
 =(-1)^cq^n
 \frac{(q;q)_n(q;q^2)_{c+n+1}(-q;q)_{2c+n+1}}
 {(1-q^2)\genfrac{[}{]}{0pt}{}{2c}{c}_{q^2}}
 \in J_n\mathbb Z[q].
\]
Consequently
\[
 \mathsf R_{c,n}^{\dagger}
 =\Delta_{c,n}^{-1}\mathsf R_{c,n}
\]
defines a restricted fractional dual and
\[
 \left\langle
   \sum_{n\geq0}J_nx_n\mathsf P_{c,n},
   \sum_{n\geq0}b_n\mathsf R_{c,n}^{\dagger}
 \right\rangle
 =\sum_{n\geq0}J_nx_nb_n
\]
is a continuous joint pairing.  At every joint stage only finitely many
coordinates survive.
\end{theorem}

\begin{proof}
 Relative Newton factors are first cleared into two polynomial families, after
which orthogonality supplies the diagonal norm.  The exact norm divisibility
provides the joint regulator needed for the fractional dual, and the
stagewise vanishing of higher colors gives continuity.  This is a
topology-aware dual construction, not a unimodular state-to-state operator.

Multiplying the \(r\)-th Newton factor by \(A^{2(c+r)}\) gives the first
polynomial product, so \(u_{c,n}\) is its exact minimal monomial clearing.
The difference
\[
 v_{c,n}-u_{c,n}=2c^2+6c+4n
\]
is nonnegative, giving the second polynomial family.  Orthogonality of
\(Q_n^{(c)}\), the exponent identity, and the exact relative norm
factorization give the displayed diagonal.  Its divisibility by \(J_n\) is
the cyclotomic floor estimate in
Theorem~\ref{p4:retained:thm:c11-norm}.  Modulo \(J_N\), every term with \(n\geq N\)
vanishes.
\end{proof}

For \(c>0\), the vacuum root norm satisfies
\(\eta'_{c,0}\sim h^c\).  Thus \(\mathsf R_{c,0}^{\dagger}\) belongs to the
restricted fractional dual, not the original integral root lattice.
Relative duality is therefore not a unimodular state-to-state \(S\).

\subsubsection{The finite cutoff word}

Use
\[
 Q_n^{\prime(c)}=\frac{Q_n^{(c)}}{\{n\}!},
 \qquad
 \eta'_{c,n}=B_c(Q_n^{\prime(c)},Q_n^{\prime(c)}).
\]
Let \(b^{(c)}_{nm}\), \(n\geq m\), be the lower-triangular matrix of the
positive longitude twist \(t^\star\).  Hopf adjointness defines the
upper-triangular meridian matrix
\[
 a^{(c)}_{mn}
 =\frac{\eta'_{c,n}}{\eta'_{c,m}}b^{(c)}_{nm},
 \qquad m\leq n.
\]
Let \(A_{c,N}\) and \(B_{c,N}\) be their leading blocks through color \(N\),
and set
\[
 \mathsf S_{c,N}=A_{c,N}B_{c,N}A_{c,N}.
\]
At an admissible odd prime \(p\), with \(d=(p-1)/2\) and \(N=d-c-1\), this
is the finite Gilmer--Masbaum matrix of \(t t^\star t\).  In the generic
calculation \(N\) is retained as a cutoff.

The exact orders are
\begin{align*}
 \ord_A\eta'_{c,n}
 &=-2c^2-6c-4cn-n^2-3n,\\
 \ord_A b^{(c)}_{nm}
 &=\frac{2c^2+4c-m+m^2+5n+4cn+n^2}{2},\\
 \ord_A a^{(c)}_{mn}
 &=\frac{2c^2+4c+5m+8cm+3m^2-n-4cn-n^2}{2}.
\end{align*}

\begin{theorem}[All-color inside-disk valuation arrow]
\label{p4:retained:thm:c17-relative-disk-S-arrow}
For every \(c,r,m\geq0\), the coefficientwise limit
\[
 s^{\rm in}_{c;rm}
 =\lim_{N\to\infty}(\mathsf S_{c,N})_{rm}
 \in\mathbb Q((A))
\]
exists in the \(A\)-adic topology.  Its exact order is
\begin{equation}
 \ord_A s^{\rm in}_{c;rm}
 =3c(c+2)
 +\frac{r(3r+8c+9)-m(m+4c+1)}2.
 \label{p4:retained:eq:c17-relative-S-entry-order}
\end{equation}
For \(N>\max\{r,m\}\),
\begin{equation}
 (\mathsf S_{c,N}-\mathsf S_{c,N-1})_{rm}
 =a^{(c)}_{rN}\sum_{j=0}^{m}b^{(c)}_{Nj}a^{(c)}_{jm},
 \label{p4:retained:eq:c17-relative-S-cutoff-difference}
\end{equation}
and its exact order is
\begin{equation}
 2N+3c(c+2)
 +\frac{r(3r+8c+5)-m(m+4c+1)}2.
 \label{p4:retained:eq:c17-relative-S-increment-order}
\end{equation}

Put
\[
 \chi_{c,m}=\frac{m(m+4c+1)}2,\qquad
 \psi_{c,r}
 =3c(c+2)+\frac{r(3r+8c+9)}2.
\]
Then \(s^{\rm in}_c\) defines a continuous one-way map
\[
 \mathscr S^{\rm in}_c:
 \prod_{m\geq0}
 J_mA^{\chi_{c,m}}\mathbb Q[[A]]Q_m^{\prime(c)}
 \longrightarrow
 \prod_{r\geq0}
 A^{\psi_{c,r}}\mathbb Q[[A]]Q_r^{\prime(c)}.
\]
Its \(r=0\) row is a continuous inside-disk cap functional.  Moreover,
\[
 s^{\rm in}_{c;00}
 =(-1)^cA^{3c(c+2)}(1+O(A)),
\]
so the row becomes disk-primitive after the displayed monomial and unit
normalization.
\end{theorem}

\begin{proof}
 The cutoff difference adds precisely the paths whose new intermediate index
is \(N\).  A unique lowest-order path controls the coefficient and the
increment order rises with \(N\), giving \(A\)-adic convergence; the regulated
input weights then make the row continuous.  The resulting \(r=0\) map is an
inside-disk cap on its declared domain, with no reverse transport asserted.

A path contributing to \((\mathsf S_{c,N})_{rm}\), with intermediate
indices \(i,j\), has exact order
\[
 \frac12\Bigl(
 6c^2+12c+4i+4j+8cj+4j^2
 -m-4cm-m^2+5r+8cr+3r^2
 \Bigr).
\]
Subtracting the value at \(i=r,j=0\) gives
\[
 2(i-r)+2j(2c+j+1).
\]
It is nonnegative and vanishes only at \(i=r,j=0\).  Thus the lowest path
is unique and cannot cancel.  Evaluating it proves
\eqref{p4:retained:eq:c17-relative-S-entry-order}.

Increasing the cutoff from \(N-1\) to \(N\) adds exactly the paths with
\(i=N\), proving \eqref{p4:retained:eq:c17-relative-S-cutoff-difference}.  Among those
paths \(j=0\) is uniquely minimal, and substitution gives
\eqref{p4:retained:eq:c17-relative-S-increment-order}.  Its order increases by two with
each cutoff, proving coefficientwise convergence.

Finally,
\[
 \ord_A\left(A^{\chi_{c,m}}s^{\rm in}_{c;rm}\right)
 =\psi_{c,r}.
\]
The \(m\)-th contribution from the regulated input domain has order at
least \(\psi_{c,r}+2m\), since \(\ord_AJ_m=2m\).  Hence each output sum
converges continuously.  The exact diagonal formula begins
\[
 b^{(c)}_{00}=(-1)^cA^{c(c+2)}(1+O(A)).
\]
At \(r=m=0\), the uniquely minimal path is
\((b^{(c)}_{00})^3\), giving the displayed leading coefficient.
\end{proof}

The term \emph{one-way} is literal.  The theorem proves a continuous map
between the two displayed, generally different, weighted products.  It
does not assert surjectivity, a same-domain inverse, or a completed
\(SL_2(\mathbb Z)\) action.  Mirroring gives an \(A^{-1}\)-adic
outside-sector candidate, but composing the two sectors requires a
separate inside/outside endpoint-connection theorem.

The resulting one-way row is the disk-side reading of a marked boundary
state after the inside recapping operation.  Its continuity records that the
regulated state survives this reading in the declared chamber; it does not
provide the reverse boundary transport or identify the disk cap with the
cyclotomic cap.

\subsubsection{The first-cyclotomic obstruction for every boundary color}

\begin{theorem}[Raw cutoff word is never cyclotomic Cauchy]
\label{p4:retained:thm:c17-relative-S-cyclotomic-obstruction}
For every \(c\geq0\) and \(N\geq1\),
\begin{equation}
 \left.
 (\mathsf S_{c,N}-\mathsf S_{c,N-1})_{00}
 \right|_{A=-1}
 =\frac{(c+\frac32)_N}{N!}\neq0.
 \label{p4:retained:eq:c17-relative-S-first-cyclotomic-value}
\end{equation}
Consequently, in these fixed coordinates, the raw cutoff sequence is not
Cauchy even modulo \(1-A^2\), hence not in the cyclotomic or joint topology.
Laurent monomial row and column gauges cannot remove this obstruction.
\end{theorem}

\begin{proof}
 The obstruction is detected before any completion argument: the first new
intermediate color contributes a nonzero vacuum increment at $A=-1$.
Because every multiple of $1-A^2$ vanishes there, the raw cutoff cannot be
Cauchy even at the first cyclotomic level; Laurent monomial gauges only change
the value by a sign and therefore cannot remove the defect.  This isolates
the failure of the raw word from the later question of constructing coherent
counterterms or a unified row.

For the vacuum increment,
\[
 (\mathsf S_{c,N}-\mathsf S_{c,N-1})_{00}
 =a^{(c)}_{0N}b^{(c)}_{N0}a^{(c)}_{00}.
\]
At \(A=-1\),
\[
 a^{(c)}_{00}\longrightarrow1,\qquad
 b^{(c)}_{N0}\longrightarrow(-2)^{-N},
\]
and
\[
 \frac{\eta'_{c,N}}{\eta'_{c,0}}
 \longrightarrow
 2^N\frac{(2c+2N+1)!!}{(2c+1)!!N!}.
\]
Since
\[
 a^{(c)}_{0N}
 =\frac{\eta'_{c,N}}{\eta'_{c,0}}b^{(c)}_{N0},
\]
their product is
\[
 2^{-N}\frac{(2c+2N+1)!!}{(2c+1)!!N!}
 =\frac{(c+\frac32)_N}{N!}.
\]
It is nonzero.  Every multiple of \(1-A^2\) vanishes at \(A=-1\), while a
Laurent monomial evaluates to \(\pm1\), proving both claims.
\end{proof}

Thus a joint construction needs either non-monomial cutoff counterterms
with proved mapping-class coherence or an independently unified cyclotomic
\(S\)-row combined with the disk row through the split joint completion.
The theorem concerns every \(c,N\) for this raw cutoff family; it is not a
no-go theorem for all bases or all non-monomial renormalizations.

\subsubsection{Row, operator, and root base change}

The following statements are distinct.
\begin{enumerate}
\item The \(r=0\) line of
Theorem~\ref{p4:retained:thm:c17-relative-disk-S-arrow} is a continuous row on one
declared disk domain.
\item A generic mapping-class \(S\) must be an invertible arrow with a
declared inverse domain and must satisfy the braid and central relations.
The one-holed-torus relations include
\[
 t_\alpha t_\beta t_\alpha=t_\beta t_\alpha t_\beta,\qquad
 (t_\alpha t_\beta)^6=t_\delta.
\]
Those completed relations are not proved here.
\item At an admissible odd-prime root, the finite matrix with
\(N=d-c-1\) is separately invertible.  Gilmer--Masbaum prove for their
geometric lifts
\[
 (t t^\star t)^4
 =q^{-6+2c(c+1)-p(p+1)/2}.
\]
Since \(q^p=1\), the final factor is rootwise one.  The cyclotomic
obstruction above shows that the finite root matrices are not evaluations
of the raw inside-disk limit.
\end{enumerate}

\subsubsection{The fixed-marking arbitrary-genus consequence}

Fix a lollipop marking \(G\), all spectator labels, and boundary half-colors
\[
 \mathbf c=(c_1,\ldots,c_g).
\]
Tensor the local arrows and put
\[
 \chi_{\mathbf c,\mathbf m}
 =\sum_{i=1}^g\chi_{c_i,m_i},\qquad
 \psi_{\mathbf c,\mathbf r}
 =\sum_{i=1}^g\psi_{c_i,r_i}.
\]
\begin{corollary}[Fixed-marking arbitrary-genus disk arrow]
\label{p4:retained:cor:c17-fixed-marking-arbitrary-genus-S}
For any proper height \(H_G\), the tensor matrix defines a continuous map
\[
 \widehat{\bigotimes}_{i=1}^g\mathscr S^{\rm in}_{c_i}:
 \prod_{\mathbf m}
 J_{H_G(\mathbf m)}
 A^{\chi_{\mathbf c,\mathbf m}}
 \mathbb Q[[A]]Q'_{\mathbf m}
 \longrightarrow
 \prod_{\mathbf r}
 A^{\psi_{\mathbf c,\mathbf r}}
 \mathbb Q[[A]]Q'_{\mathbf r}.
\]
\end{corollary}

\begin{proof}
 With the marking and spectator sector fixed, tensoring the local inside-disk
arrows makes the output order additive across handles.  Properness of the
height function turns the resulting lower-order estimate into a finite sum at
each output coordinate, which is exactly the continuity statement.  The
argument stays within one marked decomposition and preserves the one-way
inside-disk direction; it does not supply recoupling compatibility or a
decomposition-independent handlebody theorem.

Indeed, for fixed output \(\mathbf r\), an input term has order at least
\[
 \psi_{\mathbf c,\mathbf r}+2H_G(\mathbf m),
\]
and properness makes every bounded-height label set finite.
\end{proof}

This is an arbitrary-genus theorem for one fixed marked decomposition and
fixed spectator sector.  It is not a decomposition-independent handlebody
theorem.

For a recoupling arrow \(F:G\to G'\), the missing typed compatibility is
\begin{equation}
 F^{\rm out}\mathscr S_G^{\rm in}
 =\mathscr S_{G'}^{\rm in}F^{\rm in},
 \label{p4:retained:eq:c17-relative-S-F-compatibility}
\end{equation}
where \(F^{\rm in}\) and \(F^{\rm out}\) must be bicontinuous on the
distinct\newline boundary-color-dependent input and output endpoint-valuation domains.  The
existing algebraic \(F\)-move theorems do not prove this: an \(F\)-move can
mix the \(c\)-channels entering \(\chi_{c,m}\).

A handlebody theorem also requires the \(S\)-specific stabilization law
\[
 \epsilon^{\rm in}_{g+1}(\operatorname{stab}v)
 =\epsilon^{\rm in}_{g}(v)
\]
on a proved lattice embedding.  The existing contracted stabilization
theorem applies to the previously constructed square-free contracted
kernels, not this uncontracted infinite \(S\)-arrow.

\paragraph{Primary source.}
Gilmer--Masbaum, \emph{Integral TQFT for a one-holed torus}
(arXiv:\allowbreak0908.2796), supplies the relative Newton bases, orthogonality and norm,
the map\-ping-class presentation, Hopf adjointness and the identity
\(a_{mn}^{(c)}=(\eta'_n/\eta'_m)b_{nm}^{(c)}\), and the root central relation.

The exact generic norm factorization is in
Theorem~\ref{p4:retained:thm:c11-norm}, and the exact positive-twist orders are in
Section~\ref{p4:retained:ch:opposite-endpoints}.  These formulas were also
checked by exact symbolic computation.

\paragraph{Precise status.}
Proved: the all-\(c\) Newton rigging, exact cutoff difference,
coefficientwise inside-disk convergence, continuous weighted domain,
fixed-marking tensor extension, and all-\(c\) first-cyclotomic obstruction
for the raw cutoff.

Not proved: a same-domain inverse, the inside/outside endpoint connection,
recoupling compatibility \eqref{p4:retained:eq:c17-relative-S-F-compatibility}, central
relations in the completed disk category, stabilization of the new arrow,
a cyclotomic relative row, root base change, or WRT/\(\widehat Z\)
comparison.

\subsection{What remains for a universal root-specialized scalar}

Closed Habiro theory \cite{Habiro} supplies unified cyclotomic scalars for integral
homology spheres and their WRT evaluations.  It does not supply the
boundary functor or the filling-dependent generic vacuum rows needed here;
the homology-handlebody extension is explicitly a further construction.
Even a completed closed cyclotomic cap would give only the cyclotomic
coordinate, by Theorem~\ref{p4:retained:thm:c17-no-map}.

For the closed-IHS part, Garoufalidis--L\^e already construct a cap on
the full ordinary skein module
\cite[Theorem~1.1, Theorem~2.4 and Section~3.1, arXiv v2]{GaroufalidisLe2023}.
Their variable is \(q_{\mathrm{GL}}=Q=A^4\), so their fourth root is
our Kauffman parameter \(A\).  On a framed link with fundamental colors
the cap is
\[
 [L]\longmapsto
 (-1)^{\sum_i(\operatorname{fr}(L_i)+1)}I_{(M,L)}(Q)
 \quad\text{in}\quad
 \mathscr H\otimes_{\mathbb Z[Q^{\pm1}]}\mathbb Z[A^{\pm1}],
\]
where \(\mathscr H\) is the ordinary Habiro ring.
Arbitrary framed links span the source.  Their Lemma~2.3 verifies the
Kauffman relations term by term, and the convergent surgery sum preserves
them; no restriction to algebraically split zero-framed retained links is
needed.  The even \(\mathbb Z[Q^{\pm1}]\)-sector lands in
\(\mathscr H\), with empty-link value \(J_M\).
This supplies a closed cap, not the filling-dependent boundary vacuum,
mixed Hopf row, or joint completion required by the remaining theorem.

The remaining theorem must construct, for every declared coefficient type,
finite genus, handlebody double coset, and block label, a compatible vacuum
and a mixed Hopf/$S$ row which:
\begin{enumerate}
\item is continuous on a declared primal lattice \(L_\phi\) and annihilates
the correctly typed raw relation lattice
\(L_\phi\cap\mathcal J_{\mathcal D_\phi}^{R}\);
\item satisfies a proved complete presentation of the recoupling, bridge,
twist, one-holed-torus Hopf/$S$, and central relations;
\item obeys both handlebody covariances and the Maslov anomaly law;
\item becomes integral under a stabilization gauge satisfying the exact
normalization identities of Theorem~\ref{p4:retained:thm:c07-conditional-descent};
\item defines one joint disk--cyclotomic inverse-limit element; and
\item has normalized WRT and intended $\widehat Z$ projections.
\end{enumerate}
The two genus-one filling-cap lines and their common polynomial
approximants are now constructed by
Theorem~\ref{p4:retained:thm:c17-rigged-two-cap}.  In fixed Gilmer--Masbaum coordinates,
Theorem~\ref{p4:retained:thm:c17-relative-disk-S-arrow} now constructs the all-boundary-
color one-way disk arrow and its fixed-marking arbitrary-genus tensor
extension.  Theorem~\ref{p4:retained:thm:c17-relative-S-cyclotomic-obstruction} proves
that its raw cutoffs cannot supply the cyclotomic coordinate, even at the
first ideal.

The smallest unresolved geometric case is therefore a cyclotomic relative
row or non-monomial counterterm which is compatible with that disk arrow,
together with the inside/outside connection, inverse, and central
\(SL_2(\mathbb Z)\) relations.  The typed recoupling equation
\eqref{p4:retained:eq:c17-relative-S-F-compatibility} and an \(S\)-specific
stabilization law must then make the fixed-marking tensor independent of
the handlebody decomposition.  The determinant obstruction shows why this
cannot be a bare integral endomorphism of the ordinary color lattice.

\section{Boundary results and limitations}
\label{p4a:ch:interface}

The constructions developed here provide marked source modules, filling
quotients, finite-stage joint quotients, endpoint lattices, exact recoupling and
separating transport, raw and saturated quotient towers, and the declared
cap domains.  They furnish the inputs to the companion paper on integral
root fibers, Rees covariance, caps, and sewing, subject to the boundary
constructions in Theorem~\ref{p4a:thm:boundary-contract} and the hypotheses of
the individual results.

These results do not define root specialization on an entire completion,
identify the disk and cyclotomic completions, or provide an inverse operation
that reconstructs a boundary state from a capped scalar.  The limitations
are structural: the relevant source and target objects lie in different
domains.


\end{document}